\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[mathscr]{euscript}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  hypertexnames=false,linktoc=section]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The cylindrical capacity of convex bodies}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\DeclareMathOperator{\inter}{int}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\aff}{aff}

\definecolor{hcblue}{RGB}{20,64,162}
\definecolor{hcrust}{RGB}{157,62,19}
\tikzset{
  hc line/.style={draw=black,line width=.45pt,line cap=round,line join=round},
  hc arrow/.style={postaction={decorate},decoration={markings,
    mark=at position .56 with {\arrow{Latex[length=1.7mm,width=1.15mm]}}}},
  hc bar/.style={hc line,hc arrow},
  hc A/.style={hc bar,draw=hcblue},
  hc dot/.style={circle,draw=none,fill=black,inner sep=.95pt,outer sep=0pt},
  hc label/.style={font=\normalsize,inner sep=1.6pt,outer sep=0pt},
  lab/.style={font=\small,inner sep=1.8pt,outer sep=0pt,text=black},
  axis/.style={hc line,line width=.4pt,-{Latex[length=1.65mm,width=1.13mm]}},
  guide/.style={draw=black!55,line width=.38pt,dash pattern=on 2.5pt off 1.75pt},
  edge/.style={hc line,line width=.7pt,draw=hcblue},
  markline/.style={hc line,line width=.7pt,draw=hcrust},
  dot/.style={circle,inner sep=1.05pt,fill=black,outer sep=0pt}
}

\title[The cylindrical capacity of convex bodies]{The cylindrical capacity of convex bodies}
\date{}

\begin{document}

\begin{abstract}
For every convex body $K\subset\R^{2n}$ we prove
$c_{\mathrm{Z}}(K)=c_{\mathrm{EHZ}}(K)=e(K)$ and construct
$\inter K\hookrightarrow Z(c_{\mathrm{EHZ}}(K))$ from triangles
on a systole. For smooth strictly convex $K$ and any
systole $\gamma$, a compactly supported Hamiltonian diffeomorphism
$\Phi$ places $K$ in the optimal closed cylinder with contact set
$\Phi(\gamma)$. If also $n\geqslant2$ and $0\in\inter K$, then
$\limsup_{k\to\infty}c_k^{\mathrm{GH}}(K)/k<c_1^{\mathrm{GH}}(K)$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

Let $K\subset\R^{2n}$ be compact and convex with $\inter K\ne\varnothing$.
For $z=x+iy$ write
\[
 J(x,y)=(-y,x),\qquad
 \omega_0=\sum_{j=1}^n dx_j\wedge dy_j,\qquad
 \omega_0(u,v)=\langle Ju,v\rangle .
\]
\[
 \lambda_0=\tfrac{1}{2}\omega_0(z,dz),\qquad
 \mathcal{A}(\gamma)=\int_\gamma\lambda_0
       =\tfrac{1}{2}\int_0^1\omega_0(\gamma,\dot{\gamma})\,dt .
\]
Here $\gamma$ is an absolutely continuous loop of period one.
On a smooth boundary we orient a regular characteristic so that
$-J\dot{\gamma}$ is outward normal. A systole minimizes positive
action among closed characteristics.

For $a>0$ put
\[
 B(a)=\{z\in\C^n:\pi|z|^2<a\},\qquad
 Z(a)=\{z\in\C^n:\pi|z_1|^2<a\}.
\]
The cylindrical and Ekeland--Hofer--Zehnder capacities satisfy
\begin{align*}
 c_{\mathrm{Z}}(K)&=\inf\{a>0:\inter K\hookrightarrow Z(a)
                                      \text{ symplectically}\},\\
 c_{\mathrm{EHZ}}(K)&=c_{\mathrm{HZ}}(\inter K)
                \leqslant c_{\mathrm{Z}}(K)
\end{align*}
by monotonicity and normalization of the Hofer--Zehnder capacity
\cite[Section 1.1]{Edt}. For the open and closed conventions use
\[
 \overline{Z(ra)}\subset Z(a)\subset\overline{Z(a)},\qquad
 rK\subset\inter K\subset K\quad(0\in\inter K,\ 0<r<1)
\]
and quadratic homogeneity as $r\uparrow1$.
For smooth $K$, the first Ekeland--Hofer capacity satisfies
\[
 c_1^{\mathrm{EH}}(K)=c_{\mathrm{EHZ}}(K)
       =\mathcal{A}(\gamma)\qquad(\gamma\text{ a systole})
\]
by \cite[Theorem 1.3]{AO}, \cite[pp. 604--605]{HO}.
Haim-Kislev and Ostrover \cite[arXiv version 2, Discussion (v)]{HO}
asked whether $c_{\mathrm{Z}}=c_{\mathrm{EHZ}}$ on convex bodies.
Abbondandolo, Edtmair and Kang \cite[Corollary 1]{AEK} proved
equality for $n=2$.

\begin{theorem}\label{thm:cylinder}
Let $K\subset\R^{2n}$ be a convex body, $n\geqslant1$.
There is a symplectic embedding
\[
                         \inter K\hookrightarrow Z(c_{\mathrm{EHZ}}(K)).
\]
In particular $c_{\mathrm{Z}}(K)=c_{\mathrm{EHZ}}(K)$. For every $a>c_{\mathrm{EHZ}}(K)$ there
is a compactly supported Hamiltonian diffeomorphism $\Phi$ of
$\R^{2n}$ such that $\Phi(K)\subset Z(a)$.
\end{theorem}

\noindent\textbf{Acknowledgment.}
On December 23, 2026, Alberto Abbondandolo informed me that
\mbox{Oliver Edtmair} had independently obtained the same result using Astra several
weeks earlier, and that the inequality \eqref{eq:strict} in Theorem \ref{thm:ordered}
is also used in Edtmair's approach. \mbox{Abbondandolo} and Edtmair may write
an account of this and related results in the future.

\smallskip
For a cube even $\Phi(K)\subset\overline{Z(c_{\mathrm{EHZ}}(K))}$ is impossible (Proposition \ref{prop:closed}). Strict convexity means that
$\partial K$ contains no nontrivial segment. For smooth $K$,
uniform convexity means
\[
 \langle D\nu(x)v,v\rangle>0
 \qquad(x\in\partial K,\quad 0\ne v\in T_x\partial K)
\]
for the outward unit normal $\nu$.
For $n=2$ and $K$ uniformly convex, every systole bounds a
disk-like global surface of section
\cite[Theorem 1]{AEK}. By Florio and Hryniewicz, one can choose
the section to remain transverse and global after blowing up
the orbit \cite[p. 3, footnote 2]{AEK}. Edtmair's construction
\cite[Theorem 1.3, Remark 1.4 and Definition 2.3]{Edt}
then gives contact precisely along that systole \cite[Corollary 1]{AEK}.

\begin{theorem}\label{thm:ordered}
Let $K\subset\R^{2n}$ be a smooth strictly convex body and let
$\gamma$ be a simple closed characteristic on $\partial K$.
Suppose that for any three distinct points $P,Q,S$ of $\gamma$
in positive cyclic order,
\begin{equation}\label{eq:strict}
                         \omega_0(Q-P,S-P)>0 .
\end{equation}
There is a compactly supported Hamiltonian diffeomorphism
$\Phi$ of $\R^{2n}$ such that
\[
 \Phi(K)\subset\overline{Z(\mathcal{A}(\gamma))},\qquad
 \Phi(K)\cap\partial Z(\mathcal{A}(\gamma))=\Phi(\gamma).
\]
The image $\Phi(\gamma)$ is a characteristic circle bounding
a planar disk in $\Phi(K)$.
\end{theorem}

By Lemma \ref{lem:chords}, every systole of a smooth strictly
convex body is simple and satisfies \eqref{eq:strict}. Thus
Corollary \ref{cor:contact} gives optimal contact for any
prescribed systole. The maps for fixed $K$ can have common
compact support (Corollary \ref{cor:uniform}).

\subsection*{Related results}
For $K=-K$ with polar $K^\circ$, the bounds of Gluskin and
Ostrover \cite[Theorem 1.6]{GO} and Akopyan and Karasev
\cite[Theorem 1.1]{AK} give
\[
 \frac{2+1/n}{\max_{u,v\in K^\circ}\omega_0(u,v)}
 \leqslant c_{\mathrm{EHZ}}(K)\leqslant c_{\mathrm{Z}}(K)
 \leqslant\frac{4}{\max_{u,v\in K^\circ}\omega_0(u,v)} .
\]
For two centrally symmetric bodies $K_1,K_2$ in complementary
Lagrangian spaces \cite[(1.3) and Remark 4.2]{AKO},
\[
 c_{\mathrm{Z}}(K_1\times K_2)=c_{\mathrm{EHZ}}(K_1\times K_2).
\]
See \cite[Theorem 2]{Oga} for certain rotated $\ell_p$-ellipsoids.
All normalized capacities agree on these centrally symmetric
Lagrangian products \cite[Theorem 2.3]{TZ}, on smooth domains
sufficiently $C^2$-close to the ball \cite[Theorem 1.1]{ABE}
and on monotone toric domains \cite[Theorem 1.2]{CGH}.

Near the ball Abbondandolo, Benedetti and Edtmair
\cite[pp. 1581--1585, 1590--1591]{ABE} fix a systole $\gamma$
of action $\pi$. Write $s=H^1(t,w)$ for their final boundary
in the local chart. Taking $0<\eta<\pi$ in Proposition 4.1(v) gives
\[
 \pi|z_1|^2=\pi+s-\pi|w|^2,\qquad
 s\leqslant H^1(t,w)\leqslant\eta|w|^2
 \ \Longrightarrow\
 \pi|z_1|^2\leqslant\pi-(\pi-\eta)|w|^2 .
\]
Their map (2.10) carries the orbit through the fixed point $0$
to $s=0$, $w=0$, since $H^1(t,0)=d_wH^1(t,0)=0$ by the
two-sided bound $|H^1(t,w)|\leqslant\eta|w|^2$. Outside the chart
the body lies in the open cylinder.

\subsection*{The two constructions}
Translate $K$ so that $0\in\inter K$. Choose a generalized
systole $\gamma$ at constant support speed (Section \ref{sec:chords}).
Interchange its velocities on $[0,s]$ and $[s,t]$ to obtain $z$.
For $0<s<t<1$,
\begin{align*}
 \mathcal{E}_K(z)&=\mathcal{E}_K(\gamma)=c_{\mathrm{EHZ}}(K)^2,\\
 \mathcal{A}(\gamma)-\mathcal{A}(z)
 &=\omega_0(\gamma(s)-\gamma(0),\gamma(t)-\gamma(0))\geqslant0 .
\end{align*}
For Theorem \ref{thm:cylinder} smooth the loop by heat flow.
The chord hyperplanes can cross (Example \ref{ex:crossings}).
For $0<r<1$, Sections \ref{sec:coordinates} and \ref{sec:consequences}
replace their equations by
\[
 \int_\delta^{P(x)}e^{f_s(x)/\varepsilon}\,ds=1,\qquad
 0<Q<\frac{d_P}{2},\qquad
 \frac{1}{2}\int_0^1d_t\,dt\leqslant c_{\mathrm{EHZ}}(K).
\]
The symplectic charts on $rK$ agree after Hamiltonian corrections.

For Theorem \ref{thm:ordered} keep the given characteristic
$\gamma$ fixed. Pair two complementary arcs by chords.
In Section \ref{sec:pair} the chord planes $x=p_t(y,z)$ give
\[
 P(t,y,z)=\min_{0\leqslant s\leqslant t}p_s(y,z),\qquad
 |Q-c(t,v)|\leqslant\frac{H(t)}{2},\qquad
 \int_0^1 H(t)\,dt=\mathcal{A}(\gamma).
\]
Smooth $P$ away from the chords. Two support planes give equality
in the time bound precisely at the chord endpoints.

\subsection*{Consequences}
By Corollary \ref{cor:energy},
\[
 c_{\mathrm{EHZ}}(K)\leqslant e(K)\leqslant c_{\mathrm{Z}}(K)
                         =c_{\mathrm{EHZ}}(K).
\]
Sections \ref{sec:projections} and \ref{sec:contact} characterize
equality under projections and planar reductions.
For uniformly convex $K$ in $\R^4$, Cant
\cite[Lemma 6 and Section 2.2]{Cant} obtains, for some $B<\infty$,
\[
 \Phi(K)\subset\left\{\frac{\pi|z_1|^2}{c_{\mathrm{EHZ}}(K)}
                             +\frac{\pi|z'|^2}{B}\leqslant1\right\}.
\]
Positive curvature on one section suffices in any dimension
(Proposition \ref{prop:ellipsoid}). In Example \ref{ex:section} the inclusion
holds although the curvature condition fails for every pair. Proposition \ref{prop:flat}
gives obstructions of finite or infinite order. Enlarging the first
axis gives Corollary \ref{cor:higher} in Section \ref{sec:higher},
hence \cite[Conjecture 11]{Cant} and a short chord under Cant's
condition.

\section{The dual action and successive chords}\label{sec:chords}

Translate $K$ so that $0\in\inter K$. Write
\[
 h_K(v)=\max_{x\in K}\langle v,x\rangle,\qquad
 g_K(x)=\inf\{r>0:x\in rK\}.
\]
A generalized closed characteristic is a nonconstant absolutely
continuous loop $\gamma$ on $\partial K$ with
\begin{equation}\label{eq:normal}
 -J\dot{\gamma}\in N_K(\gamma)
 \iff h_K(-J\dot{\gamma})=\langle-J\dot{\gamma},\gamma\rangle
 \quad\text{a.e.}
\end{equation}
Here $N_K$ is the outward normal cone. A generalized systole
minimizes action among these loops.

\smallskip
\noindent\textit{Parametrization.}
For any nonconstant absolutely continuous loop $z$ and
$\{|x|\leqslant b\}\subset K$, $b>0$, put
\[
 \sigma(t)=\frac{\int_0^t h_K(-J\dot{z})\,du}
                 {\int_0^1 h_K(-J\dot{z})\,du}.
\]
For $0\leqslant s<t\leqslant1$,
\[
 b|z(t)-z(s)|\leqslant b\int_s^t|\dot{z}|\,du
 \leqslant\bigl(\sigma(t)-\sigma(s)\bigr)\int_0^1h_K(-J\dot{z})\,du .
\]
Thus $z=\widetilde{z}\circ\sigma$ with $\widetilde{z}$ Lipschitz.
The absolutely continuous nondecreasing surjection $\sigma$ satisfies
$|\sigma(\{\dot{\sigma}=0\})|=0$. By change of variables and
$\dot{z}=(\dot{\widetilde{z}}\circ\sigma)\dot{\sigma}$,
\[
 \mathcal{A}(\widetilde{z})=\mathcal{A}(z),\qquad
 h_K(-J\dot{\widetilde{z}})=\int_0^1 h_K(-J\dot{z})\,du
                       \quad\text{a.e.}
\]
For a generalized characteristic, \eqref{eq:normal} also passes
to this parametrization by division by $\dot{\sigma}>0$. Hence
\[
 h_K(-J\dot{\widetilde{\gamma}})
 =\langle-J\dot{\widetilde{\gamma}},\widetilde{\gamma}\rangle
 =2\mathcal{A}(\gamma)\geqslant b\int_0^1|\dot{\gamma}|\,du>0
                          \quad\text{a.e.}
\]
We keep $\gamma$ for this parametrization.

\subsection{The equality case of the dual principle}
For Clarke's dual construction on smooth strictly convex energy
surfaces see \cite[pp. 187--188]{Clarke}. For the dual formula
and minimizers see
\cite[Proposition 2.1]{AO}, \cite[Theorem 5.2 and Remark 5.3]{AM},
\cite[Remark 1.4 and Section 2.3]{HK} and
\cite[Lemma 3.1.5 and (3.5)]{Mat}.

For a periodic $W^{1,2}$ loop $z$ consider its dual energy
\[
               \mathcal{E}_K(z)=\frac{1}{4}\int_0^1 h_K(-J\dot{z})^2\,dt .
\]

\begin{lemma}\label{lem:dual}
For every convex body $K$ with $0\in\inter K$,
\begin{equation}\label{eq:dual}
                 c_{\mathrm{EHZ}}(K)=\min_{\mathcal{A}(z)=1}\mathcal{E}_K(z).
\end{equation}
The common value is the least action of a generalized closed
characteristic. The minimizing loops are exactly the translates
of $\gamma/\sqrt{c_{\mathrm{EHZ}}(K)}$ for generalized systoles $\gamma$
parametrized as above.
\end{lemma}

\begin{proof}
Subtract the mean. Both functionals are translation invariant
since $\int_0^1\dot{z}\,dt=0$. For an action-one minimizing
sequence, Poincar\'{e}'s inequality gives
\[
 \|z_j\|_{W^{1,2}}^2\leqslant C\|\dot{z}_j\|_2^2
        \leqslant 4Cb^{-2}\mathcal{E}_K(z_j).
\]
A circle of area one is admissible. Along a subsequence,
\[
 \left.
 \begin{aligned}
 z_j&\longrightarrow z\ \text{uniformly},\\
 \dot{z}_j&\rightharpoonup\dot{z}\ \text{in }L^2
 \end{aligned}
 \right\}
 \Longrightarrow
 \begin{cases}
 \mathcal{A}(z)=1,\\
 0<\mathcal{E}_K(z)\leqslant\liminf_j\mathcal{E}_K(z_j)
 \end{cases}
\]
by convexity of $h_K^2$. Rescaling a positive-action loop gives
\begin{equation}\label{eq:dualineq}
 \mathcal{E}_K(\zeta)\geqslant\mathcal{E}_K(z)\mathcal{A}(\zeta)
       \qquad(\zeta\text{ periodic in }W^{1,2}),
\end{equation}
also immediate for $\mathcal{A}(\zeta)\leqslant0$.

\smallskip
\noindent\textit{The multiplier.}
For $H_K=h_K^2/2$, convex duality gives $H_K^*=g_K^2/2$ since
\[
 (g_K^2/2)^*(v)=\sup_{r\geqslant0}
          \left(rh_K(v)-\frac{r^2}{2}\right)=H_K(v).
\]
Fix $u=-J\dot{z}$ and take $v\in L^2$ of mean zero. Choose
periodic $\xi$ with $-J\dot{\xi}=v-u$. For $0<s<1$,
\begin{align*}
 \int_0^1 (H_K(v)-H_K(u))\,dt
 &\geqslant\frac{2}{s}\bigl(\mathcal{E}_K(z+s\xi)-\mathcal{E}_K(z)\bigr)\\
 &\geqslant 2\mathcal{E}_K(z)
         \frac{\mathcal{A}(z+s\xi)-1}{s}\\
 &\longrightarrow 2\mathcal{E}_K(z)
             \int_0^1\langle z,v-u\rangle\,dt
                 \qquad(s\downarrow0).
\end{align*}
The first inequality is convexity, the second is \eqref{eq:dualineq}.
The finite convex function
\[
 M(m)=\inf_{\int_0^1 v\,dt=m}
    \int_0^1\bigl(H_K(v)-2\mathcal{E}_K(z)\langle z,v\rangle\bigr)\,dt
       \qquad(m\in\R^{2n})
\]
has a minimizer $u$ in the defining problem at $m=0$.
Finiteness follows from $H_K(v)\geqslant b^2|v|^2/2$ and $v\equiv m$.
Take $p\in\partial M(0)$ and put $w=2\mathcal{E}_K(z)z+p$. Then
\begin{align*}
 \int_0^1\bigl(H_K(v)-H_K(u)-\langle w,v-u\rangle\bigr)\,dt
 &\geqslant M\left(\int_0^1 v\,dt\right)-M(0)
                 -\left\langle p,\int_0^1 v\,dt\right\rangle\\
 &\geqslant0\qquad(v\in L^2).
\end{align*}
Take $v=u+\mathbf{1}_E(q-u)$ with $E$ measurable and
$q\in\mathbb{Q}^{2n}$. Then almost everywhere
\begin{gather*}
 H_K(q)-H_K(u)\geqslant\langle w,q-u\rangle
                    \qquad(q\in\R^{2n}\text{ by continuity}),\\
 w\in\partial H_K(u)
       \quad\Longleftrightarrow\quad u\in\partial H_K^*(w),\\
 \frac{h_K(u)^2+g_K(w)^2}{2}=\langle w,u\rangle
                                         \leqslant g_K(w)h_K(u).
\end{gather*}

\smallskip
\noindent\textit{The equality case.}
Thus $g_K(w)=h_K(u)$. The two one-sided subgradient
inequalities for the absolutely continuous function $H_K^*(w)$ give
\begin{align*}
 \frac{d}{dt}H_K^*(w)&=\langle u,\dot{w}\rangle
     =2\mathcal{E}_K(z)\langle u,Ju\rangle=0\quad\text{a.e.},\\
 g_K(w)^2&=\int_0^1 h_K(u)^2\,dt=4\mathcal{E}_K(z).
\end{align*}
Consequently
\[
 \gamma=\frac{w}{2\sqrt{\mathcal{E}_K(z)}}\in\partial K,\qquad
 -J\dot{\gamma}=\sqrt{\mathcal{E}_K(z)}\,u,\qquad
 h_K(-J\dot{\gamma})=\langle-J\dot{\gamma},\gamma\rangle
                    =2\mathcal{E}_K(z).
\]
Conversely, for any generalized closed characteristic $\eta$
at constant support speed,
\[
 \mathcal{A}\left(\frac{\eta}{\sqrt{\mathcal{A}(\eta)}}\right)=1,\qquad
 \mathcal{E}_K\left(\frac{\eta}{\sqrt{\mathcal{A}(\eta)}}\right)=\mathcal{A}(\eta).
\]
This identifies the minimum and all minimizers.

For smooth $K$, radial transversality gives $g_K$ smooth off zero.
Since $N_K(\gamma)=\R_{\geqslant0}\nabla g_K(\gamma)$ and
$\langle\nabla g_K(\gamma),\gamma\rangle=1$,
\begin{equation}\label{eq:characteristic}
       \dot{\gamma}=2\mathcal{A}(\gamma)J\nabla g_K(\gamma).
\end{equation}
Hence $\gamma$ is smooth and regular. For a minimizer,
$\mathcal{A}(\gamma)=c_{\mathrm{EHZ}}(K)$ by \cite[Theorem 1.3]{AO}.

For general $K$ and $0<\sigma<1$ choose
\begin{equation}\label{eq:approx}
 (1-\sigma)K\subset K_\sigma\subset(1+\sigma)K .
\end{equation}
Indeed for a smooth nonnegative even mollifier $\rho_\nu$ of scale
$\nu$ and mass one take
\[
 F_\nu=g_K^2*\rho_\nu+\nu|x|^2,\qquad
 K_\sigma=\{F_\nu\leqslant1\},\qquad D^2 F_\nu\geqslant2\nu I .
\]
Local uniform convergence to $g_K^2$ gives, for small $\nu$,
\[
 \max_{(1-\sigma)K}F_\nu<1<\min_{(1+\sigma)\partial K}F_\nu .
\]
Convexity gives \eqref{eq:approx} and regularity of the level.
Both sides of \eqref{eq:dual} are monotone and homogeneous of
degree two. Apply the smooth case to $K_\sigma$ and let
$\sigma\downarrow0$.
\end{proof}

\subsection{The chord inequality}
Choose a generalized systole $\gamma$ of period one with
$h_K(-J\dot{\gamma})=2c_{\mathrm{EHZ}}(K)$ almost everywhere.
For a loop $z$ and points $p,q,s$ of $\R/\mathbb{Z}$ put
\[
 D_z(p,q,s)=\omega_0(z(q)-z(p),z(s)-z(p)).
\]
Call the triple positively ordered if it has lifts with $p<q<s<p+1$.

\begin{lemma}\label{lem:chords}
For every positively ordered triple $(p,q,s)$ we have
$D_\gamma(p,q,s)\geqslant0$.
If $K$ is smooth and strictly convex, then $\gamma$ is simple
and the inequality is strict.
\end{lemma}

\begin{proof}
Shift time to $(0,s,t)$, $0<s<t<1$. Set $z(0)=\gamma(0)$ and
\[
 \dot{z}(u)=
 \begin{cases}
  \dot{\gamma}(u+s),&0<u<t-s,\\
  \dot{\gamma}(u-t+s),&t-s<u<t,\\
  \dot{\gamma}(u),&t<u<1 .
 \end{cases}
\]
Then $z(t)=\gamma(t)$, $z(1)=z(0)$ and
$h_K(-J\dot{z})=2c_{\mathrm{EHZ}}(K)$ a.e.
For polytopes see \cite[Lemmas 3.4--3.5]{HK}.
For a closed loop we have
\[
 \mathcal{A}(z)=\frac{1}{2}\int_{0<u<v<1}
             \omega_0(\dot{z}(u),\dot{z}(v))\,du\,dv .
\]
Only the cross term between the two arcs changes. Thus
\begin{align*}
 \mathcal{A}(z)-c_{\mathrm{EHZ}}(K)
 &=-\int_0^s\!\int_s^t
         \omega_0(\dot{\gamma}(u),\dot{\gamma}(v))\,dv\,du\\
 &=-\omega_0(\gamma(s)-\gamma(0),\gamma(t)-\gamma(s))
   =-D_\gamma(0,s,t).
\end{align*}
Since $\mathcal{E}_K(z)=c_{\mathrm{EHZ}}(K)^2$, \eqref{eq:dualineq}
and \eqref{eq:dual} give $\mathcal{A}(z)\leqslant c_{\mathrm{EHZ}}(K)$.

Figure \ref{fig:exchange} shows the displacements.
The arcs need not lie in the chord plane.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={hc label}]
  \coordinate (P) at (0,0);
  \coordinate (Q) at (4.3,0);
  \coordinate (V) at (1.45,1.52);
  \coordinate (S) at (5.75,1.52);
  \path[fill=hcblue!6] (P)--(Q)--(S)--(V)--cycle;
  \draw[hc line,dashed] (P)--(S);
  \draw[hc bar] (P)--(Q);
  \draw[hc bar] (Q)--(S);
  \draw[hc A] (P)--(V);
  \draw[hc A] (V)--(S);
  \foreach \X in {P,Q,V,S} \node[hc dot] at (\X) {};
  \node[left=1pt] at (P) {$\gamma(0)$};
  \node[below=1pt] at (Q) {$\gamma(s)$};
  \node[above=1pt] at (V) {$\gamma(0)+\gamma(t)-\gamma(s)$};
  \node[right=1pt] at (S) {$\gamma(t)$};
\end{tikzpicture}
\caption{The successive displacements in their original order
(black) and after interchange (blue). The diagonal is their sum.
For $D_\gamma(0,s,t)>0$ the symplectic area of the parallelogram
is the loss of action.}
\label{fig:exchange}
\end{figure}

For smooth strictly convex $K$ an earlier return in
\eqref{eq:characteristic} would give a shorter period and smaller
positive action. Thus $\gamma$ is simple. If $D_\gamma(0,s,t)=0$,
then
\begin{align*}
 \mathcal{A}\left(\frac{z}{\sqrt{c_{\mathrm{EHZ}}(K)}}\right)&=1,&
 \mathcal{E}_K\left(\frac{z}{\sqrt{c_{\mathrm{EHZ}}(K)}}\right)
 &=c_{\mathrm{EHZ}}(K).
\end{align*}
By Lemma \ref{lem:dual} and \eqref{eq:characteristic}, $z$ is smooth.
At the first junction,
\[
 \dot{\gamma}(t)=\dot{z}((t-s)^-)=\dot{z}((t-s)^+)=\dot{\gamma}(0).
\]
The same nonzero normal would support $K$ at two distinct points.
\end{proof}

\subsection{Smoothing one systole}
For $\tau>0$ smooth the periodic loop by
\[
 G_\tau(v)=\frac{1}{\sqrt{4\pi\tau}}e^{-v^2/(4\tau)},\qquad
 \gamma_\tau(t)=\int_\R G_\tau(v)\gamma(t-v)\,dv .
\]
Here $\gamma$ is extended periodically and $\gamma_0=\gamma$.
For the chords through $\gamma_\tau(0)$ put
\begin{equation}\label{eq:chords}
 \begin{aligned}
 b_t&=-J\bigl(\gamma_\tau(t)-\gamma_\tau(0)\bigr),\quad
 n_t=\dot{b}_t=-J\dot{\gamma}_\tau(t),\\
 d_t&=\omega_0(b_t,n_t)
      =\langle n_t,\gamma_\tau(t)-\gamma_\tau(0)\rangle .
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:heat}
Let $L$ be a Lipschitz constant of $\gamma$. For every $\tau>0$,
\begin{equation}\label{eq:d}
 \begin{gathered}
  \omega_0(b_s,b_t)>0\quad (0<s<t<1),\\
  d_t>0\quad (0<t<1),\qquad
               \int_0^1 d_t\,dt\leqslant 2c_{\mathrm{EHZ}}(K).
 \end{gathered}
\end{equation}
For every $t$ we have $\gamma_\tau(t)\in K$, $|n_t|\leqslant L$ and
\begin{equation}\label{eq:support}
 2c_{\mathrm{EHZ}}(K)-4L^2\sqrt{\tau/\pi}\leqslant
 \langle n_t,\gamma_\tau(t)\rangle\leqslant h_K(n_t)\leqslant 2c_{\mathrm{EHZ}}(K) .
\end{equation}
\end{lemma}

\begin{proof}
In each summand below each variable occurs at most once. Hence
\begin{align*}
 D_{\gamma_\tau}(p,q,s)&=\sum_{\mathrm{cyc}}
              \omega_0(\gamma_\tau(p),\gamma_\tau(q)),\\
 \partial_\tau\gamma_\tau=\partial_t^2\gamma_\tau
 &\ \Longrightarrow\
 \partial_\tau D_{\gamma_\tau}
    =(\partial_p^2+\partial_q^2+\partial_s^2)D_{\gamma_\tau}.
\end{align*}
The connected domain of positive triples is
\[
 (p,q,s)=(p,p+u,p+v),\qquad p\in\R/\mathbb{Z},\quad 0<u<v<1
\]
(Figure \ref{fig:heat}). On its boundary $D_{\gamma_\tau}=0$.
By Lemma \ref{lem:chords}, $D_\gamma\geqslant0$, and
\[
 D_\gamma\equiv0\ \Longrightarrow\
 \operatorname{span}(\gamma-\gamma(0))\text{ isotropic}
 \ \Longrightarrow\ \mathcal{A}(\gamma)=0,
\]
a contradiction. Since $\gamma_\tau\to\gamma$ uniformly, the weak
and strong maximum principles give $D_{\gamma_\tau}>0$ inside.
For related positivity of odd-order heat kernel determinants
on the circle see \cite[Example (iv), p. 1164]{KM}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \begin{scope}[xshift=-.12cm,yshift=1.56cm]
   \draw[hc line] (0,0) circle[radius=1.34cm];
   \foreach \T/\L/\Pos in {0/p/right,86.4/q/above,219.6/s/below left}{
     \fill (\T:1.34) circle[radius=1.25pt] node[\Pos=2pt] {$\L$};
   }
   \draw[edge,-{Latex[length=1.65mm]}] (0:.94) arc[start angle=0,end angle=86.4,radius=.94];
   \draw[markline,-{Latex[length=1.65mm]}] (0:.60) arc[start angle=0,end angle=219.6,radius=.60];
   \node at (42:1.14) {$u$};
   \node at (150:.86) {$v$};
 \end{scope}
 \draw[axis] (2.16,1.56)--(4.69,1.56) node[midway,above=3pt] {$(q-p,s-p)$};
 \begin{scope}[xshift=6.12cm,x=3.16cm,y=3.16cm]
   \fill[hcblue!7] (0,0)--(0,1)--(1,1)--cycle;
   \draw[axis] (-.07,0)--(1.17,0) node[right] {$u$};
   \draw[axis] (0,-.06)--(0,1.17) node[above] {$v$};
   \draw[hc line] (0,1)--(1,1);
   \draw[edge] (0,0)--(1,1) node[pos=.42,sloped,below=2pt] {$q=s$};
   \draw[guide] (1,1)--(1,0) (0,.61)--(.24,.61)--(.24,0);
   \node[below left=2pt] at (0,0) {$0$};
   \node[below=2pt] at (1,0) {$1$};
   \node[left=2pt] at (0,1) {$1$};
   \node[above] at (.54,1) {$s=p+1$};
   \node[left=2pt] at (0,.48) {$q=p$};
   \node[dot] at (.24,.61) {};
   \node[above] at (.24,.64) {$(u,v)$};
   \draw[markline,-{Latex[length=1.8mm]}] (.675,.675)--(.475,.875);
   \node[dot] at (.675,.675) {};
   \node[below right=1pt] at (.675,.675) {$(t,t)$};
 \end{scope}
\end{tikzpicture}
\caption{Positive cyclic order and the three collision faces.
The arrows mark the increments $u,v$ modulo one.
At $p=0$, the inward normal to $q=s$ points along $(-1,1)$.}
\label{fig:heat}
\end{figure}

Near $(0,t,t)$, $0<t<1$, use orthonormal coordinates
$p,\ell=(s+q)/\sqrt{2},r=(s-q)/\sqrt{2}$. By oddness,
$D_{\gamma_\tau}=r U(\tau,p,\ell,r)$ with $U$ smooth and even in $r$.
For $w\in\R^3$, $r=|w|>0$,
\[
 \frac{1}{r}\partial_r^2(rU)
     =\partial_r^2U+\frac{2}{r}\partial_r U=\Delta_w U .
\]
Thus $U(\tau,p,\ell,|w|)$ solves the heat equation also at $w=0$
by smoothness. Positivity for $w\ne0$ and the strong maximum
principle give
\[
 d_t=\partial_sD_{\gamma_\tau}(0,t,t)
      =\frac{1}{\sqrt{2}}U(\tau,0,\sqrt{2}t,0)>0 .
\]

Convexity and $n_t=G_\tau*(-J\dot{\gamma})(t)$ give
\[
 \gamma_\tau(t)\in K,\qquad |n_t|\leqslant L,\qquad
 h_K(n_t)\leqslant (G_\tau*h_K(-J\dot{\gamma}))(t)=2c_{\mathrm{EHZ}}(K).
\]
By \eqref{eq:normal} and the triangle inequality,
\begin{align*}
 2c_{\mathrm{EHZ}}(K)-\langle n_t,\gamma_\tau(t)\rangle
 &\leqslant L\int_\R G_\tau(v)|\gamma(t-v)-\gamma_\tau(t)|\,dv\\
 &\leqslant 2L^2\int_\R G_\tau(v)|v|\,dv
 =4L^2\sqrt{\tau/\pi}.
\end{align*}
Since $\int_0^1n_t\,dt=0$,
\[
 \int_0^1 d_t\,dt=\int_0^1\langle n_t,\gamma_\tau(t)\rangle\,dt
                             \leqslant2c_{\mathrm{EHZ}}(K).\qedhere
\]
\end{proof}

For smooth strictly convex $K$, \eqref{eq:d} and \eqref{eq:support}
hold also at $\tau=0$ by Lemma \ref{lem:chords} and strict support
at $\gamma(t)\ne\gamma(0)$ for $0<t<1$.

\section{Symplectic coordinates from chords}\label{sec:coordinates}

For $a>0$ write
\[
               R(a)=(0,1)\times(0,a)\times\R^{2n-2}
\]
with its standard symplectic form. Throughout this section
$0\in\inter K$, and $\gamma$ is the generalized systole fixed in
Section \ref{sec:chords}.

\begin{proposition}\label{prop:rectangle}
For $0<r<1$ there is a symplectic embedding of a neighborhood of
$rK$ into $R(a)$ for some $a<c_{\mathrm{EHZ}}(K)$.
\end{proposition}

\subsection{A coordinate defined by the chord hyperplanes}
For Proposition \ref{prop:rectangle}, fix $r$ and
$0<\eta<(1-r)c_{\mathrm{EHZ}}(K)$. With $L$ as in
Lemma \ref{lem:heat} choose $\tau,\delta>0$ such that
\begin{equation}\label{eq:params}
 4L^2\sqrt{\tau/\pi}\leqslant\eta,\qquad
 0<\delta<1/6,\qquad 3L^2\delta\leqslant\eta/2 .
\end{equation}
In the notation of \eqref{eq:chords} put
\begin{align*}
 f_t(x)&=\langle b_t,x-\gamma_\tau(0)\rangle
       =\omega_0(x-\gamma_\tau(0),\gamma_\tau(t)-\gamma_\tau(0)),\\
 \partial_t f_t(x)&=\langle n_t,x-\gamma_\tau(0)\rangle .
\end{align*}
The equation $f_t(x)=0$ may have several solutions in $t$
(Example \ref{ex:crossings}). On $rK$, \eqref{eq:support} gives
\begin{equation}\label{eq:margin}
 \begin{aligned}
 \partial_t f_t(x)-d_t&=\langle n_t,x-\gamma_\tau(t)\rangle\\
 &\leqslant -2(1-r)c_{\mathrm{EHZ}}(K)+\eta\leqslant-\eta .
 \end{aligned}
\end{equation}
Since $b_0=b_1=0$ and $|\dot{b}_t|\leqslant L$,
\[
 0\leqslant d_t\leqslant L^2\min(t,1-t)
 \ \Longrightarrow\
 \partial_t f_t\leqslant-\eta/2
 \quad\text{if }\min(t,1-t)\leqslant3\delta .
\]
Integrate from $0$ and $1$, respectively, to obtain
\[
 f_s\leqslant-\eta\delta/2 \quad(\delta\leqslant s\leqslant2\delta),
 \qquad f_s\geqslant\eta\delta/2
          \quad(1-3\delta\leqslant s\leqslant1-2\delta).
\]
For $\varepsilon>0$ define
\[
 F_t(x)=\int_\delta^t e^{f_s(x)/\varepsilon}\,ds,\qquad
 \Omega=\{x:F_{2\delta}(x)<1<F_{1-2\delta}(x)\}.
\]
For small $\varepsilon$ and $x\in rK$,
\[
 F_{2\delta}(x)\leqslant\delta<1
   <\delta e^{\eta\delta/(2\varepsilon)}
   \leqslant F_{1-2\delta}(x),\qquad
 \partial_t F_t(x)=e^{f_t(x)/\varepsilon}>0.
\]
Hence $rK\subset\Omega$ and
\begin{equation}\label{eq:P}
 P:\Omega\to(2\delta,1-2\delta),\qquad F_{P(x)}(x)=1
\end{equation}
is smooth and unique. Each level
$P^{-1}(t)=\{F_t=1\}$ is closed in $\R^{2n}$.

At $x$ with $P(x)=t$ put
\[
 \bar{b}(x)=\int_\delta^t e^{f_s(x)/\varepsilon} b_s\,ds,\qquad
 \rho(x)=\varepsilon e^{f_t(x)/\varepsilon},\qquad U(x)=J\bar{b}(x).
\]
Since $\varepsilon\,d(F_{P(x)}(x))=\langle\bar{b},dx\rangle+\rho\,dP=0$,
\begin{equation}\label{eq:field}
 \nabla P=-\bar{b}/\rho,\qquad
 \iota_U\omega_0=\rho\,dP,\qquad
 \iota_{X_H}\omega_0=dH,\qquad U=\rho X_P .
\end{equation}

\subsection{A fixed section}
By \eqref{eq:d},
\[
 \zeta=\frac{b_{1-\delta}}{|b_{1-\delta}|},\qquad
 m=\min_{\delta\leqslant s\leqslant1-2\delta}
                  \omega_0(b_s,\zeta)>0 .
\]
Average with the probability measure in \eqref{eq:P} to obtain
\begin{equation}\label{eq:trans}
 \langle\zeta,U\rangle=\omega_0(\bar{b},\zeta)\geqslant m,
 \qquad |U|\leqslant\max_s|b_s|.
\end{equation}
Since $dP(U)=0$, bounded speed on closed levels gives a complete
flow $\varphi^u$. For $x\in\Omega$,
\[
 \frac{d}{du}\langle\zeta,\varphi^u(x)\rangle\geqslant m
 \ \Longrightarrow\
 u\longmapsto\langle\zeta,\varphi^u(x)\rangle
       \text{ is a diffeomorphism of }\R .
\]
Fix $h<-\max_{x\in K}|x|$ and put
\[
 \Pi=\{x:\langle\zeta,x\rangle=h\},\qquad
 E=\operatorname{span}\{\zeta,J\zeta\}^{\perp}.
\]
For $y\in E$ and $2\delta<t<1-2\delta$ the unique point
\[
 S(t,y)=h\zeta+y+\alpha(t,y)J\zeta\in\Pi\cap P^{-1}(t)
\]
depends smoothly on $(t,y)$. Indeed, with $x=h\zeta+y+\alpha J\zeta$,
\[
 \partial_\alpha f_s=-\omega_0(b_s,\zeta)\leqslant-m
 \quad(\delta\leqslant s\leqslant t)
 \ \Longrightarrow\
 F_t(x)\searrow0\ \text{from }+\infty,\quad
 \partial_\alpha F_t\leqslant-\frac{m}{\varepsilon}F_t .
\]
Since $\ker(\omega_0|_\Pi)=\R J\zeta$,
\[
 dS=dy+J\zeta\,d\alpha,\qquad
 S^*\omega_0=\omega_0|_E,\qquad \iota_{\partial_t}S^*\omega_0=0 .
\]
Unique transverse crossing gives a diffeomorphism
\[
 \Psi:\R\times(2\delta,1-2\delta)\times E\to\Omega,\qquad
 (u,t,y)\longmapsto\varphi^u(S(t,y)).
\]
Put
\begin{equation}\label{eq:Q}
 Q(u,t,y)=\int_0^u \rho(\Psi(v,t,y))\,dv .
\end{equation}
Then
\begin{equation}\label{eq:form}
                    \Psi^*\omega_0=dQ\wedge dt+\omega_0|_E .
\end{equation}
Indeed, by \eqref{eq:field} and $P\circ\Psi=t$,
\[
 \iota_{\partial_u}\Psi^*\omega_0=(\rho\circ\Psi)\,dt
    =\iota_{\partial_u}(dQ\wedge dt),\qquad
 \Psi|_{u=0}=S,\qquad Q|_{u=0}=0.
\]
By Cartan's formula,
\[
 \mathcal{L}_{\partial_u}(\Psi^*\omega_0-dQ\wedge dt)
      =d((\rho\circ\Psi)\,dt)-d((\rho\circ\Psi)\,dt)=0 .
\]
Restriction to $u=0$ gives \eqref{eq:form}. Thus
\[
 \Omega\longrightarrow\R^2\times E,\qquad
 \Psi(u,t,y)\longmapsto\bigl(Q(u,t,y),t,y\bigr)
\]
is symplectic and injective since $\partial_u Q=\rho\circ\Psi>0$.

\subsection{The time estimate}
Consider $x=\Psi(u,t,y)\in rK$. By \eqref{eq:trans} we can fix
$T>0$ independent of $\varepsilon$ such that
\[
 0<u\leqslant\frac{\max_{x'\in rK}\langle\zeta,x'\rangle-h}{m}
             \leqslant T .
\]
For $x_v=\Psi(v,t,y)$, $0\leqslant v\leqslant u$, \eqref{eq:trans} gives
\[
 \operatorname{dist}(x_v,rK)\leqslant |x_v-x|\leqslant T\max_s|b_s|
                         \qquad(0\leqslant v\leqslant u).
\]
On $\delta\leqslant s\leqslant t$, $2\delta\leqslant t\leqslant1-2\delta$,
choose $k\geqslant0$ independent of $\varepsilon$ with
\begin{equation}\label{eq:tilt}
 \omega_0(b_s,n_t+k b_t)\geqslant d_t
 \qquad (\delta\leqslant s\leqslant t,\ 2\delta\leqslant t\leqslant1-2\delta).
\end{equation}
Indeed, the quotient below extends to $s=t$ with value
$\omega_0(b_t,\dot{b}_t)=d_t$. By \eqref{eq:d} and compactness,
\[
 \min_{s\leqslant t}\frac{\omega_0(b_s,b_t)}{t-s}>0,\qquad
 d_t-\omega_0(b_s,n_t)
     \leqslant L^2(t-s)\leqslant k\,\omega_0(b_s,b_t)
\]
for sufficiently large $k$ in this range. Average \eqref{eq:tilt}
along $P=t$. Since $\partial_v x_v=J\bar{b}(x_v)$,
\begin{equation}\label{eq:increase}
 \frac{d}{dv}\bigl((\partial_t f_t)(x_v)+k f_t(x_v)\bigr)=
       \omega_0(\bar{b}(x_v),n_t+k b_t)\geqslant d_t .
\end{equation}

\begin{lemma}\label{lem:density}
There are constants $C_1,C>0$ such that, on all the above segments
and for sufficiently small $\varepsilon$,
\begin{equation}\label{eq:density}
 \begin{aligned}
 f_t(x_v)&\leqslant\varepsilon(C_1+|\log\varepsilon|),\\
 \rho(x_v)&\leqslant\bigl((\partial_t f_t)(x_v)+k f_t(x_v)\bigr)_+
                         +C\sqrt{\varepsilon},
 \end{aligned}
\end{equation}
where $w_+=\max\{w,0\}$.
\end{lemma}

\begin{proof}
Fix $x'=x_v$ and $\sqrt{\varepsilon}<\delta$. The distance
bound gives $|\partial_s^j f_s(x')|\leqslant C_j$ for $j=1,2$
and $0\leqslant s\leqslant1$. By \eqref{eq:P},
\[
 1\geqslant\int_{t-\varepsilon}^t e^{f_s(x')/\varepsilon}\,ds
   \geqslant\varepsilon e^{f_t(x')/\varepsilon-C_1}.
\]
If $f_t(x')<-\sqrt{\varepsilon}$, then $\rho(x')\leqslant\varepsilon$.
Otherwise for $t-\sqrt{\varepsilon}\leqslant s\leqslant t$,
\[
 \partial_s f_s(x')\leqslant\partial_t f_t(x')+C_2\sqrt{\varepsilon}
 \leqslant\bigl(\partial_t f_t(x')+k f_t(x')\bigr)_+
                             +(k+C_2)\sqrt{\varepsilon}.
\]
For any positive upper bound $b$ on these derivatives,
\begin{align*}
 1&\geqslant\int_{t-\sqrt{\varepsilon}}^t
               e^{(f_t(x')-b(t-s))/\varepsilon}\,ds
   =\frac{\rho(x')}{b}\bigl(1-e^{-b/\sqrt{\varepsilon}}\bigr),\\
 \rho(x')&\leqslant b+\frac{b}{e^{b/\sqrt{\varepsilon}}-1}
                   \leqslant b+\sqrt{\varepsilon}.
\end{align*}
Taking the preceding upper bound for $b$ gives \eqref{eq:density}.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:rectangle}]
Fix $0<\sigma<\min\{\eta/2,\min_{[2\delta,1-2\delta]}d_t\}$.
On $rK$, by \eqref{eq:margin} and \eqref{eq:density},
\[
 \partial_t f_t(x)+k f_t(x)\leqslant d_t-\eta+k\varepsilon(C_1+|\log\varepsilon|)
             \leqslant d_t-\sigma .
\]
Integrate \eqref{eq:increase} backwards from $x$ and apply
Lemma \ref{lem:density} in \eqref{eq:Q}. With $w=u-v$,
\begin{align*}
 0<Q(u,t,y)
 &\leqslant\int_0^u\bigl(d_t-\sigma-d_t(u-v)\bigr)_+\,dv
                     +CT\sqrt{\varepsilon}\\
 &\leqslant\int_0^{1-\sigma/d_t}(d_t-\sigma-d_tw)\,dw
                     +CT\sqrt{\varepsilon}\\
 &=\frac{(d_t-\sigma)^2}{2d_t}+CT\sqrt{\varepsilon}\\
 &\leqslant\frac{d_t}{2}-\frac{\sigma}{2}+CT\sqrt{\varepsilon}
             <\frac{d_t}{2}
\end{align*}
for $2CT\sqrt{\varepsilon}<\sigma$ (Figure \ref{fig:triangle}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \begin{scope}[x=1.48cm,y=1.48cm]
  \draw[hc line,black!52] (0,1) circle[radius=1];
  \draw[guide] (0,0)--(0,2);
  \draw[edge,-{Latex[length=1.9mm]}] (0,0)--({sin(60)},{1-cos(60)})
     node[right=3pt] {$b_s$};
  \draw[edge,-{Latex[length=1.9mm]}] (0,0)--({sin(120)},{1-cos(120)})
     node[right=3pt] {$b_t$};
  \pgfmathsetmacro{\zeang}{180-180/128}
  \coordinate (foot) at (\zeang:{cos(\zeang-120)});
  \draw[guide] (foot)--(120:1);
  \draw[axis] (0,0)--(120:1) node[above left] {$J b_s$};
  \draw[markline,-{Latex[length=1.9mm]}] (0,0)--(\zeang:1)
     node[left] {$\zeta$};
  \fill (0,0) circle[radius=1.05pt] node[below=2pt] {$0$};
  \draw[hc line] ($(foot)+(\zeang:.105)$)
       --($(foot)+(\zeang:.105)+({\zeang-90}:.105)$)
       --($(foot)+({\zeang-90}:.105)$);
  \node[dot] at (foot) {};
 \end{scope}
 \begin{scope}[xshift=4.70cm,x=3.95cm,y=2.86cm]
   \fill[hcblue!10] (0,0)--(0,.75)--(.75,0)--cycle;
   \draw[axis] (-.06,0)--(1.23,0) node[right] {$w$};
   \draw[axis] (0,-.065)--(0,1.17);
   \draw[guide] (0,1)--(1,0);
   \draw[edge] (0,.75)--(.75,0)--(1.10,0);
   \foreach \a/\b in {1/1,.75/{1-\sigma/d_t}}{
      \draw[hc line] (-.022,\a)--(.022,\a);
      \node[left=3pt] at (0,\a) {$\b$};
      \draw[hc line] (\a,-.025)--(\a,.025);
   }
   \node[below left=2pt] at (0,0) {$0$};
   \node[below=3pt] at (1,0) {$1$};
   \node[below=3pt] at (.75,0) {$1-\sigma/d_t$};
   \node[anchor=west] at (.59,.80) {$(1-\sigma/d_t-w)_+$};
   \draw[hc line] (.72,.7)--(.36,.39);
   \node[dot] at (.36,.39) {};
 \end{scope}
\end{tikzpicture}
\caption{Left, $b_s=(\sin 2\pi s,1-\cos 2\pi s)$ with $s=1/6$,
$t=1/3$ and $\delta=1/128$. The projection of $Jb_s$ on $\R\zeta$
gives $\langle Jb_s,\zeta\rangle>0$. Right, for the independent
choice $\sigma/d_t=1/4$ the normalized integrand has shaded area
$(1-\sigma/d_t)^2/2=9/32$.}
\label{fig:triangle}
\end{figure}

By \eqref{eq:d} the omitted intervals have positive integral.
Choose
\[
              \frac{1}{2}\int_{2\delta}^{1-2\delta} d_t\,dt<a<c_{\mathrm{EHZ}}(K).
\]
On $2\delta<t<1-2\delta$, $0<Q<d_t/2$, put
\begin{align*}
 (q,p)&=\left(\frac{2Q}{d_t},\,\frac{1}{2}\int_{2\delta}^t d_s\,ds\right)
                \in(0,1)\times(0,a),\\
 dq\wedge dp&=\left(\frac{2}{d_t}\,dQ-\frac{2Q\dot{d}_t}{d_t^2}\,dt\right)
                    \wedge\frac{d_t}{2}\,dt=dQ\wedge dt .
\end{align*}
Since $dp/dt>0$, this embeds the strip. Its preimage in $\Omega$
is open and contains $rK$. Extend by a unitary map
$E\to\C^{n-1}$.
\end{proof}

\subsection{Varying the parameters}
Fix $h$. The chart depends on $(\tau,\delta,\varepsilon)$
and a unitary frame of $E$. Only its estimates involve $r$.

\begin{lemma}\label{lem:family}
Let $0<r_1<r_2<\cdots$ tend to one. There are symplectic embeddings
$f_j$ of neighborhoods of $r_jK$ into $R(c_{\mathrm{EHZ}}(K))$ such that $f_j$ and
$f_{j+1}$ are symplectically isotopic on a common neighborhood
of $r_jK$ through embeddings into $R(c_{\mathrm{EHZ}}(K))$.
\end{lemma}

\begin{proof}
Choose decreasing sequences $\eta_j,\tau_j,\delta_j\downarrow0$
such that $0<\eta_j<(1-r_j)c_{\mathrm{EHZ}}(K)$ and \eqref{eq:params}
holds for each triple. For $0\leqslant u\leqslant1$ put
\[
 (\tau,\delta)=(1-u)(\tau_j,\delta_j)+u(\tau_{j+1},\delta_{j+1}).
\]
Equation \eqref{eq:params} still holds with $\eta_j$. For fixed $j$,
compactness and \eqref{eq:d} give, on this segment and the ranges
of \eqref{eq:trans} and \eqref{eq:tilt},
\[
 \inf_u m>0,\qquad \inf_{u,t}d_t>0,\qquad
 \inf_{u,s<t}\frac{\omega_0(b_s,b_t)}{t-s}>0,\qquad
 \sup_u\|\gamma_\tau\|_{C^2}<\infty .
\]
Indeed $\tau\geqslant\tau_{j+1}>0$ and $\delta\geqslant\delta_{j+1}>0$.
Thus $T,k,C_1,C,\sigma$ can be fixed along the segment.
Take $\varepsilon_j\downarrow0$ successively so that
\[
 0<\varepsilon\leqslant\varepsilon_j
 \ \Longrightarrow\
 F_{2\delta}<1<F_{1-2\delta},\qquad 0<Q<d_P/2
       \quad\text{on }r_jK
\]
throughout that segment. Use $\varepsilon=(1-u)\varepsilon_j+
u\varepsilon_{j+1}$.

For the orthogonal projections $\pi_{E(u)}$, transport the
initial unitary frame by
\[
 \dot{e}_\ell=[\dot{\pi}_{E(u)},\pi_{E(u)}]e_\ell .
\]
Differentiating $\pi_{E(u)}^2=\pi_{E(u)}$ gives
$\pi_{E(u)}\dot{\pi}_{E(u)}\pi_{E(u)}=0$. Hence
$\pi_{E(u)}e_\ell$ solves the same equation as $e_\ell$
with the same initial value. The commutator is skew-adjoint
and commutes with $J$, so
\[
 \frac{d}{du}\langle e_\ell,e_i\rangle=
 \frac{d}{du}\langle Je_\ell,e_i\rangle=0.
\]
Continue the frame at each joint. By \eqref{eq:trans} the crossing
time is smooth in $(u,x)$. The strict inequalities hold near
$[0,1]\times r_jK$, so compactness gives a smooth isotopy
\[
 f_{j,u}:V_j\hookrightarrow R(c_{\mathrm{EHZ}}(K)),\qquad
 r_jK\subset V_j,\quad f_{j,0}=f_j|_{V_j},\quad f_{j,1}=f_{j+1}|_{V_j}
\]
on a common open convex neighborhood $V_j$ of $r_jK$.
\end{proof}

\section{The cylinder and displacement energy}\label{sec:consequences}

\subsection{Extension and exhaustion}
For smooth star-shaped sets see \cite[Remark 1.5]{Edt}.

\begin{lemma}\label{lem:extension}
Let $V$ be an open convex neighborhood of a convex body $K$, and
let $f_s:V\to U$, $0\leqslant s\leqslant1$, be a smooth isotopy
of symplectic embeddings into an open subset $U\subset\R^{2n}$.
There is a compactly supported Hamiltonian diffeomorphism $\Phi$
of $U$ with $\Phi\circ f_0=f_1$ near $K$.

Every symplectic embedding of a neighborhood of $K$ into $\R^{2n}$
agrees near $K$ with a compactly supported Hamiltonian
diffeomorphism of $\R^{2n}$.
\end{lemma}

\begin{proof}
Fix $x_*\in\inter K$. On $f_s(V)$ put
$Y_s=(\partial_s f_s)\circ f_s^{-1}$. Then
\begin{align*}
 d\bigl(f_s^*(\iota_{Y_s}\omega_0)\bigr)&=\partial_s(f_s^*\omega_0)=0,\\
 h_s(x)&=\int_0^1
   \bigl(f_s^*(\iota_{Y_s}\omega_0)\bigr)_{x_*+r(x-x_*)}(x-x_*)\,dr,\\
 dh_s&=f_s^*(\iota_{Y_s}\omega_0).
\end{align*}
For $\chi\in C^\infty_c(V)$ equal to one near $K$, set
\[
 H_s(y)=
 \begin{cases}
  (\chi h_s)(f_s^{-1}(y)),& y\in f_s(V),\\
  0,&y\in U\setminus f_s(V).
 \end{cases}
\]
The map $(s,x)\mapsto(s,f_s(x))$ is a diffeomorphism onto its
relatively open image. The track of $\operatorname{supp}\chi$
is compact there, so $H_s$ is smooth with common compact support.
Near $K$ its flow $\Phi_s$ satisfies
\[
 X_{H_s}\circ f_s=Y_s\circ f_s=\partial_s f_s
 \ \Longrightarrow\ \Phi_s\circ f_0=f_s.
\]

For a single embedding $f$ restrict to a convex neighborhood
$V$ of $K$ and put
\begin{align*}
 f_s(x)&=f(x_*)+\int_0^1 Df(x_*+us(x-x_*))(x-x_*)\,du\\
       &=f(x_*)+\frac{f(x_*+s(x-x_*))-f(x_*)}{s}
                        \qquad(s>0).
\end{align*}
Thus $f_s$ is injective and $D_x f_s=Df(x_*+s(x-x_*))$,
also at $s=0$. For $S=Df(x_*)$,
\[
 J^{-1}(S^{\mathsf{T}}S)J=(S^{\mathsf{T}}S)^{-1}
 \ \Longrightarrow\ (S^{\mathsf{T}}S)^{u/2}\in\Sp(2n,\R)
 \quad(0\leqslant u\leqslant1).
\]
By unitary diagonalization choose $B^*=-B$ with
$e^B=S(S^{\mathsf{T}}S)^{-1/2}\in\mathrm{U}(n)$. Then
\begin{align*}
 g_u(x)&=e^{uB}(S^{\mathsf{T}}S)^{u/2}x+u(f(x_*)-Sx_*),\\
 g_0&=\mathrm{id},\qquad g_1(x)=f(x_*)+S(x-x_*)=f_0(x).
\end{align*}
Concatenate $g_u$ and $f_s$, constant near the joint after
reparametrization. Apply the first part with $U=\R^{2n}$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:cylinder}]
Translate $K$ so that $0\in\inter K$. Following Pelayo and V\~{u} Ng\d{o}c
\cite[arXiv version 3, Theorem 4.3 and Lemma 4.6]{PV}, we construct
\[
                   F:\inter K\longrightarrow R(c_{\mathrm{EHZ}}(K)).
\]
Apply Lemma \ref{lem:extension} to the reversed isotopy $f_{j,1-u}$
on $V_j$ from Lemma \ref{lem:family}, with $U=R(c_{\mathrm{EHZ}}(K))$.
The compactly supported Hamiltonian diffeomorphism $\Phi_j$ makes the square commute.
\[
\begin{tikzpicture}[every node/.style={hc label,inner sep=3.5pt},baseline=(current bounding box.center)]
  \node (tl) at (0,0) {$r_j K$};
  \node (tr) at (5.4,0) {$r_{j+1} K$};
  \node (bl) at (0,-1.92) {$R(c_{\mathrm{EHZ}}(K))$};
  \node (br) at (5.4,-1.92) {$R(c_{\mathrm{EHZ}}(K))$};
  \draw[axis] (tl)--(tr) node[midway,above=1pt] {inclusion};
  \draw[axis] (tl)--(bl) node[midway,left] {$f_j$};
  \draw[axis] (tr)--(br) node[midway,right] {$f_{j+1}$};
  \draw[edge,-{Latex[length=1.8mm]}] (br)--(bl) node[midway,above] {$\Phi_j$};
\end{tikzpicture}
\]
Since $\Phi_j\circ f_{j+1}=f_j$ near $r_jK$, we can set
\begin{align*}
 F_1&=f_1,\qquad F_{j+1}=\Phi_1\circ\cdots\circ\Phi_j\circ f_{j+1}
             \quad\Longrightarrow\quad F_{j+1}|_{r_jK}=F_j|_{r_jK},\\
 F|_{r_j\inter K}&=F_j|_{r_j\inter K},\qquad
                        \inter K=\bigcup_j r_j\inter K .
\end{align*}
Each pair of points lies in some $r_j\inter K$, where $F$ agrees
with the symplectic embedding $F_j$.

For $a>0$ the map in Figure \ref{fig:polar} is injective and symplectic.
\begin{align*}
 (0,1)\times(0,a)&\longrightarrow\{z_1\in\C:\pi|z_1|^2<a\},\\
 (q,p)&\longmapsto z_1=\sqrt{\frac{aq}{\pi}}\exp(2\pi i p/a),\\
 d\left(\frac{|z_1|^2}{2}\right)\wedge d\arg z_1
   &=\frac{a}{2\pi}\,dq\wedge\frac{2\pi}{a}\,dp=dq\wedge dp.
\end{align*}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \begin{scope}[x=3.6cm,y=3.6cm]
  \fill[hcblue!13] (.25,.25) rectangle (.50,.5);
  \draw[hc line] (0,0)--(0,1) (1,0)--(1,1);
  \foreach \v in {.25,.50,.75}{
    \draw[edge] (\v,0)--(\v,1);
    \draw[markline] (0,\v)--(1,\v);
  }
  \draw[guide,line width=.65pt] (0,0)--(1,0) (0,1)--(1,1);
  \node[below left=2pt] at (0,0) {$0$};
  \node[below=2pt] at (.25,0) {$\tfrac{1}{4}$};
  \node[below=2pt] at (.5,0) {$\tfrac{1}{2}$};
  \node[below=2pt] at (.75,0) {$\tfrac{3}{4}$};
  \node[below=2pt] at (1,0) {$1$};
  \node[left=2pt] at (0,1) {$a$};
  \node[left=2pt] at (0,.5) {$a/2$};
  \node[left=2pt] at (0,.25) {$a/4$};
  \node[above=3pt] at (0,1) {$p$};
  \node[right=3pt] at (1,0) {$q$};
 \end{scope}
 \draw[axis] (4.10,1.80)--(7.10,1.80)
   node[midway,above=4pt] {$\pi|z_1|^2=aq$}
   node[midway,below=4pt] {$\arg z_1=2\pi p/a$};
 \begin{scope}[xshift=9.52cm,yshift=1.8cm]
  \pgfmathsetmacro{\Rad}{1.8*sqrt(.5)}
  \fill[hcblue!13] (90:\Rad) arc[start angle=90,end angle=180,radius=\Rad]
     --(180:.9) arc[start angle=180,end angle=90,radius=.9]--cycle;
  \foreach \v in {.25,.50,.75}{
    \draw[edge] (0,0) circle[radius={1.8*sqrt(\v)}];
  }
  \foreach \t in {90,180,270}{\draw[markline] (0,0)--(\t:1.8);}
  \draw[hc line] (0,0) circle[radius=1.8cm];
  \draw[guide,line width=.65pt,preaction={draw=white,line width=2pt}] (0,0)--(1.8,0);
  \draw[hc line,fill=white] (0,0) circle[radius=1.7pt];
  \node[above left=1pt] at (0,0) {$0$};
  \node[right=2pt] at (1.8,0) {$\sqrt{a/\pi}$};
 \end{scope}
\end{tikzpicture}
\caption{The open rectangle maps onto the disk slit along the
nonnegative real axis. Blue lines of constant $q$ give circles
minus one point. Lines of constant $p$ give open radii. Each of
the sixteen regions has area $a/16$.}
\label{fig:polar}
\end{figure}

Apply this map to the first two coordinates of $F$ with
$a=c_{\mathrm{EHZ}}(K)$ and precompose with the initial translation.
Section \ref{sec:introduction} gives the reverse inequality, so
$c_{\mathrm{Z}}(K)=c_{\mathrm{EHZ}}(K)$.

For $a>c_{\mathrm{EHZ}}(K)$ choose $0<r<1$ with
$c_{\mathrm{EHZ}}(K)/r^2<a$. On $r^{-1}\inter K\supset K$,
\begin{gather*}
 (q,p,y)=r^{-1}F(rx)
 \ \longmapsto\ (rq,p/r,y)\in R\bigl(c_{\mathrm{EHZ}}(K)/r^2\bigr)
 \subset R(a),\\
 D_x\bigl(r^{-1}F(rx)\bigr)=DF(rx),\qquad
 d(rq)\wedge d(p/r)=dq\wedge dp .
\end{gather*}
Precompose with the initial translation, apply the planar map and use
Lemma \ref{lem:extension}.
\end{proof}

\subsection{Normalized capacities and displacement}
\begin{corollary}\label{cor:energy}
For every convex body $K$ and every normalized symplectic capacity
$c$ one has
\[
                 c(K)\leqslant c_{\mathrm{EHZ}}(K)=e(K),
\]
where $e(K)$ denotes the displacement energy in $\R^{2n}$.
\end{corollary}

\begin{proof}
For $c$ monotone under symplectic embeddings use
$c(K)=c(\inter K)$. For $c$ monotone under global
symplectomorphisms use the ambient assertion of
Theorem \ref{thm:cylinder}. In either case normalization gives
\[
 c(K)\leqslant c(Z(a))=a\quad(a>c_{\mathrm{EHZ}}(K))
 \ \Longrightarrow\ c(K)\leqslant c_{\mathrm{EHZ}}(K).
\]
One may use $\overline{Z(a)}$ for closed-cylinder normalization.

For $H\in C^\infty_c([0,1]\times\R^{2n})$ let $\Phi_H^s$ be its flow.
The sharp energy-capacity inequality on Stein manifolds
\cite[Corollary 1.2]{Usher} gives
\[
 c_{\mathrm{HZ}}(\inter K)\leqslant e(K)
 =\inf_{\Phi_H^1(K)\cap K=\varnothing}
     \int_0^1(\max H_s-\min H_s)\,ds ,
\]
since every such $H$ displaces each compact subset of $\inter K$.

For $a>c_{\mathrm{EHZ}}(K)$ the proof of Theorem \ref{thm:cylinder}
and Lemma \ref{lem:extension} give an ambient symplectomorphism
$\Psi$ with $\Psi(K)\subset R(a)$. Take
$0\leqslant\chi\leqslant1$ compactly supported in $0<p<a$,
equal to one near $\Psi(K)+[0,1]e_q$. For $H(q,p,y)=\chi(q,p,y)(p-a/2)$,
\[
 X_H=e_q\ \text{on this track},\qquad
 \Phi_H^1(\Psi(K))=\Psi(K)+e_q,\qquad
 |H|\leqslant a/2 .
\]
Since $\Psi(K)\subset\{0<q<1\}$,
\[
 \Phi_{H\circ\Psi}^1(K)=\Psi^{-1}(\Psi(K)+e_q)
   \subset\R^{2n}\setminus K,\qquad
 e(K)\leqslant\max H-\min H\leqslant a .
\]
Let $a\downarrow c_{\mathrm{EHZ}}(K)$.
\end{proof}

For centrally symmetric bodies, Corollary \ref{cor:energy} reduces
\cite[Section 1.1, Question 1]{HO} to one inequality. Indeed,
since $c_{\mathrm{HZ}}$ is normalized,
\[
 \bigl[c(K)^n\leqslant n!|K|\ \text{for every normalized }c\bigr]
 \iff c_{\mathrm{EHZ}}(K)^n\leqslant n!|K|,
\]
where $|K|$ is Euclidean volume.

Let $P$ be a regular pentagon of circumradius one. For the Lagrangian product
$K=P\times R_{-\pi/2}P$ with $R_{-\pi/2}(u,v)=(v,-u)$, \cite[Proposition 1.4]{HO} gives
\[
 |K|=\left(\frac{5}{2}\sin\frac{2\pi}{5}\right)^2,\qquad
 c_{\mathrm{EHZ}}(K)=2\cos\frac{\pi}{10}\left(1+\cos\frac{\pi}{5}\right).
\]
Since $\sin(2\pi/5)=\cos(\pi/10)$ and
$\cos(\pi/5)=(1+\sqrt{5})/4$, it follows that
\[
 \frac{c_{\mathrm{EHZ}}(K)^2}{2|K|}
      =\frac{8}{25}\left(1+\cos\frac{\pi}{5}\right)^2
      =\frac{3+\sqrt{5}}{5}>1 .
\]
For the Gromov width,
\begin{align*}
 B(a)\hookrightarrow\inter K\ \text{symplectically}
    &\ \Longrightarrow\ a^2/2\leqslant |K|,\\
 c_{\mathrm{G}}(K)=\sup\{a:B(a)\hookrightarrow\inter K\}
    &\leqslant\sqrt{2|K|}< c_{\mathrm{EHZ}}(K)=c_{\mathrm{Z}}(K).
\end{align*}

\subsection{The closed cylinder}

\begin{proposition}\label{prop:closed}
Let $f$ be a symplectic embedding of a neighborhood of $K$ with
\[
                         f(K)\subset\overline{Z(c_{\mathrm{EHZ}}(K))}.
\]
Then $f(\partial K)$ contains a characteristic circle of
$\partial Z(c_{\mathrm{EHZ}}(K))$. Its preimage is a smooth regular
generalized systole of $K$. In particular, no such embedding
exists for $K=[-1,1]^{2n}$.
\end{proposition}

\begin{proof}
Following \cite[Lemma 2.2]{Ops}, suppose
$C=f(K)\cap\partial Z(c_{\mathrm{EHZ}}(K))$ contains no full
circle. In coordinates $(\theta,z')=(\arg z_1,z')$ choose a
finite cover of its projection by $V_i\subset\C^{n-1}$ with
\[
 (I_i\times V_i)\cap C=\varnothing,\qquad
 g_i\in C^\infty_c(I_i),\quad g_i\geqslant0,\quad
 \int_0^{2\pi}g_i(\theta)\,d\theta=2\pi ,
\]
using open arcs $I_i$ missing the corresponding fibers and
compactness of $C$. Add the complement of the projection with
$g_0=1$. For a subordinate partition of unity $\chi_i(z')$ put
\[
 g(\theta,z')=\sum_i \chi_i(z')g_i(\theta),\qquad
 H(\theta,z')=\int_0^\theta (g(u,z')-1)\,du .
\]
The two properties illustrated in Figure \ref{fig:gap} are
\[
 \int_0^{2\pi}(g(\theta,z')-1)\,d\theta=0,\qquad
 \partial_\theta H|_C=-1 .
\]
Extend the periodic $H$ radially and cut it off compactly,
unchanged near $C$. On $C$,
\[
 dx_1\wedge dy_1=d(|z_1|^2/2)\wedge d\theta
 \ \Longrightarrow\
 d(\pi|z_1|^2)(X_H)=2\pi\partial_\theta H=-2\pi .
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \begin{scope}[x=1.69cm,y=1.69cm]
  \draw[guide] (0,1) arc[start angle=90,end angle=270,radius=1];
  \draw[edge,line width=1pt] (0,-1) arc[start angle=-90,end angle=90,radius=1];
  \draw[markline,line width=1pt] (135:1) arc[start angle=135,end angle=225,radius=1];
  \foreach \ang in {-60,-30,0,30,60}
    \draw[axis] (\ang:.98)--(\ang:.63);
  \foreach \ang in {90,135,225,270}
    \node[dot] at (\ang:1) {};
  \node[above=3pt] at (0,1) {$\pi/2$};
  \node[below=3pt] at (0,-1) {$3\pi/2$};
  \node[above left=2pt] at (135:1) {$3\pi/4$};
  \node[below left=2pt] at (225:1) {$5\pi/4$};
  \node[left=3pt] at (-1,0) {$\operatorname{supp}g_i$};
  \node[right=3pt] at (1,0) {$0$};
  \node at (0,0) {$z_1=0$};
 \end{scope}
 \begin{scope}[xshift=3.72cm,x=6.06cm,y=4.42cm]
  \fill[black!5] (.25,-.426) rectangle (.75,.425);
  \draw[axis] (-.045,0)--(1.10,0) node[right] {$s$};
  \draw[axis] (0,-.46)--(0,.504) node[above] {$H(2\pi s)/(2\pi)$};
  \foreach \x in {.25,.75}\draw[guide] (\x,-.426)--(\x,.425);
  \draw[guide] (0,-.375)--(.375,-.375)--(.375,0)
               (0,.375)--(.625,.375)--(.625,0);
  \draw[edge] (0,0)--(.375,-.375) (.625,.375)--(1,0);
  \draw[markline] (.375,-.375)--(.625,.375);
  \foreach \x/\y in {0/0,.375/-.375,.625/.375,1/0}
    \node[dot] at (\x,\y) {};
  \node[below left=2pt] at (0,0) {$0$};
  \node[left=3pt] at (0,.375) {$3/8$};
  \node[left=3pt] at (0,-.375) {$-3/8$};
  \node[below=2pt] at (1,0) {$1$};
  \node[above=2pt] at (.375,0) {$3/8$};
  \node[below=2pt] at (.625,0) {$5/8$};
  \node[above=3pt] at (.5,.425) {$1/4<s<3/4$};
 \end{scope}
\end{tikzpicture}
\caption{One fiber with $I_i=(\pi/2,3\pi/2)$. Before smoothing,
$g_i(2\pi s)=4\,\mathbf{1}_{[3/8,5/8]}(s)$ and the primitive
has slopes $-1,3,-1$. Periodic convolution of radius $<1/8$
in $s$ preserves the mean and the slope $-1$ off the gap.}
\label{fig:gap}
\end{figure}

By compactness, for small $s>0$,
\[
 \max_{x\in f(K)}\pi|(\Phi_H^s(x))_1|^2<c_{\mathrm{EHZ}}(K),
\]
contrary to Theorem \ref{thm:cylinder}. The resulting circle lies
in $f(\partial K)$ by openness of $f(\inter K)$.

For its positive parametrization $\dot{z}=(2\pi i z_1,0)$ put
$\beta=f^{-1}\circ z$. Symplecticity and maximality on $K$ give
\[
 -J\dot{\beta}=Df(\beta)^{\mathsf{T}}(-J\dot{z})
     =\nabla(\pi|f_1|^2)(\beta)\in N_K(\beta)\setminus\{0\}.
\]
On a convex neighborhood of $K$, $f^*\lambda_0-\lambda_0$ is exact.
Hence $\mathcal{A}(\beta)=\mathcal{A}(z)=c_{\mathrm{EHZ}}(K)$.

For $K=[-1,1]^{2n}$, $h_K(v)=\|v\|_{\ell_1}$. For a generalized
characteristic $\gamma=(x,y)$,
\[
 \sum_i(\|\dot{x}_i\|_{L^1}+\|\dot{y}_i\|_{L^1})=2\mathcal{A}(\gamma),
 \quad
 \left\|x_i-\frac{\max x_i+\min x_i}{2}\right\|_\infty
  =\frac{\max x_i-\min x_i}{2}\leqslant\frac{\|\dot{x}_i\|_{L^1}}{4},
\]
by variation on both arcs between the extrema. Thus
\begin{align*}
 \mathcal{A}(\gamma)=\sum_i\int_0^1 x_i\dot{y}_i\,dt
   &\leqslant \frac{1}{4}\sum_i\|\dot{x}_i\|_{L^1}\|\dot{y}_i\|_{L^1}\\
   &\leqslant\frac{1}{16}\sum_i(\|\dot{x}_i\|_{L^1}+\|\dot{y}_i\|_{L^1})^2
   \leqslant\frac{\mathcal{A}(\gamma)^2}{4}.
\end{align*}
A coordinate square with the other coordinates zero realizes
action four. Equality leaves just one nonconstant coordinate pair.
For a smooth regular systole \eqref{eq:normal} holds everywhere, so
\[
 \dot{x}_i\ne0\Rightarrow |y_i|=1\Rightarrow\dot{y}_i=0,
 \qquad
 \dot{y}_i\ne0\Rightarrow |x_i|=1\Rightarrow\dot{x}_i=0 .
\]
A continuous nonzero velocity on these two axes stays on one ray,
contradicting closure.
\end{proof}

\section{When is a linear projection sharp?}\label{sec:projections}

Let $\pi_k:\C^n\to\C^k$ discard the last $n-k$ coordinates.
For $S\in\Sp(2n,\R)$, openness gives
\[
 S(\inter K)\subset\inter(\pi_k SK)\times\C^{n-k}
 \ \Longrightarrow\ c_{\mathrm{Z}}(K)\leqslant c_{\mathrm{Z}}(\pi_k SK)
\]
by extending a cylinder embedding by the identity.
For the projection inequality for the dual capacity see
\cite[Theorem 4.1(iv)]{AM}. Let $\aff z$ be the affine span
of the image of $z$.

\begin{theorem}\label{thm:projection}
Let $K$ be a convex body in $\R^{2n}$ and $1\leqslant k\leqslant n$.
Then
\[
       \inf_{S\in\Sp(2n,\R)}c_{\mathrm{Z}}(\pi_k SK)=c_{\mathrm{Z}}(K)
\]
if and only if $\partial K$ has a generalized systole $\gamma$ with
$\dim\aff\gamma\leqslant2k$. For a fixed $S$, equality holds if
and only if some generalized systole is contained in a translate
of $S^{-1}(\C^k\times\{0\})$.
\end{theorem}

\begin{proof}
Translate $K$ so that $0\in\inter K$. Put $V_S=S^{-1}(\C^k\times\{0\})$.
For $z$ in $V_S$ and $Sz=(w,0)$,
\begin{align*}
 \mathcal{A}(w)&=\mathcal{A}(z),\\
 h_{\pi_k SK}(-J\dot{w})
   &=h_K\bigl(S^{\mathsf{T}}(-J\dot{w},0)\bigr)=h_K(-J\dot{z}).
\end{align*}
By Theorem \ref{thm:cylinder} and Lemma \ref{lem:dual},
\[
 c_{\mathrm{Z}}(\pi_k SK)
 =\min_{\substack{\mathcal{A}(z)=1\\ z(t)\in V_S}}\mathcal{E}_K(z)
 \geqslant\min_{\mathcal{A}(z)=1}\mathcal{E}_K(z)
 =c_{\mathrm{Z}}(K).
\]
Equality means that a minimizer takes values in $V_S$.
The equality case in Lemma \ref{lem:dual} gives the fixed-$S$ assertion.

Suppose $c_{\mathrm{Z}}(\pi_k S_j K)\to c_{\mathrm{Z}}(K)$.
Take mean-zero minimizers $z_j$ in $V_{S_j}$. By the compactness
in Lemma \ref{lem:dual} and in the real Grassmannian, pass to
\[
 z_j\to z\text{ uniformly},\quad z_j\rightharpoonup z\text{ in }W^{1,2},
 \quad \operatorname{pr}_{V_{S_j}}\to\operatorname{pr}_V
\]
for the orthogonal projections onto a sequence of $2k$-planes
and its limit. Then
\[
 z=\lim_j\operatorname{pr}_{V_{S_j}}z_j=\operatorname{pr}_V z,\qquad
 \mathcal{A}(z)=1,\qquad
 \mathcal{E}_K(z)\leqslant\liminf_j\mathcal{E}_K(z_j)=c_{\mathrm{EHZ}}(K).
\]
Thus a generalized systole lies in a translate of $V$.

Conversely, take a minimizing loop $z$ in a real $2k$-plane $V$
by translating and rescaling such a systole. For a basis $(v_i)$ of $V$,
\[
 T\longmapsto\det\bigl(\omega_0(Tv_i,Tv_j)\bigr)_{i,j=1}^{2k}
\]
is a polynomial nonzero when $T$ carries $V$ isomorphically onto
$\C^k\times\{0\}$. Its zero set has empty interior. By symplectic
basis extension there are invertible $T_j\to I$ and
$S_j\in\Sp(2n,\R)$ with $T_jV=V_{S_j}$. Hence
\begin{align*}
 &\mathcal{A}(T_jz)\to1,\qquad
 \frac{T_jz}{\sqrt{\mathcal{A}(T_jz)}}\to z\quad\text{in }W^{1,2},\\
 &c_{\mathrm{Z}}(K)\leqslant c_{\mathrm{Z}}(\pi_k S_jK)
 \leqslant\frac{\mathcal{E}_K(T_jz)}{\mathcal{A}(T_jz)}
 \longrightarrow c_{\mathrm{Z}}(K)
\end{align*}
by Lipschitz continuity of $h_K$.
\end{proof}

For $k=1$, Stokes' theorem on smooth planar bodies,
\eqref{eq:approx} and Theorem \ref{thm:cylinder} give
$c_{\mathrm{Z}}(\pi_1 SK)=|\pi_1 SK|$. Thus for the linearized
cylindrical capacity \cite[Definition 2.4]{GO},
\[
 \inf_{S\in\Sp(2n,\R)}|\pi_1 SK|=c_{\mathrm{Z}}(K)
 \iff \partial K\text{ has a planar generalized systole}.
\]
A plane carrying positive action is symplectic, so equality
is then attained.

\begin{example}\label{ex:shears}
For each $n\geqslant2$ there are smooth uniformly convex bodies
$K=-K$ arbitrarily $C^\infty$-close to the unit ball such that
\[
           \inf_{S\in\Sp(2n,\R)}c_{\mathrm{Z}}(\pi_k SK)>c_{\mathrm{Z}}(K)
                  \quad\text{for every }1\leqslant k<n .
\]
Start with the ellipsoid
\[
 K_0=\{H\leqslant1\},\qquad H(z)=|z_1|^2+
 \sum_{j=2}^n |z_j|^2/a_j,\qquad a_j>1 .
\]
On $H=1$, $\lambda_0(-X_H)=H=1$, and the positive flow is
\[
 z(t)=(e^{2it}z_1,e^{2it/a_2}z_2,\ldots,e^{2it/a_n}z_n).
\]
If $z_j\ne0$ for some $j>1$ then every period is at least
$\pi a_j>\pi$. The first circle is the unique systole up to parametrization.

For $\mu>0$ put $F(x)=\mu\sum_{j=2}^n x_j x_1^{2j-1}$ and apply
successively the shears
\[
        (x,y)\longmapsto (x,y+\nabla F(x)),\qquad
        (x,y)\longmapsto (x+\nabla F(y),y).
\]
Write $\Psi_\mu$ for the composition. Since $F$ is even and
$D^2 F$ symmetric,
\[
 \Psi_\mu(-z)=-\Psi_\mu(z),\quad \Psi_\mu^*\omega_0=\omega_0,\quad
 H\circ\Psi_\mu^{-1}\xrightarrow[\mu\to0]{C^2}H
\]
on a fixed ball containing $K=\Psi_\mu(K_0)$.
Thus $D^2(H\circ\Psi_\mu^{-1})>0$ there for small $\mu$.
As $\mu\to0$, $a_j\to1$, the boundaries converge smoothly to
the unit sphere.

The change of primitive is exact, so the unique systole is
$\Psi_\mu(e^{i\theta},0,\ldots,0)$, with
\begin{align*}
 y_1&=\sin\theta,\qquad
 x_j=\mu\sin^{2j-1}\theta,\qquad
 y_j=\mu\cos^{2j-1}\theta\quad (2\leqslant j\leqslant n),\\
 x_1&=\cos\theta+\mu^2\sum_{j=2}^n(2j-1)
                   \sin^{2j-2}\theta\cos^{2j-1}\theta .
\end{align*}
If a linear combination of the coordinates is constant,
the half-turn $\theta\mapsto\theta+\pi$ forces the constant to be zero.
Reflection $\theta\mapsto-\theta$ gives
\[
 \begin{array}{ll}
 \text{odd} &\sin\theta,\ \mu\sin^3\theta,\ldots,\mu\sin^{2n-1}\theta,\\
 \text{even} &x_1,\ \mu\cos^3\theta,\ldots,\mu\cos^{2n-1}\theta .
 \end{array}
\]
As a polynomial in $\cos\theta$, $x_1$ has linear coefficient one.
Both lists are independent, giving full affine span.
Apply Theorem \ref{thm:projection}.

For $n=3$ the first shear alone gives
$\cos\theta,\sin\theta,\mu\cos^3\theta,\mu\cos^5\theta$
as nonzero coordinates. Hence
\[
 \aff\gamma=\{x_2=x_3=0\},\qquad
 \dim\aff\gamma=4,\qquad \operatorname{rank}(\omega_0|_{\aff\gamma})=2.
\]
Thus for $k=2$ the infimum equals $c_{\mathrm{Z}}(K)$ and is unattained.
\end{example}

\begin{example}\label{ex:crossings}
In $\R^4$ apply $(x,y)\mapsto(x,y+\nabla F(x))$ with
$F(x)=\mu x_1^2x_2$ to the ellipsoid of Example \ref{ex:shears}
with $a_2=2$ and $0<\mu\leqslant1/8$. In the order $(x_1,x_2,y_1,y_2)$,
put $v=y-\nabla F(x)$. Then
\[
 K=\{H(x,v)\leqslant1\},\qquad
 H(x,v)=x_1^2+x_2^2/2+v_1^2+v_2^2/2 .
\]
On the box $|x_1|\leqslant1$, $|x_2|\leqslant\sqrt{2}$,
$|y_1|\leqslant3/2$, $|y_2|\leqslant7/4$ containing $K$,
$|v_i|<2$. The second differential in $(x,y)$ is
\[
 2(dv_1)^2+(dv_2)^2+
 dx^{\mathsf{T}}
 \begin{pmatrix}
 2-2\mu v_2&-4\mu v_1\\ -4\mu v_1&1
 \end{pmatrix}dx .
\]
Thus $K$ is uniformly convex since the determinant satisfies
\[
  2-2\mu v_2-16\mu^2 v_1^2>2-4\mu-64\mu^2\geqslant1/2.
\]
The image systole has constant action density $\pi$,
\[
 \gamma(t)=(\cos\theta,0,\sin\theta,\mu\cos^2\theta),\qquad
 \theta=2\pi t .
\]
At $X=(1-\mu^4,\mu^2,\mu^3,\mu(1-\mu^4)^2)$,
\begin{align*}
 v&=(\mu^3(2\mu^4-1),0),\\
 H(x,v)-1&=(1-\mu^4)^2+\mu^4/2+\mu^6(2\mu^4-1)^2-1\\
 &\leqslant-\mu^4(3/2-\mu^4-\mu^2)<0 .
\end{align*}
For $\tau=0$ and $w=\cot(\theta/2)$,
\begin{align*}
 f_t(X)&=-\mu^4\sin\theta+\mu^3(1-\cos\theta)-\mu^3\sin^2\theta,\\
 \frac{f_t(X)}{\mu^3(1-\cos\theta)}
 &=\frac{1-w^2}{1+w^2}-\mu w
=-\frac{\mu w^3+w^2+\mu w-1}{1+w^2}.
\end{align*}
The signs follow from
\[
 \renewcommand{\arraystretch}{1.25}
 \begin{array}{c|cccc}
 w&-1/\mu&-2&0&2\\ \hline
 \dfrac{1-w^2}{1+w^2}-\mu w
  &\dfrac{2\mu^2}{1+\mu^2}&-3/5+2\mu&1&-3/5-2\mu\\[2pt]
 &+&-&+&-
 \end{array}
\]
The three roots give distinct hyperplanes by Lemma \ref{lem:chords}
(Figure \ref{fig:crossings}). Comparing with \eqref{eq:P},
\[
 \#\{t\in(0,1):f_t(X)=0\}=3,\qquad
 \partial_t F_t(X)=e^{f_t(X)/\varepsilon}>0 .
\]
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.97cm,y=1.73cm,every node/.style={lab}]
  \draw[axis] (-9.32,-1.29)--(3.05,-1.29) node[right] {$w$};
  \draw[axis] (-9.12,-1.37)--(-9.12,1.38);
  \foreach \Y in {-1,0,1}{
    \draw[guide] (-9.12,\Y)--(2.65,\Y);
    \node[left=2pt] at (-9.12,\Y) {$\Y$};
  }
  \foreach \X in {-8,-6,-4,-2,0,2}{
    \draw[hc line] (\X,-1.25)--(\X,-1.33) node[below=2pt] {$\X$};
  }
  \draw[edge] plot[variable=\x,domain=-9:2.6,samples=581]
             (\x,{(1-\x*\x)/(1+\x*\x)});
  \draw[markline] (-9,-1.125)--(2.6,.325);
  \foreach \X/\n in {-7.7371142292/1,-1.1567498980/2,.8938641272/3}{
    \draw[guide] (\X,{\X/8})--(\X,-1.29);
    \node[dot] at (\X,{\X/8}) {};
  }
  \draw[hc line] (-6.68,-.43)--(-7.7371142292,{(-7.7371142292)/8});
  \node[right] at (-6.68,-.43) {$w_1$};
  \draw[hc line] (-1.82,.21)--(-1.1567498980,{(-1.1567498980)/8});
  \node[above left] at (-1.82,.21) {$w_2$};
  \draw[hc line] (1.61,.61)--(.8938641272,{.8938641272/8});
  \node[above right] at (1.61,.61) {$w_3$};
  \draw[edge] (-8.45,.73)--(-7.55,.73) node[right=4pt] {$(1-w^2)/(1+w^2)$};
  \draw[markline] (-8.45,.27)--(-7.55,.27) node[right=4pt] {$w/8$};
\end{tikzpicture}
\caption{For $\mu=1/8$ in Example \ref{ex:crossings}, the intersections
give the three roots of $w^3+8w^2+w-8=0$. As $t$ increases,
$w=\cot(\pi t)$ decreases.}
\label{fig:crossings}
\end{figure}

\section{Planar reductions and prescribed contact}\label{sec:contact}

Write $\R^{2n}=\C\times\R^{n-1}\times\R^{n-1}$ with coordinates
$(z,q,p)$ and form $dx\wedge dy+\sum_i dq_i\wedge dp_i$, where
$z=x+iy$. Set $W=\{p=0\}$ and put
\[
 D_p=\{z:(z,q,p)\in K\text{ for some }q\},\qquad
 P=\{p:D_p\ne\varnothing\}.
\]
Here $\ker(\omega_0|_W)=\{(0,q,0)\}$. Compactness gives, for
$p_j\to p$ and every $\varepsilon>0$,
\[
 D_{p_j}\subset D_p+\{|z|<\varepsilon\}\quad(j\gg1)
 \ \Longrightarrow\ \limsup_j|D_{p_j}|\leqslant|D_p| .
\]
Thus the area attains a maximum. For $n=1$, $P=\{0\}$ and $D_0=K$.
Figure \ref{fig:reduction} illustrates the two operations for $n=2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
  \begin{scope}[x=1.72cm,y=1.72cm]
    \fill[black!4] plot[domain=0:360,samples=721,variable=\t]
        ({cos(\t)+sin(\t)},{sin(\t)})--cycle;
    \draw[axis] (-1.78,0)--(1.91,0) node[right] {$x$};
    \draw[axis] (0,-1.2)--(0,1.28) node[above] {$p$};
    \draw[hc line] plot[domain=0:360,samples=721,variable=\t]
                   ({cos(\t)+sin(\t)},{sin(\t)})--cycle;
    \draw[guide] (-1,-1)--(1,1);
    \draw[edge,line width=1.1pt] (-1,0)--(1,0);
    \draw[markline,line width=1.1pt] (-.2,.6)--(1.4,.6);
    \foreach \x/\y in {-1/0,1/0,-.2/.6,1.4/.6,.6/.6,0/0}
      \node[dot] at (\x,\y) {};
    \node[below right=2pt] at (0,0) {$0$};
    \node[below right=2pt] at (1,0) {$1$};
    \node[above left=2pt] at (-.2,.6) {$p=\tfrac{3}{5}$};

  \end{scope}
  \begin{scope}[xshift=7.66cm,x=1.72cm,y=1.72cm]
    \fill[hcblue!5] (0,0) circle[radius=1];
    \draw[axis] (-1.35,0)--(1.77,0) node[right] {$x$};
    \draw[axis] (0,-1.2)--(0,1.28) node[above] {$y$};
    \draw[edge] (0,0) circle[radius=1];
    \draw[markline] (.6,0) circle[radius=.8];
    \draw[edge,line width=1.1pt] (-1,0)--(0,0);
    \draw[markline,line width=1.1pt] (.6,0)--(1.4,0);
    \foreach \x in {0,.6} \node[dot] at (\x,0) {};
    \node[below right=1pt] at (0,0) {$0$};
    \node[below=2pt] at (.6,0) {$\tfrac{3}{5}$};
    \node[above=2pt] at (-.51,0) {$1$};
    \node[above right=2pt] at (1,0) {$\tfrac{4}{5}$};
    \node[above left=1pt] at (-.67,.76) {$D_0$};
    \node[right=1pt] at (1.23,.55) {$D_{3/5}$};
  \end{scope}
\end{tikzpicture}
\caption{For $(x-p)^2+y^2+(q-y)^2+p^2\leqslant1$, projection
along $q$ gives $(x-p)^2+y^2+p^2\leqslant1$.
Left, the diameters at $y=0$ for $p=0,3/5$ and their midpoints
on the dashed line $x=p$.
Right, the corresponding disks $D_p$ have area $\pi(1-p^2)$.}
\label{fig:reduction}
\end{figure}

\begin{theorem}\label{thm:reduction}
For any convex body $K$ we have
\[
                       c_{\mathrm{Z}}(K)\leqslant \max_{p\in P}|D_p|,
\]
with equality if and only if a generalized systole lies in a
translate of $W$.

Suppose in addition that $K$ is smooth and strictly convex.
Then a compactly supported Hamiltonian diffeomorphism sends $K$ into
\[
                   \overline{Z\left(\max_{p\in P}|D_p|\right)} .
\]
If equality holds in the area bound, all systoles in translates
of $W$ have the same image in $\partial K$, and the diffeomorphism
can be chosen to take this image onto the entire contact set.
If $K$ is uniformly convex, one can also require the diffeomorphism
to preserve $p$ near $K$.
\end{theorem}

\begin{proof}
Translate $K$ so that $0\in\inter K$. This preserves the maximal
area. We first prove
\begin{equation}\label{eq:reduceddual}
 \max_{p\in P}|D_p|
   =\min_{\substack{u([0,1])\subset W\\ \mathcal{A}(u)=1}}\mathcal{E}_K(u) ,
\end{equation}
with loops as in Lemma \ref{lem:dual}.

\smallskip
\noindent\textit{Planar length.}
For a nonempty compact convex set $D\subset\C$ and an absolutely
continuous loop $z$ of positive action,
\begin{equation}\label{eq:planarlength}
 2\sqrt{|D|\mathcal{A}(z)}\leqslant\int_0^1 h_D(-J\dot{z})\,dt .
\end{equation}
Indeed $\int_0^1\dot{z}\,dt=0$ allows translation of $D$.
For $0\in\inter D$ take the constant support speed parametrization
$\widetilde{z}$ of Section \ref{sec:chords}. By Lemma \ref{lem:dual},
\[
 |D|\mathcal{A}(z)=c_{\mathrm{EHZ}}(D)\mathcal{A}(\widetilde{z})
 \leqslant\mathcal{E}_D(\widetilde{z})
 =\frac{1}{4}\left(\int_0^1 h_D(-J\dot{z})\,dt\right)^2 .
\]
If $|D|=0$, take $0\in D$ so $h_D\geqslant0$.

For $u=(z,q,0)$ we have $\mathcal{A}(u)=\mathcal{A}(z)$ and for each $p\in P$,
\[
 h_K(-J\dot{u})=h_K(-J\dot{z},0,-\dot{q})
    \geqslant h_{D_p}(-J\dot{z})-\langle\dot{q},p\rangle .
\]
Since $q$ is periodic, integration and \eqref{eq:planarlength}
give, for $\mathcal{A}(u)=1$,
\[
 2\sqrt{|D_p|}\leqslant\int_0^1 h_{D_p}(-J\dot{z})\,dt
     \leqslant\int_0^1 h_K(-J\dot{u})\,dt
     \leqslant 2\sqrt{\mathcal{E}_K(u)} .
\]

\smallskip
\noindent\textit{The reverse bound.}
First let $K$ be smooth and uniformly convex. Its projection
$B=\{(z,p):z\in D_p\}$ has
\[
 h_B(\xi,\lambda)=h_K(\xi,0,\lambda),\qquad
 D^2 h_B(u)|_{u^\perp}>0\quad(|u|=1).
\]
Indeed, for $\iota(\xi,\lambda)=(\xi,0,\lambda)$,
\begin{align*}
 \nabla h_K|_{S^{2n-1}}&=\nu^{-1},&
 D^2h_K(\iota u)|_{(\iota u)^\perp}
   &=\bigl(D\nu(\nu^{-1}(\iota u))\bigr)^{-1}>0,\\
 \nabla h_B(u)&=\iota^{\mathsf{T}}\nu^{-1}(\iota u),&
 D^2h_B(u)&=\iota^{\mathsf{T}}D^2h_K(\iota u)\iota .
\end{align*}
Each support point lifts uniquely to $K$, with unique normal.
Thus $\nabla h_B$ embeds the unit sphere onto $\partial B$ with
positive definite tangential derivative.

For $p\in\partial P$, strict support gives $\#D_p=1$.
The projection of $\inter B$ is open and convex with closure $P$,
hence equals $\inter P$. Thus for $p\in\inter P$ we have
$\inter D_p\ne\varnothing$ and
\[
 (0,\lambda)\in N_B(z,p)\ \Longrightarrow\
       \lambda\in N_P(p)=\{0\}.
\]
Thus the sections are transverse. In local polar coordinates
about a common interior point their radii, areas and centroids
depend smoothly on $p$.

Let $p_*\in\inter P$ maximize $|D_p|$ and parametrize $\partial D_p$
once positively by a smooth family $z_p(t)$ near $p_*$.
Transversality gives the unique $\lambda(t)$ with
\[
 (-J\dot{z}_{p_*},\lambda)\in N_B(z_{p_*},p_*).
\]
Pair with the tangent $(\partial_v z_p|_{p_*},v)$ and integrate
by parts in the action to obtain
\[
 0=\left.\partial_v |D_p|\right|_{p_*}
   =\int_0^1\langle-J\dot{z}_{p_*},\partial_v z_p|_{p_*}\rangle\,dt
   =-\int_0^1\langle\lambda,v\rangle\,dt .
\]
Therefore
\[
 \int_0^1\lambda\,dt=0,\qquad q(t)=-\int_0^t\lambda(s)\,ds,\qquad
 u=(z_{p_*},q,0),\qquad \mathcal{A}(u)=|D_{p_*}|.
\]
The normal $-J\dot{u}=(-J\dot{z}_{p_*},0,\lambda)$ gives
\[
 \int_0^1 h_K(-J\dot{u})\,dt
 =\int_0^1\bigl(\langle-J\dot{z}_{p_*},z_{p_*}\rangle
                       +\langle\lambda,p_*\rangle\bigr)\,dt
 =2|D_{p_*}|.
\]
Reparametrize at constant support speed. Then
\[
 \mathcal{E}_K\left(\frac{u}{\sqrt{|D_{p_*}|}}\right)
     =\frac{(2|D_{p_*}|)^2}{4|D_{p_*}|}=|D_{p_*}|.
\]
For $p\ne p_*$ strict support of $B$ gives
\[
 2\sqrt{|D_p||D_{p_*}|}\leqslant\int_0^1 h_{D_p}(-J\dot{z}_{p_*})\,dt
       <2|D_{p_*}|.
\]

For the minimum on $W$ use the compactness argument of
Lemma \ref{lem:dual}. Subtracting the mean and taking a uniform
limit both preserve $W$. The two sides of \eqref{eq:reduceddual}
are monotone and homogeneous of degree two, so \eqref{eq:approx}
gives the general case. By Lemma \ref{lem:dual} and
Theorem \ref{thm:cylinder},
\[
 c_{\mathrm{Z}}(K)=\max_{p\in P}|D_p|
 \iff
 \min_{\mathcal{A}(u)=1}\mathcal{E}_K(u)
 =\min_{\substack{\mathcal{A}(u)=1\\u(t)\in W}}\mathcal{E}_K(u)
 \iff
 \gamma\subset X_0+W
\]
for some generalized systole $\gamma$ and some $X_0$.

\smallskip
\noindent\textit{Uniqueness.}
Let $K$ be smooth and strictly convex. Parametrize a systole
$\gamma=(z,q,p)$ with $p$ constant by \eqref{eq:characteristic}.
Strict support gives
\[
 -J\dot{\gamma}=(-J\dot{z},0,-\dot{q}),\qquad
 \dot{z}\ne0,\qquad p\in\inter P,\qquad -J\dot{z}\in N_{D_p}(z).
\]
Indeed $\dot{z}=0$ at one time or $p\in\partial P$ would place the
whole orbit in one supporting hyperplane. Each $z\in\partial D_p$
lifts uniquely, since two lifts have interior midpoint.
By Lemma \ref{lem:chords},
\[
 z(t)=z(s)\ \Longrightarrow\ \gamma(t)=\gamma(s)
 \ \Longrightarrow\ t=s\pmod1 .
\]
An embedded circle in $\partial D_p\simeq S^1$ is the whole
boundary. The normal $-J\dot{z}$ gives the positive orientation.
For $p'\ne p$ in $P$,
\begin{align*}
 |D_p|&=\mathcal{A}(z)=\mathcal{A}(\gamma)=c_{\mathrm{EHZ}}(K),\\
 2\sqrt{|D_{p'}|\,|D_p|}
 &\leqslant\int_0^1 h_{D_{p'}}(-J\dot{z})\,dt
  <\int_0^1\bigl(h_K(-J\dot{\gamma})+\langle\dot{q},p'\rangle\bigr)\,dt
  =2|D_p|.
\end{align*}
Strictness follows from unique support at $\gamma(t)$. The maximizing parameter
and the lift of its boundary are unique. If the area bound is
strict use Theorem \ref{thm:cylinder} at $\max_p|D_p|$.
For equality use Lemma \ref{lem:chords} and Theorem \ref{thm:ordered}
on this systole.

\smallskip
\noindent\textit{A map preserving $p$.}
Assume uniform convexity. Translate an interior point over $p_*$
to zero. Now $p_*=0$. Choose $0\leqslant\chi\leqslant1$ smooth,
zero near $0$ and one near $\partial P$. For small $b>0$ put
\[
 \ell(p)=1-b\chi(p),\qquad E_p=\ell(p)^{-1}D_{\ell(p)p}.
\]
As $\{\ell(p)p:p\in P\}\Subset\inter P$, the family is smooth
near $P$. By convexity and continuity,
\begin{align*}
 z\in D_p&\ \Longrightarrow\ \ell(p)z\in D_{\ell(p)p}
                           \ \Longrightarrow\ D_p\subset E_p,\\
 E_p&=D_p\quad(p\text{ near }0),\\
 \sup_{p\in P}\bigl||E_p|-|D_p|\bigr|
    &=\sup_{p\in P}\bigl|\ell(p)^{-2}|D_{\ell(p)p}|-|D_p|\bigr|
          \longrightarrow0 \quad(b\downarrow0).
\end{align*}
At $\partial P$ continuity follows from $\operatorname{diam}D_p\to0$.
The strict maximum has a uniform gap outside any fixed neighborhood
of zero. Hence $|E_p|<|D_0|$ on $P\setminus\{0\}$ for small $b$.

Translate by the negative of the centroid $c_p$ of $E_p$.
In coordinates $s=|z|^2/2$, $\theta=\arg z$, write
$\partial(E_p-c_p)=\{s=R_p(\theta)\}$. Then
\begin{align*}
 \varphi_p(\theta)&=\frac{2\pi}{|E_p|}\int_0^\theta R_p(v)\,dv,&
 \varphi_p(\theta+2\pi)&=\varphi_p(\theta)+2\pi,\\
 \varphi_{p,t}(\theta)&=(1-t)\theta+t\varphi_p(\theta),&
 v_{p,t}&=\partial_t\varphi_{p,t}\circ\varphi_{p,t}^{-1}.
\end{align*}
For $-s v_{p,t}(\theta)$ and $ds\wedge d\theta$,
\[
 \begin{cases}
 \dot{\theta}=v_{p,t}(\theta),\\
 \dot{s}=-s v_{p,t}'(\theta)
 \end{cases}
 \Longrightarrow\
 \begin{cases}
 \theta(t)=\varphi_{p,t}(\theta(0)),\\
 s(t)\varphi_{p,t}'(\theta(0))=s(0).
 \end{cases}
\]
On the boundary, uniformly for $p$ in a compact neighborhood of $P$,
\[
 0<c\leqslant s(t)=\frac{R_p(\theta(0))}{\varphi_{p,t}'(\theta(0))}
    \leqslant C,\qquad
 s(1)=\frac{R_p(\theta(0))}{2\pi R_p(\theta(0))/|E_p|}
      =\frac{|E_p|}{2\pi}.
\]
Cut off outside $c/2<s<2C$, unchanged on $[c,C]$.
The planar map takes $E_p-c_p$ onto $\{\pi|z|^2\leqslant|E_p|\}$.

For both Hamiltonians $H_t(z,p)$, first
$\omega_{\C}(-c_p,z)$ with $\omega_{\C}=dx\wedge dy$ and then
the cutoff above, the full flow satisfies
\[
 \iota_{\dot{z}}\omega_{\C}=d_zH_t,\qquad p(t)=p(0),\qquad
 q(t)=q(0)+\int_0^t\partial_p H_s(z(s),p(0))\,ds .
\]
Thus it exists near $K$ and preserves $p$. Contact occurs precisely
over $p=0$, $z\in\partial D_0$ in the translated source.
Undo the initial $p$-translation and apply Lemma \ref{lem:extension}.
In the equality case these points are the unique lift found above.
\end{proof}

\smallskip
\noindent\textit{Varying the coordinates.}
For the direction $V$ of the affine span of a positive-action loop,
\[
 \operatorname{rank}(\omega_0|_V)=2
 \iff V\subset S^{-1}W\quad\text{for some } S\in\Sp(2n,\R).
\]
Indeed rank two gives
\[
 V=L\oplus\ker(\omega_0|_V),\qquad
 \ker(\omega_0|_V)\subset\Lambda\subset L^{\omega_0}
\]
for a symplectic plane $L$ and a Lagrangian subspace $\Lambda$
of $L^{\omega_0}$ by isotropic extension. Choose $S$ with
$S(L\oplus\Lambda)=W$. Conversely the rank is at most two and
positive action excludes rank zero.

Take $0\in\inter K$ by translation and write $D_p(SK)$ for the reduction of $SK$ at $p$. By
\eqref{eq:reduceddual} and $S^{\mathsf{T}}JS=J$,
\[
 \max_p|D_p(SK)|
 =\min_{\substack{\mathcal{A}(u)=1\\u(t)\in S^{-1}W}}\mathcal{E}_K(u),
 \quad
 \{S^{-1}W:S\in\Sp(2n,\R)\}
 =\{I^{\omega_0}:\dim I=n-1,\ \omega_0|_I=0\}.
\]
The latter family is compact by closedness of the isotropy condition
in the Grassmannian. For a minimizing sequence $S_j$, take mean-zero
minimizers $u_j$ in $S_j^{-1}W$. As in
Theorem \ref{thm:projection}, pass to
\[
 S_j^{-1}W\to S^{-1}W,\qquad u_j\rightharpoonup u\text{ in }W^{1,2},
 \qquad u(t)\in S^{-1}W,\quad\mathcal{A}(u)=1 .
\]
Hence
\[
 \max_p|D_p(SK)|\leqslant\mathcal{E}_K(u)
 \leqslant\liminf_j\mathcal{E}_K(u_j)
 =\inf_{S'\in\Sp(2n,\R)}\max_p|D_p(S'K)|.
\]
By Theorem \ref{thm:reduction},
\[
 \min_{S\in\Sp(2n,\R)}\max_p |D_p(SK)|=c_{\mathrm{EHZ}}(K)
 \iff
 \begin{gathered}
 \text{some generalized systole has affine}\\
 \text{direction }V\text{ with }\operatorname{rank}(\omega_0|_V)=2 .
 \end{gathered}
\]
In Example \ref{ex:shears} the two shears give strict
inequality. The single shear in dimension six gives equality for
a reduction despite nonattainment for the four-dimensional projection.

\subsection*{Prescribed contact}
The chord inequality applies regardless of the affine span.

\begin{corollary}\label{cor:contact}
Let $K\subset\R^{2n}$ be a smooth strictly convex body, $n\geqslant1$,
and let $\gamma$ be any prescribed systole of $\partial K$.
There is a compactly supported Hamiltonian diffeomorphism
$\Phi$ of $\R^{2n}$ such that
\[
 \Phi(K)\subset\overline{Z(c_{\mathrm{EHZ}}(K))},\qquad
 \Phi(K)\cap\partial Z(c_{\mathrm{EHZ}}(K))=\Phi(\gamma).
\]
The circle $\Phi(\gamma)$ bounds a planar disk contained in $\Phi(K)$.
\end{corollary}

\begin{proof}
Choose $x_*\in\inter K$ and parametrize the prescribed orbit so that
\[
 h_{K-x_*}(-J\dot{\gamma})=2\mathcal{A}(\gamma)=2c_{\mathrm{EHZ}}(K).
\]
Translation preserves action and chord differences. By
Lemma \ref{lem:chords} applied to $\gamma-x_*$, the orbit is
simple and, for $p<q<s<p+1$,
\[
 \omega_0(\gamma(q)-\gamma(p),\gamma(s)-\gamma(p))
     =D_{\gamma-x_*}(p,q,s)>0 .
\]
Apply Theorem \ref{thm:ordered} to $K$ and this $\gamma$.
For some $z'_0\in\C^{n-1}$ the contact set is
\[
 \Phi(\gamma)=\{(z_1,z'_0):\pi|z_1|^2=c_{\mathrm{EHZ}}(K)\}.
\]
Since $\Phi(\inter K)$ is open, it lies in $Z(c_{\mathrm{EHZ}}(K))$.
The lower bound $c_{\mathrm{EHZ}}(K)\leqslant c_{\mathrm{Z}}(K)$
gives optimality.
\end{proof}

\section{A cylinder through a prescribed characteristic}\label{sec:pair}

Fix $K,\gamma$ as in Theorem \ref{thm:ordered}. Write
\[
 X=(x,y,z)\in\R^2\times\R^{2n-2},\qquad
 \omega_0=dx\wedge dy+\Omega
\]
with $\Omega$ standard. Use increasing $y$ as time.
For $n=1$ the transverse space is zero.

\subsection{A short arc}\label{subsec:short}
For a regular positive parametrization,
$-J\dot{\gamma}=|\dot{\gamma}|\nu(\gamma)$ gives
\[
 \omega_0(\dot{\gamma},\ddot{\gamma})
 =-|\dot{\gamma}|\langle\nu(\gamma),\ddot{\gamma}\rangle
 =|\dot{\gamma}|\langle D\nu(\gamma)\dot{\gamma},\dot{\gamma}\rangle
 \geqslant0 .
\]
On any open arc, positive semidefiniteness gives
\[
 \omega_0(\dot{\gamma},\ddot{\gamma})\equiv0
 \ \Longrightarrow\ D\nu(\gamma)\dot{\gamma}\equiv0
 \ \Longrightarrow\ \nu\circ\gamma\text{ constant},
\]
contrary to strict support. At a point of positive pairing choose
\[
 c=\omega_0(\dot{\gamma},\ddot{\gamma})^{-1/3},
 \qquad \omega_0(c\dot{\gamma},c^2\ddot{\gamma})=1 .
\]
Rescale time by $c$ and extend the pair to a symplectic basis.
For the linear part $L$ of the coordinate change,
$-JL=L^{-\mathsf{T}}(-J)$, so outward conormals transform
by $L^{-\mathsf{T}}$. In these coordinates
\[
   \gamma(0)=0,\qquad\dot{\gamma}(0)=e_x,\qquad
   \ddot{\gamma}(0)=e_y,\qquad K\setminus\{0\}\subset\{y>0\}
\]
by strict support at $0$ with normal $-Je_x=-e_y$. Use $x$ as
parameter locally,
\begin{equation}\label{eq:shortarc}
 \gamma(\sigma)=(\sigma,g(\sigma),h(\sigma)),\qquad
 g(\sigma)=\sigma^2/2+O(\sigma^3),\quad h(\sigma)=O(\sigma^3)
\end{equation}
near zero. Extend $dx$ on a shorter arc to a positive density
of mass one on $\gamma$. The resulting parametrization preserves
the action and \eqref{eq:strict}.

\subsection{Pairing the two arcs}
Fix a smooth function $\varphi:[0,1]\to[0,1]$ which is zero on
$[0,1/4]$, one on $[3/4,1]$ and has positive derivative in between.
For small $0<d<1/4$ put
\begin{equation}\label{eq:pairing}
 \begin{aligned}
 t&=\sin^2(\pi\xi/2),\qquad 0\leqslant\xi\leqslant1,\\
 \alpha&=d(1-2\xi-\tfrac{1}{4}\cos(\pi\xi)),\\
 \beta&=\alpha+4d\xi+(1-4d)\varphi(\xi),\\
 a(t)&=\gamma(\alpha),\qquad b(t)=\gamma(\beta).
 \end{aligned}
\end{equation}
Then $a$ runs backwards along the short arc and $b$ forwards
along its complement, since
\[
 \partial_\xi\alpha=d(-2+\tfrac{\pi}{4}\sin(\pi\xi))<0,\qquad
 \partial_\xi\beta\geqslant2d,\qquad
 \begin{array}{c|cc}
 \xi&0&1\\ \hline
 \alpha&3d/4&-3d/4\\
 \beta&3d/4&1-3d/4
 \end{array}
\]
For fixed $0<t<1$ write $a=a(t)$, $b=b(t)$ and, when $b_y>a_y$,
\begin{align*}
 R_t&=\frac{b-a}{b_y-a_y}=(u_t,1,w_t),\\
 f_t(X)&=\omega_0(X-a,R_t)=x-p_t(y,z),\\
 p_t(y,z)&=a_x+u_t(y-a_y)-\Omega(z-a_z,w_t).
\end{align*}
Thus $\{f_t=0\}=a+(\R R_t)^{\omega_0}$. Primes on $a,b$ denote
$t$-derivatives.

\begin{lemma}\label{lem:pairing}
For all sufficiently small $d$ we have $b_y>a_y$ for $0<t<1$.
The directions $R_t$ and the affine functions $p_t$ extend
smoothly to $[0,1]$. Moreover
\begin{align}
 \omega_0(R_s,R_t)&>0 &&(0\leqslant s<t\leqslant1),\label{eq:directionorder}\\
 \omega_0(R_s,a'(t))&>0 &&(0\leqslant s\leqslant1,\ 0<t<1).
 \label{eq:firsttilt}
\end{align}
At each end $j=0,1$ we have
\[
             -\left.(\partial_t p_t)(a_y(j),a_z(j))\right|_{t=j}>0 .
\]
\end{lemma}

\begin{proof}
\textit{The ends.}
For $\varphi$ near $j\in\{0,1\}$ lift \eqref{eq:pairing} to
\eqref{eq:shortarc}. The midpoint $m$ and signed half difference
$r$ in Figure \ref{fig:secants} satisfy
\begin{align*}
 m&=\frac{\alpha+\beta-j}{2}
   =d(1-2j-\tfrac{1}{4}\cos(\pi\xi))+(1-4d)(\varphi-j)/2,\\
 r&=\frac{\beta-j-\alpha}{2}=2d(\xi-j)+(1-4d)(\varphi-j)/2,\\
 \partial_\xi m&=\tfrac{\pi d}{4}\sin(\pi\xi)+(1-4d)\varphi'/2>0
                                    \quad(0<\xi<1).
\end{align*}
Hence, off the ends,
\[
 (-1)^j m>0,\qquad (-1)^j r>0,\qquad
 |r|=O(|m|),\qquad |m|\asymp d+|\varphi-j|.
\]
Moreover $|r\,\partial_\xi r|=O(|m|\partial_\xi m)$, since
\[
 \begin{cases}
 \partial_\xi r=O(\partial_\xi m),&
                     1/4\leqslant\xi\leqslant3/4,\\
 r=2d(\xi-j),\quad\partial_\xi m\asymp d|\xi-j|,&\varphi=j .
 \end{cases}
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.57cm,y=3.40cm,every node/.style={lab}]
 \pgfmathsetmacro{\midsec}{1-cos(45)/4}
 \pgfmathsetmacro{\xm}{\midsec-.5}
 \pgfmathsetmacro{\xp}{\midsec+.5}
 \pgfmathsetmacro{\ym}{\xm*\xm/2}
 \pgfmathsetmacro{\yp}{\xp*\xp/2}
 \pgfmathsetmacro{\yc}{(\ym+\yp)/2}
 \draw[axis] (-1.61,0)--(1.66,0) node[right] {$x/d$};
 \draw[axis] (0,-.075)--(0,1.13) node[above] {$y/d^2$};
 \draw[hc line] (-1.5,1.125) ..controls (-.5,-.375) and (.5,-.375).. (1.5,1.125);
 \foreach \u/\k in {1/0,-1/1}{
   \coordinate (A\k) at ({\u*\xm},\ym);
   \coordinate (B\k) at ({\u*\xp},\yp);
   \coordinate (M\k) at ({\u*\midsec},\yc);
   \draw[guide] (M\k)--({\u*\midsec},0);
   \draw[edge,postaction={decorate},decoration={markings,
        mark=at position .76 with {\arrow{Latex[length=1.8mm]}}}]
        (A\k)--(B\k);
   \node[dot] at (A\k) {};
   \node[dot] at (B\k) {};
   \node[dot] at (M\k) {};
   \node[below=3pt] at ({\u*\midsec},0) {$m(t_{\k})/d$};
 }
 \node[above left=1pt] at (A0) {$a(t_0)$};
 \node[above right=1pt] at (A1) {$a(t_1)$};
 \node[above left=2pt] at (B0) {$b(t_0)$};
 \node[above right=2pt] at (B1) {$b(t_1)$};
 \node[above left=2pt] at (M0) {$r>0$};
 \node[above right=2pt] at (M1) {$r<0$};
\end{tikzpicture}
\caption{The model $g(x)=x^2/2$, $h=0$ at
$t_0=\sin^2(\pi/8)$ and $t_1=1-t_0$.
Both chords point upwards. Their slopes in the original
coordinates are $(b_y-a_y)/(b_x-a_x)=m$.
The dashed lines pass through the chord midpoints.}
\label{fig:secants}
\end{figure}

For the mean tangent
\[
 V=\frac{1}{2}\int_{-1}^1\gamma'(m+vr)\,dv=(1,V_y,V_z),\qquad b-a=2rV,
\]
differentiate under the integral. Since $\int_{-1}^1 v\,dv=0$,
\begin{align*}
 2\partial_\xi V
 &=\partial_\xi m\int_{-1}^1\gamma''(m+vr)\,dv\\
 &\quad+\partial_\xi r\int_{-1}^1
       v\bigl(\gamma''(m+vr)-\gamma''(m)\bigr)\,dv\\
 &=2\partial_\xi m\,(e_y+O(|m|))+O(|r\,\partial_\xi r|).
\end{align*}
Thus uniformly for small $d+|\varphi-j|$,
\begin{equation}\label{eq:secants}
 V_y=m+O(m^2),\qquad V_z=O(m^2),\qquad
 \partial_\xi V=(\partial_\xi m)(e_y+O(|m|)).
\end{equation}
In particular $b_y-a_y=2rV_y>0$ and $R_t=V/V_y$.
For $\xi_1<\xi_2$ in the same end region, $V_y(\xi_1)V_y(\xi_2)>0$
and
\[
 \omega_0(V(\xi_1),V(\xi_2))
 =\int_{\xi_1}^{\xi_2}\omega_0(V(\xi_1),\partial_\xi V)\,d\xi
 \geqslant\frac{m(\xi_2)-m(\xi_1)}{2}>0
\]
by \eqref{eq:secants}.

\smallskip
\noindent\textit{The middle and mixed pairs.}
On compact subintervals of $0<\varphi<1$ as $d\downarrow0$,
\[
 b_y-a_y\to\gamma_y(\varphi(\xi))>0,\qquad
 R_t\xrightarrow{C^1}R_t^0=\frac{\gamma(\varphi(\xi))}
                                 {\gamma_y(\varphi(\xi))}.
\]
Together with the ends this proves $b_y>a_y$ throughout $(0,1)$.
If \eqref{eq:directionorder} fails along a sequence $d\downarrow0$,
pass to limits of $s<t$. For distinct middle limits apply
\eqref{eq:strict} with first point zero. For coincident middle
limits divide by $t-s$ and use strict support at $\gamma(\varphi(\xi))$,
\[
 \omega_0(R^0_t,\partial_tR^0_t)
   =\frac{\varphi'(\xi)}{\partial_\xi t}\,
     \frac{\omega_0(\gamma(\varphi(\xi)),\gamma'(\varphi(\xi)))}
          {\gamma_y(\varphi(\xi))^2}>0.
\]
Equal limiting $\varphi$-values in $\{0,1\}$ were treated above.
In the remaining cases \eqref{eq:secants} gives
\[
 u_s-u_t\to+\infty,\qquad |w_s|+|w_t|=O(1),\qquad
 \omega_0(R_s,R_t)=u_s-u_t+\Omega(w_s,w_t)\to+\infty .
\]
All cases contradict failure of \eqref{eq:directionorder}.

For $|\sigma|\leqslant3d/4$, consider
$B_s(\sigma)=\omega_0(R_s,\gamma'(\sigma))$.
On the compact middle region, $R_s$ is uniformly bounded, so
$B_s(\sigma)=\omega_0(R_s,e_x)+O(d)=-1+O(d)$.
At the ends $\partial_\sigma B_s=\omega_0(V,\gamma''(\sigma))/V_y$,
with positive numerator. By \eqref{eq:directionorder},
\[
 \begin{array}{c|cc}
 &\partial_\sigma B_s&\text{endpoint value}\\ \hline
 \varphi\text{ near }0 & >0 &
 B_s(3d/4)=V_y(0)\omega_0(R_s,R_0)\leqslant0\\
 \varphi\text{ near }1 & <0 &
 B_s(-3d/4)=V_y(1)\omega_0(R_s,R_1)\leqslant0 .
 \end{array}
\]
Thus $B_s(\sigma)<0$ for $|\sigma|<3d/4$. Since
$\partial_t\alpha<0$, we get
$\omega_0(R_s,a'(t))=B_s(\alpha)\partial_t\alpha>0$.

\smallskip
\noindent\textit{The collapsed chords.}
Extend $\varphi$ by the constant $j$ across $\xi=j$ and use
\eqref{eq:pairing} to extend the two endpoints as functions of
$\xi$. On each punctured branch primes mean
$(\partial_\xi t)^{-1}\partial_\xi$. Reflection in $\xi=j$ gives
\[
 (m,r,a,b,V)\longmapsto(m,-r,b,a,V),\qquad
 \omega_0(X-a,R_t)=\omega_0(X-b,R_t).
\]
Thus $R_t,p_t$ are even and smooth in $\xi-j$, hence smooth in
$t$ up to the end since $|t-j|=\sin^2(\pi(\xi-j)/2)$.
Indeed for smooth even $h$ with parameters,
\[
 \frac{\partial}{\partial(u^2)}h(u)=\frac{h'(u)}{2u}
     =\frac{1}{2}\int_0^1 h''(vu)\,dv
\]
is again smooth and even. Iteration gives all derivatives up to
the boundary. To extend a function $h$ across $t=j$ use on the
other side
\[
 \sum_{k\geqslant0}\eta\left(\frac{t-j}{r_k}\right)
       \frac{(t-j)^k}{k!}\,\partial_t^k h(j,\cdot),
 \qquad \eta\in C^\infty_c(\R),\quad\eta=1\text{ near }0 .
\]
On compact parameter ranges the $C^{k-1}$ norm of term $k\geqslant1$
is bounded by $C_k r_k$ for $0<r_k\leqslant1$. Choose $r_k$ so
that $C_k r_k\leqslant2^{-k}$. The series then converges in
each $C^\ell$ and has the prescribed jets at $j$.

Differentiate $f_{t(\xi)}(a(t(\xi)))=0$ twice at $\xi=j$.
Since $\partial_\xi t=\partial_\xi R_t=0$ there,
\[
 (\partial_t p_t)\,\partial_\xi^2t=\omega_0(\partial_\xi^2a,R_j),
 \qquad R_j=\frac{\gamma'(m(j))}{V_y(j)},\qquad
 \partial_\xi\alpha(j)=-2d .
\]
It follows that
\begin{equation}\label{eq:tiprate}
 -\left.(\partial_t p_t)(a_y(j),a_z(j))\right|_{t=j}
 =-\frac{\omega_0(\partial_\xi^2 a,R_j)}{\partial_\xi^2t(j)}
 =\frac{4d^2\omega_0(\gamma'(m(j)),\gamma''(m(j)))}
        {V_y(j)\,\partial_\xi^2t(j)}>0 .
\end{equation}
Indeed $\partial_\xi^2t(j)=(-1)^j\pi^2/2$ and $(-1)^j V_y(j)>0$.
\end{proof}

Fix such a $d$. At $j=0,1$,
\[
 V_y(j)f_j(X)
 =\langle-J\gamma'(m(j)),X-a(j)\rangle\leqslant0
 \qquad(X\in K).
\]
Since $(-1)^j V_y(j)>0$, we get
\begin{equation}\label{eq:ends}
               p_1(y,z)\leqslant x\leqslant p_0(y,z)
                 \quad (X\in K),
\end{equation}
with equality only at $a(1)$ and $a(0)$, respectively. For $0<t<1$,
\begin{align*}
 G_a(X)&=\omega_0(b-X,a'),&\nabla G_a&=Ja',&G_a(b)&=0,\\
 G_b(X)&=\omega_0(X-a,b'),&\nabla G_b&=-Jb',&G_b(a)&=0 .
\end{align*}
Both gradients are outward by the orientations of $a,b$. Hence
\begin{equation}\label{eq:bothsupport}
 G_a(X)\leqslant G_a(a),\qquad G_b(X)\leqslant G_b(b)
                              \qquad(X\in K),
\end{equation}
with equality only at $a,b$, respectively. In particular both
maxima are positive. Differentiating
$(b_y-a_y)f_t(X)=\omega_0(X-a,b-a)$ at fixed $X$ gives
\begin{equation}\label{eq:pairrate}
 -(b_y-a_y)\partial_t p_t=G_a(X)+G_b(X)-(b_y'-a_y')f_t(X).
\end{equation}
Thus the affine density $\rho_t(X)=-\partial_t p_t(y,z)$ satisfies
\[
         \rho_t(a)=\frac{G_a(a)}{b_y-a_y},\qquad
         \rho_t(b)=\frac{G_b(b)}{b_y-a_y}.
\]
The time along the chord is
\begin{equation}\label{eq:width}
 \begin{aligned}
 H(t)&=\int_{a_y}^{b_y}\rho_t(a+(y-a_y)R_t)\,dy\\
     &=\frac{G_a(a)+G_b(b)}{2}
       =\frac{b_y-a_y}{2}\bigl(\rho_t(a)+\rho_t(b)\bigr).
 \end{aligned}
\end{equation}
Near $j=0,1$, \eqref{eq:tiprate} and reflection give
\[
 b_y-a_y=4d(\xi-j)V_y,\qquad
 \rho_t(a)+\rho_t(b)\ \text{even in }\xi-j,\qquad
 \lim_{t\to j}\bigl(\rho_t(a)+\rho_t(b)\bigr)=2\rho_j(a(j))>0 .
\]
Hence $H(t)/\sqrt{|t-j|}$ extends smoothly and positively to $j$.
Set $H(0)=H(1)=0$. Then
\begin{equation}\label{eq:pairarea}
                        \int_0^1 H(t)\,dt=\mathcal{A}(\gamma) .
\end{equation}
For $(\lambda,\xi)\in[0,1]^2$ put
\[
 L(\lambda,\xi)=(1-\lambda)a(t(\xi))+\lambda b(t(\xi)),
 \qquad dt=\tfrac{\pi}{2}\sin(\pi\xi)\,d\xi .
\]
Then
\begin{align*}
 L^*\omega_0
 &=\bigl((1-\lambda)G_a(a)+\lambda G_b(b)\bigr)\,d\lambda\wedge dt,\\
 \int_0^1 H(t)\,dt
 &=\int_{[0,1]^2}L^*\omega_0
  =\int_b\lambda_0-\int_a\lambda_0=\mathcal{A}(\gamma).
\end{align*}
Here $L$ is smooth up to the boundary. The edges $\xi=0,1$
collapse, and $b$ followed by the reverse of $a$ traces $\gamma$
once positively (Figure \ref{fig:pairing}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={hc label}]
  \begin{scope}
    \coordinate (first) at (-48:1.54);
    \coordinate (last) at (-132:1.54);
    \coordinate (as) at (-69:1.54);
    \coordinate (at) at (-111:1.54);
    \coordinate (bs) at (38:1.54);
    \coordinate (bt) at (142:1.54);
    \draw[hc bar] (first) arc[start angle=-48,end angle=228,radius=1.54];
    \draw[hc bar] (first) arc[start angle=-48,end angle=-132,radius=1.54];
    \draw[hc A] (as)--(bs);
    \draw[hc A] (at)--(bt);
    \foreach \X in {first,last,as,at,bs,bt} \node[hc dot] at (\X) {};
    \node[right=3pt,yshift=-2pt] at (first) {$a(0)$};
    \node[left=3pt,yshift=-2pt] at (last) {$a(1)$};
    \node[below=2pt] at (as) {$a(s)$};
    \node[below=2pt] at (at) {$a(t)$};
    \node[above right=1pt] at (bs) {$b(s)$};
    \node[above left=1pt] at (bt) {$b(t)$};
  \end{scope}
  \begin{scope}[xshift=6.9cm]
    \draw[hc line,-{Latex[length=1.8mm]}] (-2.15,-1.54)--(2.05,-1.54)
      node[right] {$q$};
    \draw[hc line,-{Latex[length=1.8mm]}] (-2.15,-1.54)--(-2.15,1.92);
    \draw[hc line,densely dashed] (-2.15,1.54)--(0,1.54);
    \draw[hc line,densely dashed] (-2.15,-.77)--(0,-.77);
    \draw[hc line,densely dashed] (-2.15,.44)--(0,.44);
    \foreach \Y/\L in {-1.54/0,-.77/s,.44/t,1.54/1}
       \draw[hc line] (-2.22,\Y)--(-2.15,\Y) node[left=2pt] {$\L$};
    \draw[hc line,fill=hcblue!6] (0,0) ellipse[x radius=1.50,y radius=1.54];
    \foreach \Y in {-.77,.44}{
      \pgfmathsetmacro{\halfchord}{1.50*sqrt(1-(\Y/1.54)^2)}
      \draw[hc A] (-\halfchord,\Y)--(\halfchord,\Y);
      \node[hc dot] at (-\halfchord,\Y) {};
      \node[hc dot] at (\halfchord,\Y) {};
    }
    \node[above=1pt] at (0,.44) {$H(t)$};
    \node[below=1pt] at (0,-.77) {$H(s)$};
    \node[hc dot] at (0,1.54) {};
    \node[hc dot] at (0,-1.54) {};
    \node[below=1pt,font=\small] at (0,-1.54) {$q=0$};
  \end{scope}
\end{tikzpicture}
\caption{For $0<s<t<1$ the two arcs run from $a(0)=b(0)$
to $a(1)=b(1)$. Blue chords point from $a$ to $b$.
On the right, the centered intervals $[-H(t)/2,H(t)/2]$
in the $(q,t)$-plane, drawn schematically.}
\label{fig:pairing}
\end{figure}

\subsection{Ordering the hyperplanes}
Suppose $\gamma$ leaves the $(x,y)$-plane. For the limit
$R_t^0=(u_t^0,1,w_t^0)$ in Lemma \ref{lem:pairing},
\[
 w_t^0\not\equiv0,\qquad
 w_t^0\to0\quad(\varphi\to0,1)
\]
by \eqref{eq:shortarc}. Choose $t$ with $\partial_t w_t^0\ne0$
and $\zeta$ with $\Omega(\zeta,\partial_t w_t^0)<0$. Locally in $C^1$,
\begin{align*}
 p_t(y,z)&\longrightarrow p_t^0(y,z)=u_t^0 y-\Omega(z,w_t^0)
                                                  \quad(d\downarrow0),\\
 \partial_t p_t^0(C\tau^2,\tau\zeta)
     &=-\tau\Omega(\zeta,\partial_t w_t^0)+O(C\tau^2)>0
                                                  \quad(0<\tau\ll1).
\end{align*}
Near zero the boundary is $y=O(x^2+|z|^2)$. Since
$p_t^0(C\tau^2,\tau\zeta)=-\tau\Omega(\zeta,w_t^0)+O(C\tau^2)$,
choose $C$ large, then $\tau,d>0$ small. At $(y,z)=(C\tau^2,\tau\zeta)$,
\[
 (p_t(y,z),y,z)\in\inter K,\qquad
 p_0>p_t>p_1,\qquad \partial_t p_t>0 .
\]
Thus $p_s=p_t$ has roots on both sides of $t$ by \eqref{eq:ends}.

We use the running minimum (Figure \ref{fig:minimum})
\[
 P(t,y,z)=\min_{0\leqslant s\leqslant t}p_s(y,z),\qquad
 \mathcal{D}=\{(t,y,z):(x,y,z)\in[a(t),b(t)]\text{ for some }x\}.
\]
The compact set $\mathcal{D}$ includes both collapsed chords.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10.7cm,y=1.02cm,every node/.style={lab}]
   \draw[axis] (-.026,-1.95)--(1.09,-1.95) node[right] {$t$};
   \draw[axis] (0,-2.04)--(0,1.84);
   \draw[guide] (0,0)--(1.01,0);
   \draw[guide] (.2,-1.95)--(.2,0) (.9,-1.95)--(.9,0);
   \draw[markline,fill=hcblue!6] (.2,0)
        ..controls ({13/30},0) and ({2/3},{343/108}).. (.9,0);
   \draw[edge,line width=1.0pt] (0,1) ..controls ({1/15},{7/27}) and
        ({2/15},0).. (.2,0)--(.9,0)
        ..controls ({14/15},{-49/108}) and ({29/30},{-28/27}).. (1,{-16/9});
   \node[dot] at (.2,0) {};
   \node[dot] at (.9,0) {};
   \node[above=4pt] at ({2/3},{343/243}) {$h(t)$};
   \node[below=5pt] at (.55,0) {$\displaystyle\min_{0\leqslant s\leqslant t}h(s)$};
   \foreach \x/\l in {0/0,.2/{1/5},.9/{9/10},1/1}{
     \draw[hc line] (\x,-1.89)--(\x,-2.01) node[below=2pt] {$\l$};
   }
   \node[left=3pt] at (0,0) {$0$};
   \node[left=3pt] at (0,1) {$1$};
\end{tikzpicture}
\caption{The running minimum in blue for the scalar example
$h(t)=(5t-1)^2(9-10t)/9$. It equals zero on $[1/5,9/10]$
and agrees with $h$ elsewhere.}
\label{fig:minimum}
\end{figure}

\begin{lemma}\label{lem:minimum}
The function $P$ equals $p_t$ and $\partial_t p_t<0$ on a
neighborhood of $\mathcal{D}$. On a fixed slightly larger interval
than $[0,1]$ there are smooth functions $P^\varepsilon(t,y,z)$
for all sufficiently small $\varepsilon>0$ with the following
properties.
\begin{enumerate}
\item $\partial_tP^\varepsilon<0$, and the first derivatives in $(y,z)$
are bounded uniformly on the whole space.
\item $P^\varepsilon\to P$ locally uniformly on $[0,1]\times\R\times\R^{2n-2}$.
On a fixed neighborhood of $\mathcal{D}$ we have
$P^\varepsilon=p_t$.
\item Every $X\in K$ has a unique $t\in[0,1]$ with
$x=P^\varepsilon(t,y,z)$. Only $a(0)$ and $a(1)$
have parameters $0$ and $1$, respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
For $0<s<t$, each endpoint $X$ of $[a(t),b(t)]$ lies on the
positive open arc from $b(s)$ to $a(s)$ (Figure \ref{fig:pairing}).
By \eqref{eq:strict},
\[
 f_s(X)=-\frac{\omega_0(b(s)-a(s),X-a(s))}{b_y(s)-a_y(s)}<0.
\]
Use \eqref{eq:ends} for $s=0$ and affinity on the segment.
By \eqref{eq:pairrate} and \eqref{eq:tiprate} the divided difference
extends continuously and positively to $s=t$, so
\[
 \min_{\substack{(t,y,z)\in\mathcal{D}\\0\leqslant s\leqslant t}}
 \begin{cases}
 (p_s(y,z)-p_t(y,z))/(t-s),&s<t,\\
 -\partial_t p_t(y,z),&s=t
 \end{cases}
 >0 .
\]
For the neighborhood assertion use $s=\lambda t$.
The divided difference is
\[
 -\int_0^1\left.\partial_u p_u(y,z)\right|_{u=t(\lambda+r(1-\lambda))}\,dr
 \qquad(0\leqslant\lambda\leqslant1).
\]
It stays positive near $\mathcal{D}$ uniformly in $\lambda$.
Hence $P=p_t$ and $\partial_t p_t<0$ there.

Extend the coefficients of $p_t$ smoothly past $j=0,1$.
Take $0\leqslant\chi_j\leqslant1$ smooth, compactly supported
where $\partial_t p_t<0$ for $t$ near $j$, one near
$(a_y(j),a_z(j))$. Just beyond $j$ put
\[
 P(t,y,z)=P(j,y,z)+\chi_j(y,z)(p_t(y,z)-p_j(y,z)).
\]
This preserves $P=p_t$ near $\mathcal{D}$ and monotonicity.
For $0\leqslant t<t+h\leqslant1$,
\[
 0\leqslant P(t,y,z)-P(t+h,y,z)
 \leqslant\max_{t\leqslant s\leqslant t+h}(p_t-p_s)(y,z)
 \leqslant h\max_{t\leqslant s\leqslant t+h}|\partial_s p_s(y,z)|.
\]
Thus $P$ is locally Lipschitz, also across the ends. Its spatial
Lipschitz constant is uniform by affinity and compactness of
the cutoff supports.

On a slightly smaller open interval still containing $[0,1]$,
use a nonnegative mollifier $\eta_\varepsilon$ of mass one and
radius $\varepsilon$ in all variables. Set
\[
 P_*^\varepsilon=\eta_\varepsilon*P-\varepsilon t,\qquad
 P^\varepsilon=\chi p_t+(1-\chi)P_*^\varepsilon ,
\]
where $0\leqslant\chi\leqslant1$ is smooth, one near $\mathcal{D}$
and supported in a compact subset of the open region where
$P=p_t$, $\partial_t p_t<0$. Monotonicity gives
$\partial_t P_*^\varepsilon\leqslant-\varepsilon$. On a neighborhood
of $\operatorname{supp}\chi$, $P$ is smooth, so there
\begin{align*}
 \|P_*^\varepsilon-p_t\|_{C^1}&=O(\varepsilon),\\
 \partial_t P^\varepsilon
 &=\partial_t p_t+(1-\chi)\partial_t(P_*^\varepsilon-p_t)
                  -(\partial_t\chi)(P_*^\varepsilon-p_t)<0
\end{align*}
for small $\varepsilon$. The spatial derivatives remain uniformly
bounded and $P^\varepsilon\to P$ locally uniformly. Since
$P(0,\cdot)=p_0$ and $P(1,\cdot)\leqslant p_1$, strict support
off the two unchanged end neighborhoods gives by compactness
\[
 P^\varepsilon(1,y,z)\leqslant x\leqslant P^\varepsilon(0,y,z)
                  \quad(X\in K)
\]
with the same equality cases as in \eqref{eq:ends}.
Strict decrease gives uniqueness.
\end{proof}

\subsection{Time on a graph}
Let $J_0$ be an open interval containing $[0,1]$ as in
Lemma \ref{lem:minimum}. On the graph $x=P^\varepsilon(t,y,z)$,
$t\in J_0$, define the transverse vector $W$ and the tangent
vector $U$ by
\begin{equation}\label{eq:graphfield}
       \Omega(W,\cdot)=d_zP^\varepsilon,\qquad
       U=(\partial_yP^\varepsilon,1,W).
\end{equation}
On the part where $P^\varepsilon=p_t$ near the chords,
$d_zp_t=\Omega(w_t,\cdot)$, so $W=w_t$ and $U=R_t$.
For $t\in J_0$, $v\in\R^{2n-2}$ solve
\[
 \partial_y z=W(t,y,z),\qquad z(t,0,v)=v.
\]
The bound on $W$ gives existence for all $y$. On
$J_0\times\R\times\R^{2n-2}$ put
\begin{align*}
 X(t,y,v)&=(P^\varepsilon(t,y,z(t,y,v)),y,z(t,y,v)),\\
 Q(t,y,v)&=\int_0^y-\partial_t P^\varepsilon(t,r,z(t,r,v))\,dr .
\end{align*}
Since $d_zP^\varepsilon(W)=0$, $\partial_y X=U$. By
Lemma \ref{lem:minimum}, $X$ is a diffeomorphism onto an open
neighborhood of $K$. The inverse recovers $t$ from
$x=P^\varepsilon(t,y,z)$ by strict decrease, then $v$ by
integrating back to $y=0$. In these variables
\begin{equation}\label{eq:graphform}
                    X^*\omega_0=dQ\wedge dt+\Omega_v ,
\end{equation}
where $\Omega_v$ denotes the form in the initial coordinate $v$.
Indeed for any tangent vector $\eta$ in the parameter space
\begin{align*}
 (X^*\omega_0)(\partial_y,\eta)
  &=\partial_yP^\varepsilon\,dy(\eta)-d(P^\varepsilon(t,y,z(t,y,v)))(\eta)
                         +\Omega(W,dz(\eta))\\
  &=-\partial_t P^\varepsilon\,dt(\eta)
   =(dQ\wedge dt)(\partial_y,\eta).
\end{align*}
The $dz$ terms cancel by \eqref{eq:graphfield}. At $y=0$,
$z=v$ and $Q=0$, so Cartan's formula gives \eqref{eq:graphform}
as in \eqref{eq:form}. Since $\partial_y Q=-\partial_t P^\varepsilon>0$,
the coordinates $(Q,t,v)$ are injective.

\begin{lemma}\label{lem:pairtime}
Let $I\subset(0,1)$ be a compact interval. For all sufficiently
small $\varepsilon$, if $t\in I$, $y_1<y_2$ and
$X_i=X(t,y_i,v)\in K$ for $i=1,2$, then
\begin{equation}\label{eq:timewidth}
           Q(t,y_2,v)-Q(t,y_1,v)\leqslant H(t).
\end{equation}
Equality holds precisely when $X_1=a(t)$ and $X_2=b(t)$.
These two points belong to the same trajectory.
\end{lemma}

\begin{proof}
\textit{The comparison function.}
Choose $I\subset\inter I'\subset I'\subset(0,1)$ with $I'$ compact.
For $t\in I'$ and $0\leqslant s\leqslant t$ choose $k\geqslant0$
independent of $s,t$ so that
\begin{equation}\label{eq:twotilts}
        \omega_0(R_s,a')>0,\qquad
        \omega_0(R_s,b'+kR_t)>0 .
\end{equation}
Indeed use \eqref{eq:firsttilt} and
\[
 \omega_0(R_t,b')=\rho_t(b)>0,\qquad
 \omega_0(R_s,R_t)>0\quad(s<t)
\]
by \eqref{eq:pairrate} and \eqref{eq:directionorder}. The second
inequality in \eqref{eq:twotilts} holds near the diagonal at $k=0$.
Increase $k$ on the compact remainder. Put
\begin{equation}\label{eq:timebound}
 T_t(X)=\frac{(G_b(X)+kf_t(X))_+^2}{2G_b(b)}
             -\frac{G_a(X)_+^2}{2G_a(a)}.
\end{equation}
By \eqref{eq:twotilts},
\[
 dG_a R_s<0,\qquad d(G_b+kf_t)R_s>0
 \ \Longrightarrow\ dT_t(X)R_s\geqslant0 .
\]
For $s=t$ the two slopes are $-\rho_t(a),\rho_t(b)$.
Thus \eqref{eq:pairrate} gives on $f_t=0$
\begin{equation}\label{eq:current}
 dT_t(X)R_t=
 \frac{G_b(X)_++G_a(X)_+}{b_y-a_y}
 \ \geqslant\ -\partial_t p_t(y,z) .
\end{equation}

\smallskip
\noindent\textit{Averaging.}
For $t\in I$ and $(y,z)$ in any fixed compact set there is a
constant $C$ independent of $\varepsilon$ such that
\begin{equation}\label{eq:smoothtime}
 -\partial_t P^\varepsilon\leqslant
 dT_t(P^\varepsilon,y,z)U+C\varepsilon .
\end{equation}
Write $U[P]$ for \eqref{eq:graphfield} with $P$ in place of
$P^\varepsilon$. At differentiability points in $\inter I'$
the two cases in Figure \ref{fig:minimum} give
\[
 \begin{array}{c|cc|c}
 &\partial_t P&U[P]&dT_t(P,y,z)U[P]\\ \hline
 P=p_t&\partial_t p_t&R_t&\geqslant-\partial_t p_t\\
 P=p_s<p_t,\ s<t&0&R_s&\geqslant0 .
 \end{array}
\]
Indeed $P\leqslant p_t$. An earlier minimizer $s<t$ gives
$P(t',Y,Z)\leqslant p_s(Y,Z)$ for all $t'>s$. At equality the
differentials agree whenever $P$ is differentiable. Apply
\eqref{eq:current} or \eqref{eq:twotilts}.
Since $P$ is locally Lipschitz, its weak derivatives are these
almost everywhere derivatives.

Take $\varepsilon<\operatorname{dist}(I,\partial I')$.
For $|(s,Y,Z)-(t,y,z)|\leqslant\varepsilon$, local Lipschitz
continuity of $P$ and of $(t,X)\mapsto dT_t(X)$ gives
\begin{align*}
 |P(s,Y,Z)-P_*^\varepsilon(t,y,z)|&\leqslant C\varepsilon,\\
 \|dT_s(P(s,Y,Z),Y,Z)-dT_t(P_*^\varepsilon(t,y,z),y,z)\|
   &\leqslant C'\varepsilon .
\end{align*}
Since $U[P]$ is bounded and affine in the spatial derivatives,
\begin{align*}
 U[P_*^\varepsilon]&=\eta_\varepsilon*U[P],\\
 -\partial_t P_*^\varepsilon(t,y,z)
 &\leqslant\bigl(\eta_\varepsilon*
    [(s,Y,Z)\mapsto dT_s(P(s,Y,Z),Y,Z)\,U[P](s,Y,Z)]\bigr)(t,y,z)
      +\varepsilon\\
 &=dT_t(P_*^\varepsilon(t,y,z),y,z)\,U[P_*^\varepsilon](t,y,z)
        +O(\varepsilon).
\end{align*}
On $\operatorname{supp}\chi$, the $C^1$ error from $p_t$ is
$O(\varepsilon)$ by Lemma \ref{lem:minimum}. Apply
\eqref{eq:current} there to finish \eqref{eq:smoothtime}.

\smallskip
\noindent\textit{Removing the error.}
Since $X_i\in K$,
\[
 |X(t,y,v)-X_1|\leqslant\|U\|_\infty(y_2-y_1)
       \leqslant\|U\|_\infty\operatorname{diam}K
             \qquad(y_1\leqslant y\leqslant y_2).
\]
Thus \eqref{eq:smoothtime} applies along the whole segment, even
outside $K$. Integrating at fixed $t$, with $C$ enlarged, gives
\begin{equation}\label{eq:integrated}
 Q(t,y_2,v)-Q(t,y_1,v)
               \leqslant T_t(X_2)-T_t(X_1)+C\varepsilon .
\end{equation}
On this compact set $P^\varepsilon=P+O(\varepsilon)$, so
\[
 f_t(X_i)\leqslant C\varepsilon,\qquad
 (G_b(X_i)+kf_t(X_i))_+\leqslant G_b(X_i)_++kC\varepsilon .
\]
Suppose the left side of \eqref{eq:integrated} is at least $H(t)$
along a sequence $\varepsilon\downarrow0$.
By \eqref{eq:bothsupport}, \eqref{eq:width} and \eqref{eq:timebound},
\begin{align*}
 0&\leqslant\frac{G_a(a)^2-G_a(X_1)_+^2}{2G_a(a)}
            +\frac{G_b(b)^2-G_b(X_2)_+^2}{2G_b(b)}\\
  &\leqslant H(t)-T_t(X_2)+T_t(X_1)+C'\varepsilon
    \leqslant(C+C')\varepsilon .
\end{align*}
Both maxima are bounded below by a positive constant on $I$.
For $0\leqslant v\leqslant M$,
$(M^2-v^2)/(2M)\geqslant(M-v)/2$ when $M>0$.
Thus both positive parts tend to their respective maxima.
Strict support and compactness give
\[
 \left.
 \begin{aligned}
 G_a(a)-G_a(X_1)&\to0\\
 G_b(b)-G_b(X_2)&\to0
 \end{aligned}\right\}
 \ \Longrightarrow\
 |X_1-a|+|X_2-b|\to0 .
\]
Consider the straight segment from $X_1$ to $X_1+(y_2-y_1)R_t$.
Its second endpoint satisfies
\[
 |X_1+(y_2-y_1)R_t-b|
 \leqslant |X_1-a|+|R_t|\,\bigl(|y_1-a_y|+|y_2-b_y|\bigr)\to0 .
\]
By affine interpolation its $(t,y,z)$-projection eventually
lies in the fixed neighborhood of Lemma \ref{lem:minimum}.
There $P^\varepsilon=p_t$. In particular $f_t(X_1)=0$, so
\[
 f_t(X_1+(y-y_1)R_t)=0,\qquad U=R_t\quad(y_1\leqslant y\leqslant y_2).
\]
Uniqueness identifies this straight segment with the trajectory.
Now \eqref{eq:current} applies without error,
\[
 H(t)\leqslant Q(t,y_2,v)-Q(t,y_1,v)
 \leqslant T_t(X_2)-T_t(X_1)
 \leqslant\frac{G_b(b)+G_a(a)}{2}=H(t).
\]
Equality forces $X_1=a$, $X_2=b$ by \eqref{eq:bothsupport}.
This excludes any sequence of violations or extraneous equalities.
The chord itself has time $H(t)$ by \eqref{eq:width}.
\end{proof}

\subsection{Centering the intervals}
We next choose one sufficiently small $\varepsilon$ and a smooth
compactly supported function $c(t,v)$ so that on $K$
\begin{equation}\label{eq:center}
        |Q(t,y,v)-c(t,v)|\leqslant H(t)/2 ,
\end{equation}
with equality precisely at $a(t)$ and $b(t)$.

\smallskip
\noindent\textit{The two supporting planes.}
Fix $0<t<1$ and $X=X(t,y,v)$. The trajectory has direction
$R_t$ in the unchanged region of Lemma \ref{lem:minimum}.
Since $dG_a R_t=-\rho_t(a)$ and $dG_b R_t=\rho_t(b)$, the heights
where $X+\R R_t$ meets the support planes at $a,b$ are independent
of the choice of $X$ on the line and are given by
\begin{equation}\label{eq:heights}
 Y_a=y-\frac{G_a(a)-G_a(X)}{\rho_t(a)},\qquad
 Y_b=y+\frac{G_b(b)-G_b(X)}{\rho_t(b)} .
\end{equation}
By \eqref{eq:bothsupport},
\[
 X\in K\ \Longrightarrow\ Y_a\leqslant y\leqslant Y_b,\qquad
 \begin{cases}
 y=Y_a\iff X=a,\\
 y=Y_b\iff X=b .
 \end{cases}
\]
Assume that the straight segment spanning $y,Y_a,Y_b$ stays in
the unchanged region and $Y_a\leqslant Y_b$. By uniqueness it is
part of this trajectory. For $Y_a\leqslant y\leqslant Y_b$,
\eqref{eq:pairrate} and \eqref{eq:width} give
\[
 (b_y-a_y)\rho_t(X)=2H(t)+\rho_t(b)(y-Y_b)-\rho_t(a)(y-Y_a).
\]
Integrate in $y$ and complete the square (Figure \ref{fig:support}).
\begin{align}
 Q(t,Y_b,v)-Q(t,Y_a,v)
 &=\bigl(\rho_t(a)+\rho_t(b)\bigr)
   \left(Y_b-Y_a-\frac{(Y_b-Y_a)^2}{2(b_y-a_y)}\right)\notag\\
 &=H(t)\left(1-\left(\frac{Y_b-Y_a}{b_y-a_y}-1\right)^2\right).
 \label{eq:linetime}
\end{align}
Use the local center
\begin{equation}\label{eq:capcenter}
                 \frac{Q(t,Y_a,v)+Q(t,Y_b,v)}{2}.
\end{equation}
For $X\in K$, $\partial_y Q>0$ and \eqref{eq:linetime} give
\[
 \left|Q(t,y,v)-\frac{Q(t,Y_a,v)+Q(t,Y_b,v)}{2}\right|
 \leqslant\frac{Q(t,Y_b,v)-Q(t,Y_a,v)}{2}\leqslant\frac{H(t)}{2}.
\]
Equality requires $y=Y_a$ or $y=Y_b$, hence $X=a$ or $X=b$.
On the chord $(Y_a,Y_b)=(a_y,b_y)$, so both endpoints give equality.

For a local model of \eqref{eq:linetime} before smoothing
(Figure \ref{fig:support}), take
$X=(x,y,u,w)$, $\Omega=du\wedge dw$ and
\[
 x^2+y^2+u^2+4w^2\leqslant1,\qquad
 \Gamma(\sigma)=\left(\tfrac{4}{5}\sin\sigma,-\tfrac{4}{5}\cos\sigma,
     -\tfrac{3}{5}\cos2\sigma,-\tfrac{3}{10}\sin2\sigma\right).
\]
Here $-J\Gamma'=(x,y,u,4w)$ along $\Gamma$, so it is characteristic.
Use the local pairing
$a(t_*+\tau)=\Gamma(-\tau)$, $b(t_*+\tau)=\Gamma(\pi+3\tau/2)$.
At $\tau=0$, $R_{t_*}=e_y$, $f_{t_*}=x$. On $x=w=0$,
\[
 Y_a=-\frac{5+3u}{4},\qquad Y_b=\frac{5+3u}{4},\qquad
 \rho_{t_*}=\frac{7-15u+4y}{16},\qquad H(t_*)=\frac{8}{5}.
\]
The density is positive between the supports for $u=-3/5,0$.
On $u=0$,
\[
 \frac{1}{H(t_*)}\int_{-5/4}^{5/4}\frac{7+4y}{16}\,dy
 =\frac{175}{256}=1-\left(\frac{25}{16}-1\right)^2 .
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \begin{scope}[x=1.65cm,y=1.65cm]
  \draw[hc line,fill=black!3] (0,0) circle[radius=1];
  \foreach \k in {-1,1}{
    \draw[markline] (-1.24,{.32*\k})--(.30,{1.475*\k});
    \draw[guide] (0,{1.25*\k})--(1.05,{1.25*\k});
    \draw[guide] (-.6,{.8*\k})--(-1.29,{.8*\k});
    \node[dot] at (-.6,{.8*\k}) {};
    \node[dot] at (0,{1.25*\k}) {};
  }
  \draw[edge,hc arrow] (-.6,-.8)--(-.6,.8);
  \draw[hc bar] (0,-1.25)--(0,1.25);
  \foreach \k in {-1,1}{
    \draw[hc line,fill=white] (0,\k) circle[radius=1.5pt];
  }
  \node[left=2pt] at (-1.29,.8) {$b_y$};
  \node[left=2pt] at (-1.29,-.8) {$a_y$};
  \node[right=2pt] at (1.05,1.25) {$Y_b$};
  \node[right=2pt] at (1.05,-1.25) {$Y_a$};
  \node[below right=1pt] at (-.6,.8) {$b$};
  \node[above right=1pt] at (-.6,-.8) {$a$};
  \draw[axis] (.47,-.41)--(.47,.48) node[right,midway] {$R_t$};
 \end{scope}
 \begin{scope}[xshift=3.96cm,yshift=-1.36cm,x=2.62cm,y=2.96cm]
  \draw[axis] (-.08,0)--(2.27,0) node[right] {$s$};
  \draw[axis] (0,-.065)--(0,1.25);
  \draw[guide] (0,1)--(1,1)--(1,0);
  \draw[guide] ({25/16},0)--({25/16},{175/256});
  \draw[edge] (0,0) ..controls ({2/3},{4/3}) and ({4/3},{4/3}).. (2,0);
  \node[dot] at (1,1) {};
  \node[dot] at ({25/16},{175/256}) {};
  \node[above=4pt] at (1,1) {$1-(s-1)^2$};
  \node[left=2pt] at (0,1) {$1$};
  \node[below left=2pt] at (0,0) {$0$};
  \node[below=2pt] at (1,0) {$1$};
  \node[below=2pt] at ({25/16},0) {$\tfrac{25}{16}$};
  \node[below=2pt] at (2,0) {$2$};
  \node[above right=2pt] at ({25/16},{175/256}) {$\tfrac{175}{256}$};
 \end{scope}
\end{tikzpicture}
\caption{The $(u,y)$-section of the plane $f_{t_*}=0$.
The blue chord has $u=-3/5$. On $u=0$ the open dots are at
$y=\pm1$ and the tangents meet the line at $y=\pm5/4$.
Right, the time in \eqref{eq:linetime} divided by $H(t_*)$
against $s=(Y_b-Y_a)/(b_y-a_y)$. The two lines give
$(1,1)$ and $(25/16,175/256)$.}
\label{fig:support}
\end{figure}

\smallskip
\noindent\textit{Smoothness at the two ends.}
For $j=0,1$, Lemma \ref{lem:minimum} and \eqref{eq:ends} give
\[
 \left.
 \begin{aligned}
 t\to j,\quad &\varepsilon\to0,\\
 X\in K,\quad &x=P^\varepsilon(t,y,z)
 \end{aligned}
 \right\}\ \Longrightarrow\ X\to a(j).
\]
Indeed any limit lies on $x=P(j,y,z)$, and
$P(0,\cdot)=p_0$, $P(1,\cdot)\leqslant p_1$.
Set $y_*=(a_y+b_y)/2$, smooth in $t$ by reflection.
For fixed $d$, $\sup_t|R_t|<\infty$. Thus
\[
 \sup_{r\text{ between }y\text{ and }y_*}
 |X+(r-y)R_t-a(j)|
 \leqslant |X-a(j)|+|y-y_*|\sup_t|R_t|\longrightarrow0 .
\]
For $X=(x,y,z)$ this segment therefore stays in the unchanged region.
By uniqueness it reaches height $y_*$ at
\[
 Z=z(t,y_*,v)=z+(y_*-y)w_t\longrightarrow a_z(j).
\]

Now treat $Z$ as independent. Evaluate \eqref{eq:heights} at
$X_*=(p_t(y_*,Z),y_*,Z)$. Then
\[
 \partial_\xi t
 \begin{pmatrix}
 G_a(a)-G_a(X_*)\\ G_b(b)-G_b(X_*)
 \end{pmatrix}
 =
 \begin{pmatrix}
 \omega_0(X_*-a,\partial_\xi a)\\
 \omega_0(b-X_*,\partial_\xi b)
 \end{pmatrix}.
\]
At $\xi=j$ the right side vanishes for every $Z$.
Indeed $X_*-a(j)$ is tangent to $\partial K$ there and
$\partial_\xi a,\partial_\xi b$ are characteristic.
For either entry $N(\xi,Z)$ on the right,
\[
 \frac{N(\xi,Z)}{\partial_\xi t(\xi)}
 =\frac{\int_0^1\partial_\xi N(j+u(\xi-j),Z)\,du}
        {\int_0^1\partial_\xi^2 t(j+u(\xi-j))\,du},
 \qquad \partial_\xi^2 t(j)=(-1)^j\pi^2/2 .
\]
The two denominators $\rho_t(a),\rho_t(b)$ in \eqref{eq:heights}
tend to $\rho_j(a(j))>0$ by \eqref{eq:tiprate}. Thus the heights
are smooth in $(\xi-j,Z)$. Along $Z=(a_z+b_z)/2$,
\[
 (Y_a,Y_b)=(a_y,b_y)\longrightarrow(a_y(j),a_y(j)).
\]
By continuity, for $|t-j|$ small and $Z$ in an open neighborhood
$V_j$ of $a_z(j)$ the segment through $X_*$ spanning $y_*,Y_a,Y_b$
stays in the fixed unchanged region. For both ends we can choose
the same $\delta,\varepsilon_0>0$ so that
\[
 \begin{gathered}
 |t-j|<\delta,\quad 0<\varepsilon<\varepsilon_0,\quad X(t,y,v)\in K\\
 \Longrightarrow\quad Z=z(t,y_*,v)\in V_j,\qquad
 X(t,r,v)=X_*+(r-y_*)R_t
 \quad(r\text{ between }Y_a,Y_b).
 \end{gathered}
\]
Otherwise, take $|t-j|,\varepsilon<1/k$ violating this implication
for each $k$. Then $Z\to a_z(j)$, and uniqueness on the two
segments gives a contradiction.

For fixed $0<\varepsilon<\varepsilon_0$ substitute $Z=z(t,y_*,v)$
on the relatively open set
\[
 \{(t,v)\in[0,1]\times\R^{2n-2}: |t-j|<\delta,\ z(t,y_*,v)\in V_j\}.
\]
Reflection in $\xi=j$ fixes $t,v,X_*$ and interchanges $a,b$.
On the punctured interval it sends
\[
 (G_a,G_b)\longmapsto(-G_b,-G_a),\qquad
 (\rho_t(a),\rho_t(b))\longmapsto(\rho_t(b),\rho_t(a)),
 \qquad (Y_a,Y_b)\longmapsto(Y_b,Y_a).
\]
Thus the midpoint in \eqref{eq:capcenter} is smooth and even
in $\xi-j$. Since $|t-j|=\sin^2(\pi(\xi-j)/2)$, the argument
in the proof of Lemma \ref{lem:pairing} gives a smooth local
extension in $(t,v)$ across $t=j$. At the unique $v$ with
$X(j,a_y(j),v)=a(j)$ both heights equal $a_y(j)$, so the center
is $Q(j,a_y(j),v)$.

\smallskip
\noindent\textit{Local centers in the middle.}
Choose a compact $I\subset(0,1)$ whose interior and the two
end intervals cover $[0,1]$. Fix $0<\varepsilon<\varepsilon_0$
small enough for Lemma \ref{lem:pairtime}.
For $(t,v)\in[0,1]\times\R^{2n-2}$ put
\[
 \mathcal{Q}(t,v)=\{Q(t,y,v):X(t,y,v)\in K\}.
\]
The inverse chart is continuous on $K$, so $X^{-1}(K)$ is compact.
Its image
\[
 \operatorname{graph}\mathcal{Q}
   =\{(t,v,Q(t,y,v)):(t,y,v)\in X^{-1}(K)\}
\]
and the projection of this graph to $(t,v)$ are therefore compact.
For $t\in\inter I$ and $\mathcal{Q}(t,v)\ne\varnothing$,
the allowed interval is
\[
 \max\mathcal{Q}(t,v)-\frac{H(t)}{2}\leqslant c(t,v)
 \leqslant\min\mathcal{Q}(t,v)+\frac{H(t)}{2}.
\]
If $\operatorname{diam}\mathcal{Q}(t,v)<H(t)$,
\[
 \max_{Q\in\mathcal{Q}(t,v)}
 \left|Q-\frac{\min\mathcal{Q}(t,v)+\max\mathcal{Q}(t,v)}{2}\right|
 =\frac{\operatorname{diam}\mathcal{Q}(t,v)}{2}<\frac{H(t)}{2}.
\]
Fix this midpoint $c_0$. The projection to $(t,v)$ of
\[
 \{(t,v,q)\in\operatorname{graph}\mathcal{Q}:
                         |q-c_0|\geqslant H(t)/2\}
\]
is compact and misses the given pair. Hence the same constant
works strictly on a neighborhood.

If $\operatorname{diam}\mathcal{Q}(t,v)=H(t)$, the two extreme
points are $a(t),b(t)$ by Lemma \ref{lem:pairtime}. The chord
is a trajectory segment and $Q$ increases strictly, so
\[
 \{y:X(t,y,v)\in K\}=[a_y(t),b_y(t)] .
\]
By compactness of the chord, for some $\eta>0$ and all nearby
$(t',v')$ the line through $X(t',y_*(t'),v')$ in direction $R_{t'}$
stays in the unchanged region for $a_y(t)-\eta\leqslant y\leqslant b_y(t)+\eta$.
By uniqueness it agrees there with the trajectory. Shrinking
the neighborhood gives
\[
 \{Y_a(t',v'),Y_b(t',v')\}\cup\{y:X(t',y,v')\in K\}
   \subset [a_y(t)-\eta,b_y(t)+\eta].
\]
Indeed the support heights vary continuously. If the inclusion failed
along $(t',v')\to(t,v)$, compactness of $X^{-1}(K)$ would give
a limiting height in $[a_y(t),b_y(t)]$ at distance at least
$\eta$ from that interval.
Use \eqref{eq:capcenter} on this neighborhood.

Cover the compact projection by finitely many such neighborhoods,
using the smooth extensions at the ends. For a subordinate smooth
partition of unity $(\chi_i)$ near the projection and local centers $c_i$,
\[
 c=\sum_i\chi_i c_i,\qquad
 |Q-c|\leqslant\sum_i\chi_i|Q-c_i|\leqslant H(t)/2.
\]
All active inequalities are strict off the endpoints. On a chord,
\[
 c_i(t,v)=Q(t,a_y,v)+H(t)/2=Q(t,b_y,v)-H(t)/2
 \qquad(\chi_i(t,v)>0)
\]
since the allowed interval is a singleton. Multiply $c$ by a
smooth compactly supported cutoff equal to one near the projection
and extend by zero.

\smallskip
\noindent\textit{Symplectic translation.}
Let $\psi_t:\R^{2n-2}\to\R^{2n-2}$ be the inverse of the
Hamiltonian flow from $0$ to $t$ of $c(t,\cdot)$.
Compact support gives completeness. For $n=1$ the transverse
map is the identity on a point. Since $\iota_{X_c}\Omega=d_v c$,
\begin{align*}
 \partial_t\psi_t&=-D\psi_t X_c,\\
 \Omega(D\psi_t\,\eta,\partial_t\psi_t)&=-\Omega(\eta,X_c)=d_v c(\eta),\\
 d(Q-c)\wedge dt+\psi^*\Omega
 &=dQ\wedge dt-d_v c\wedge dt+\Omega_v+d_v c\wedge dt
  =dQ\wedge dt+\Omega_v ,
\end{align*}
where $\psi(t,v)=\psi_t(v)$. Hence the diffeomorphism
\begin{equation}\label{eq:centerflow}
       (Q,t,v)\longmapsto (Q-c(t,v),t,\psi_t(v))
\end{equation}
of $\R^2\times\R^{2n-2}$ is symplectic.

\begin{proof}[Proof of Theorem \ref{thm:ordered}]
Set $q=Q-c(t,v)$. By \eqref{eq:graphform} and \eqref{eq:centerflow},
$(q,t,\psi_t(v))$ are symplectic coordinates near $K$. By \eqref{eq:center},
\[
 X(t,y,v)\in K\ \Longrightarrow\
 0\leqslant t\leqslant1,\qquad |q|\leqslant H(t)/2.
\]
By \eqref{eq:pairarea} there is a unique increasing bijection $s:[0,1]\to[-1,1]$ satisfying
\[
 \frac{1}{\mathcal{A}(\gamma)}\int_0^t H(u)\,du
                 =\frac{2}{\pi}\int_{-1}^{s(t)}\sqrt{1-w^2}\,dw .
\]
The quotient $H(t)/\sqrt{t}$ extends smoothly and positively to zero.
The substitutions $u=tr$ and $w=-1+(s+1)r$ give
\begin{align*}
 \int_0^t H(u)\,du
   &=t^{3/2}\int_0^1\sqrt{r}\,\frac{H(tr)}{\sqrt{tr}}\,dr,\\
 \int_{-1}^s\sqrt{1-w^2}\,dw
   &=(s+1)^{3/2}\int_0^1\sqrt{r}\sqrt{2-(s+1)r}\,dr .
\end{align*}
The integrals on the right are smooth and positive at the end.
Take the power $2/3$ and apply the inverse function theorem.
At $1$ the complementary areas give the same formulas with
$t,s,H(u)$ replaced by $1-t,-s,H(1-u)$. Thus $s$ extends smoothly
with $s'>0$ on an open interval containing $[0,1]$. Differentiation gives
\[
 H(t)=\frac{2\mathcal{A}(\gamma)}{\pi}s'(t)\sqrt{1-s(t)^2},\qquad
 \lim_{t\to j}\frac{H(t)}{\sqrt{|t-j|}}
   =\frac{2\sqrt{2}\mathcal{A}(\gamma)}{\pi}s'(j)^{3/2}
   \quad(j=0,1).
\]
The map
\begin{equation}\label{eq:round}
 (q,t)\longmapsto
 \left(\sqrt{\frac{\pi}{\mathcal{A}(\gamma)}}\,\frac{q}{s'(t)},
       \sqrt{\frac{\mathcal{A}(\gamma)}{\pi}}\,s(t)\right)
\end{equation}
is injective on this open strip since $s'>0$.
Its Jacobian and boundary values are given by
\begin{align*}
 d\left(\frac{q}{s'(t)}\right)\wedge d s(t)
 &=\left(\frac{dq}{s'(t)}-\frac{qs''(t)}{s'(t)^2}\,dt\right)
           \wedge s'(t)\,dt=dq\wedge dt,\\
 q=\pm H(t)/2\quad&\longmapsto\quad
 \sqrt{\frac{\mathcal{A}(\gamma)}{\pi}}\,
             \bigl(\pm\sqrt{1-s(t)^2},s(t)\bigr).
\end{align*}
See Figure \ref{fig:rounding}. In the coordinates of \eqref{eq:graphform}
the resulting symplectic embedding is
\[
 \Phi(X(t,y,v))=\left(
   \sqrt{\frac{\pi}{\mathcal{A}(\gamma)}}\,
                  \frac{Q(t,y,v)-c(t,v)}{s'(t)}
   +i\sqrt{\frac{\mathcal{A}(\gamma)}{\pi}}\,s(t),\ \psi_t(v)\right).
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \begin{scope}[x=1.03cm,y=4.12cm]
   \pgfmathsetmacro{\halflevel}{(3-sqrt(5))/2}
   \fill[hcblue!12] plot[domain=-90:0,samples=91,variable=\T]
     ({sqrt(5-4*sin(\T))*cos(\T)},{(3-sqrt(5-4*sin(\T)))/2})
     --plot[domain=180:270,samples=91,variable=\T]
     ({sqrt(5-4*sin(\T))*cos(\T)},{(3-sqrt(5-4*sin(\T)))/2})--cycle;
   \draw[hc line] plot[domain=-90:270,samples=361,variable=\T]
     ({sqrt(5-4*sin(\T))*cos(\T)},{(3-sqrt(5-4*sin(\T)))/2})--cycle;
   \foreach \w in {-.5,.5}{
     \pgfmathsetmacro{\heightsec}{(3-sqrt(5-4*\w))/2}
     \pgfmathsetmacro{\radiussec}{sqrt((5-4*\w)*(1-\w*\w))}
     \draw[guide] (-\radiussec,\heightsec)--(\radiussec,\heightsec);
   }
   \draw[edge,hc arrow] ({-sqrt(5)},\halflevel)--({sqrt(5)},\halflevel);
   \draw[axis] (-2.88,-.025)--(-2.88,1.10) node[above] {$t$};
   \draw[guide] (-2.88,0)--(0,0) (-2.88,1)--(0,1)
          (-2.88,\halflevel)--({-sqrt(5)},\halflevel);
   \node[left=2pt] at (-2.88,\halflevel) {$t_*$};
   \node[left=2pt] at (-2.88,0) {$0$};
   \node[left=2pt] at (-2.88,1) {$1$};
   \node[above=3pt] at (0,\halflevel) {$H(t_*)$};
   \foreach \u in {-1,1} \node[dot] at ({\u*sqrt(5)},\halflevel) {};
 \end{scope}
 \draw[axis] (2.72,2.06)--(4.74,2.06)
              node[midway,above=2pt] {$s(t)$};
 \begin{scope}[xshift=7.26cm,yshift=2.06cm,x=2.06cm,y=2.06cm]
   \fill[hcblue!12] (-1,0) arc[start angle=180,end angle=360,radius=1]--cycle;
   \draw[hc line] (0,0) circle[radius=1];
   \foreach \w in {-.5,.5}
     \draw[guide] ({-sqrt(1-\w*\w)},\w)--({sqrt(1-\w*\w)},\w);
   \draw[edge,hc arrow] (-1,0)--(1,0);
   \foreach \u in {-1,1} \node[dot] at (\u,0) {};
   \node[above=3pt] at (0,0) {$2$};
   \node[above=2pt] at (0,1) {$1$};
   \node[below=2pt] at (0,-1) {$-1$};
 \end{scope}
\end{tikzpicture}
\caption{Area matching for $s(t)=3t-t^2-1$ and disk area $\pi$.
At $t_*=(3-\sqrt{5})/2$ the width $2\sqrt{5}$ maps to the
diameter. The shaded regions have area $\pi/2$. Dashed chords
correspond to $s(t)=\pm1/2$.}
\label{fig:rounding}
\end{figure}

For $X=X(t,y,v)\in K$ write $\Phi(X)=(z_1,z')$. By \eqref{eq:center},
\[
 \mathcal{A}(\gamma)-\pi|z_1|^2
 =\frac{\pi^2}{\mathcal{A}(\gamma)s'(t)^2}
   \left(\frac{H(t)^2}{4}-q^2\right)\geqslant0
\]
with equality exactly for $X\in\{a(t),b(t)\}$,
including $t=0,1$. At $w\in\Phi(\gamma)$ the nonzero differential
of $\pi|z_1|^2$ annihilates $T_w\Phi(\partial K)$. By symplecticity,
\begin{align*}
 T_w\Phi(\partial K)&=T_w\partial Z(\mathcal{A}(\gamma)),\\
 T_w\Phi(\gamma)
   &=\ker\bigl(\omega_0|_{T_w\Phi(\partial K)}\bigr)=\R(iw_1,0).
\end{align*}
Hence $z'=z'_0$ is constant on $\Phi(\gamma)$. By convexity
$[a(t),b(t)]\subset K$. Along this chord $(t,v)$ is fixed,
so $\psi_t(v)=z'_0$. Since $\partial_y Q>0$, \eqref{eq:width}
and \eqref{eq:center} give the full interval $-H(t)/2\leqslant q\leqslant H(t)/2$.
Thus \eqref{eq:round} gives
\[
 \bigcup_{0\leqslant t\leqslant1}\Phi([a(t),b(t)])
  =\{(z_1,z'_0):\pi|z_1|^2\leqslant\mathcal{A}(\gamma)\}
  \subset\Phi(K).
\]
Its boundary is exactly $\Phi(\gamma)$.
Precompose with the affine symplectic coordinate change used
in \eqref{eq:shortarc}. Lemma \ref{lem:extension} extends the
resulting embedding near the original $K$ to a compactly
supported Hamiltonian diffeomorphism.
\end{proof}

\subsection{A containing ellipsoid}
Write the target as $\C\times\C^{n-1}$ with coordinates $(z_1,z')$.

\begin{proposition}\label{prop:ellipsoid}
In Theorem \ref{thm:ordered} suppose that for two distinct points
$P,S$ of $\gamma$ the second fundamental form of $\partial K$
at $P$ is positive definite on
\begin{equation}\label{eq:sectioncurvature}
                T_P\partial K\cap(\R(S-P))^{\omega_0}.
\end{equation}
One can choose $\Phi$ so that for some finite $B>\mathcal{A}(\gamma)$,
\[
 \{(z_1,0):\pi|z_1|^2\leqslant\mathcal{A}(\gamma)\}
    \ \subset\ \Phi(K)\
    \subset\ \left\{(z_1,z'):
     \frac{\pi|z_1|^2}{\mathcal{A}(\gamma)}+\frac{\pi|z'|^2}{B}\leqslant1\right\}.
\]
The intersection with the ellipsoid boundary is precisely
\[
          \Phi(\gamma)=\{(z_1,0):\pi|z_1|^2=\mathcal{A}(\gamma)\}.
\]
\end{proposition}

Let $\mathrm{II}_P$ denote the second fundamental form at $P$.
For a positive characteristic vector $v$ at $P$, strict support gives
\[
 \omega_0(v,S-P)=-|v|\langle\nu(P),S-P\rangle>0 .
\]
Thus \eqref{eq:sectioncurvature} is a hyperplane in $T_P\partial K$.
Since $\mathrm{II}_P\geqslant0$, the condition is equivalent to
\[
 \ker\mathrm{II}_P\cap(\R(S-P))^{\omega_0}=\{0\}
 \ \Longleftrightarrow\
 \begin{cases}
 \mathrm{II}_P>0,\quad\text{or}\\
 \ker\mathrm{II}_P=\R u,\quad\omega_0(u,S-P)\ne0 .
 \end{cases}
\]

\begin{proof}
For $n=1$ use Theorem \ref{thm:ordered}. Suppose $n\geqslant2$.
Transversality makes the condition open in $(P,S)$.
For an affine symplectic map $F$ with linear part $L$,
\[
 \mathrm{II}^{F(K)}_{F(P)}(Lh,Lh)
   =\frac{\mathrm{II}_P(h,h)}{|L^{-\mathsf{T}}\nu(P)|}.
\]
Choose the origin in \eqref{eq:shortarc} near $P$ by
Section \ref{subsec:short}. For small $d$ the short arc misses $S$,
so $b(t_*)=S$ for a unique $0<t_*<1$. By openness and invariance,
\[
 \mathrm{II}_{a(t)}>0\quad\text{on}\quad
 T_{a(t)}\partial K\cap(\R R_t)^{\omega_0}\qquad(t\text{ near }t_*).
\]
In the proof of Theorem \ref{thm:ordered} give \eqref{eq:capcenter} weight one
near this chord. Write $\Phi$ for the embedding after translating
the transverse coordinate of the circle to zero.

\smallskip
\noindent\textit{One endpoint.}
For $X=X(t,y,v)\in K$ near $a(t_*)$, Lemma \ref{lem:minimum} gives $f_t(X)=0$.
Normalize the projection of $\nu(a)$ onto $(\R R_t)^{\omega_0}$
to obtain $e$. By transversality $\langle\nu(a),e\rangle$
is bounded away from zero. Write
\[
 X-a=h-re,\qquad h\in T_a\partial K\cap(\R R_t)^{\omega_0},
 \qquad r=\frac{\langle\nu(a),a-X\rangle}{\langle\nu(a),e\rangle}
 \geqslant0 .
\]
For the signed distance $D$ to $\partial K$, negative inside,
\begin{align*}
 0\geqslant D(X)
 &=-r\langle\nu(a),e\rangle+\tfrac12\mathrm{II}_a(h,h)
                         +O(|h|^3+r|h|+r^2)\geqslant c|h|^2-2r,\\
 |X-a|^2&=|h|^2+r^2\leqslant(2/c+r)r
             \leqslant c_1^{-1}\langle\nu(a),a-X\rangle
\end{align*}
for some $c,c_1>0$ after shrinking the neighborhood.
Let $v_0(t)$ be the initial coordinate of the chord.
By \eqref{eq:linetime} and \eqref{eq:capcenter},
\[
 q+\frac{H(t)}2=Q(t,y,v)-Q(t,Y_a,v)
    +\frac{H(t)}2\left(\frac{Y_b-Y_a}{b_y-a_y}-1\right)^2 .
\]
Since $\partial_y Q>0$ and $\nabla G_a=|a'|\nu(a)$, \eqref{eq:heights} gives
\begin{align*}
 q+\frac{H(t)}{2}
 &\geqslant c_2(y-Y_a)
 =c_2\,\frac{|a'|}{\rho_t(a)}\langle\nu(a),a-X\rangle\\
 &\geqslant c_3|X-a|^2\geqslant c_4|v-v_0(t)|^2 .
\end{align*}
Here $v$ is smooth in $X$ and $H(t)/2-q=H(t_*)>0$
at $a(t_*)$. By \eqref{eq:centerflow} and \eqref{eq:round},
\begin{align*}
 |z'|&=|\psi_t(v)-\psi_t(v_0(t))|\leqslant C|v-v_0(t)|,\\
 \mathcal{A}(\gamma)-\pi|z_1|^2
 &=\frac{\pi^2}{\mathcal{A}(\gamma)s'(t)^2}
          \left(\frac{H(t)^2}{4}-q^2\right)\geqslant c_5|z'|^2.
\end{align*}

\smallskip
\noindent\textit{The whole circle.}
Put $p=\pi|z_1|^2-\mathcal{A}(\gamma)$ and
$\theta=\arg z_1/(2\pi)\in\R/\mathbb{Z}$ for $z_1\ne0$.
Let $\theta_*$ be the angle of $\Phi(a(t_*))$. It is attained
on $p=0$ in $\Phi(K)$ only at $\Phi(a(t_*))$.
By compactness of the complement of the preceding neighborhood,
for some interval $I$ about $\theta_*$ and $0<\eta<\mathcal{A}(\gamma)$,
\[
 \theta\in I,\quad -\eta\leqslant p\leqslant0
        \ \Longrightarrow\ -p\geqslant c_5|z'|^2
              \quad\text{on the image of }K.
\]
Take $\beta\in C^\infty_c(I)$, $\beta\geqslant0$,
$\int\beta\,d\theta=1$, and $g$ periodic with $g'=\beta-1$
as in Figure \ref{fig:gap}, now with period one.
Fix $M>\max_{\Phi(K)}|z'|^2$. Take the Hamiltonian
\[
 \chi(p,|z'|^2)g(\theta)|z'|^2,\qquad
 0\leqslant\chi\leqslant1,\qquad
 \chi=1\ \text{near }[-3\eta/4,\eta/4]\times[0,M],
\]
with $\chi$ smooth and compactly supported in $p>-\eta$.
Extend by zero near $z_1=0$. Since $dx_1\wedge dy_1=dp\wedge d\theta$,
\[
 \dot p=\chi(\beta(\theta)-1)|z'|^2,\qquad
 \dot z'=-2ig(\theta)(\chi+|z'|^2\partial_2\chi)z'
 \quad\Longrightarrow\quad \frac{d}{ds}|z'|^2=0 .
\]
For $\delta>0$ with $\delta\max\beta<c_5$ and
$\delta M\|\beta-1\|_\infty<\eta/4$, we have $|p(s)-p|<\eta/4$
on $\Phi(K)$ for $0\leqslant s\leqslant\delta$.
If $p\geqslant-\eta/2$, then $\chi=1$ throughout, $\dot\theta=0$
and the time-$\delta$ map is
\begin{equation}\label{eq:angular}
 (p,\theta,z')\longmapsto
 \bigl(p+\delta(\beta(\theta)-1)|z'|^2,\theta,
                              e^{-2i\delta g(\theta)}z'\bigr).
\end{equation}
For $p<-\eta/2$ we have $-p(\delta)>\eta/4$. Thus
\[
 -p(\delta)\geqslant
 \begin{cases}
  \dfrac{\eta}{4M}|z'|^2,& p<-\eta/2,\\
  (c_5-\delta\max\beta)|z'|^2,&p\geqslant-\eta/2,\quad\theta\in I,\\
  \delta |z'|^2,&p\geqslant-\eta/2,\quad\theta\notin I .
 \end{cases}
\]
The flow fixes $\{z'=0\}$ pointwise. On the new image,
\[
 \mathcal{A}(\gamma)-\pi|z_1|^2\geqslant c_6|z'|^2,\qquad
 c_6=\min\left\{\frac{\eta}{4M},c_5-\delta\max\beta,\delta\right\}>0 .
\]
Choose $B>\mathcal{A}(\gamma)$ with $\pi\mathcal{A}(\gamma)/B<c_6$.
Then
\[
 \frac{\pi|z_1|^2}{\mathcal{A}(\gamma)}+\frac{\pi|z'|^2}{B}
 \leqslant 1-\left(\frac{c_6}{\mathcal{A}(\gamma)}
                              -\frac{\pi}{B}\right)|z'|^2.
\]
Equality with one holds only on the original contact circle.
Apply Lemma \ref{lem:extension}.
\end{proof}

\begin{corollary}\label{cor:uniform}
For a fixed smooth strictly convex body $K$ the maps in
Corollary \ref{cor:contact} can be supported in a common compact
set. If every systole contains a pair satisfying the curvature
condition of Proposition \ref{prop:ellipsoid}, the maps may also
be chosen with a common ellipsoid as in that proposition.
\end{corollary}

\begin{proof}
Fix $x_*\in\inter K$ and let $\phi^\tau$ be the flow on $\partial K$
of $x\mapsto 2c_{\mathrm{EHZ}}(K)J\nabla g_{K-x_*}(x-x_*)$.
By \eqref{eq:characteristic} the normalized systoles are
\[
 \gamma_u(\tau)=\phi^\tau(u),\qquad
 u\in\mathcal{F}=\{u\in\partial K:\phi^1(u)=u\}.
\]
Indeed,
\[
 \tfrac{1}{2}\omega_0(\gamma_u-x_*,\dot{\gamma}_u)
  =c_{\mathrm{EHZ}}(K)\langle\gamma_u-x_*,\nabla g_{K-x_*}(\gamma_u-x_*)\rangle
  =c_{\mathrm{EHZ}}(K).
\]
The fixed point set $\mathcal{F}$ is compact. Smooth dependence gives
continuity of $u\mapsto\gamma_u$ in $C^\infty$. Fix $u_0\in\mathcal{F}$ and a small compact relative
neighborhood $N$ of $u_0$.

\smallskip
\noindent\textit{Common coordinates and chord estimates.}
By Section \ref{subsec:short} choose $\tau_0$ with
\[
 \inf_{u\in N}\omega_0(\dot{\gamma}_u(\tau_0),\ddot{\gamma}_u(\tau_0))>0
\]
after shrinking $N$. Under the additional assumption with
$n\geqslant2$, first fix a pair $P,S$ on $\gamma_{u_0}$ as in
Proposition \ref{prop:ellipsoid} and choose $\gamma_{u_0}(\tau_0)$
near $P$. For the normalized derivatives $e_u,f_u$ of \eqref{eq:shortarc},
\[
 \omega_0(e_u,f_u)=1,\qquad
 \Pi_u h=h-\omega_0(h,f_u)e_u+\omega_0(h,e_u)f_u
             \in\operatorname{span}\{e_u,f_u\}^{\omega_0}.
\]
Apply $\Pi_u$ to a fixed complementary basis and orthogonalize
symplectically. After shrinking $N$ the coordinates vary
continuously and $dx_u/d\tau>0$ on a common arc.
For $0\leqslant\chi\leqslant1$ supported there and one near
$\tau_0$, use
\[
 \chi\,dx_u+
 \frac{1-\int\chi\,dx_u}{\int(1-\chi)\,d\tau}(1-\chi)\,d\tau,
 \qquad \sup_{u\in N}\int\chi\,dx_u<1.
\]
This density has mass one and is uniformly positive.
Write $L_u$ for the affine symplectic coordinate change and
$K_u=L_u(K)$. In the new parametrization and coordinates
$\gamma_u$ still depends continuously on $u$ in $C^\infty$.
Thus \eqref{eq:secants} is uniform and for $d_i\downarrow0$,
$u_i\to u$ the limiting cases in Lemma \ref{lem:pairing}
apply to $\gamma_u$.

Fix a common small $d$. When $P,S$ are prescribed, take
$0<t_*<1$ with $b_{u_0}(t_*)=L_{u_0}(S)$. For small $d$ the pair
$a_{u_0}(t_*),b_{u_0}(t_*)$ satisfies the curvature condition.
Keep $t_*$ fixed, allowing $b_u(t_*)$ to vary.
As in Lemma \ref{lem:minimum}, with diagonal value $-\partial_t p_{u,t}$,
\[
 \inf_{\substack{u\in N,\ (t,y,z)\in\mathcal{D}_u\\0\leqslant s\leqslant t}}
 \frac{p_{u,s}(y,z)-p_{u,t}(y,z)}{t-s}>0
\]
by compactness. The integral formula there keeps the quotient
positive near $\{(u,t,y,z): u\in N,\ (t,y,z)\in\mathcal{D}_u\}$.
Restrict ambient cutoffs to $u\in N$.

\smallskip
\noindent\textit{Extension and smoothing.}
The integral for even division in Lemma \ref{lem:pairing} is
continuous in every $C^\ell$ with parameters. For the extension
across $j$ take the same $r_k$ there for all $u\in N$. Indeed
\[
 \sup_{u\in N}\left\|
 \eta\left(\frac{t-j}{r_k}\right)
       \frac{(t-j)^k}{k!}\,\partial_t^k h_u(j,\cdot)
 \right\|_{C^{k-1}}\leqslant C_k r_k\leqslant2^{-k}
                         \quad(k\geqslant1)
\]
on the compact parameter ranges, since the jets are continuous
in $u$. Hence the extensions vary continuously in $C^\infty$.

On spatial compact sets,
\[
 \|P_u-P_{\tilde{u}}\|_\infty
   \leqslant\sup_{0\leqslant s\leqslant1}
       \|p_{u,s}-p_{\tilde{u},s}\|_\infty\quad(0\leqslant t\leqslant1).
\]
The end extension is continuous as well. For fixed $\varepsilon$, convolution gives
\[
 u_i\to u\quad\Longrightarrow\quad P_{u_i}\to P_u\
    \text{locally uniformly}
 \quad\Longrightarrow\quad
 P_{u_i}^{\varepsilon}\to P_u^\varepsilon\ \text{in }C^\infty_{\mathrm{loc}} .
\]
The transformed bodies vary continuously in Hausdorff distance.
In the end argument any sequence $u_i\to u$, $t_i\to j$,
$\varepsilon_i\downarrow0$ with $X_i$ in the corresponding
bodies and graphs satisfies
\[
 X_i\to a_u(j),\qquad
 Z_i=z_i+(y_{*,i}-y_i)w_{u_i,t_i}\to a_{u,z}(j)
 \qquad (X_i=(x_i,y_i,z_i)).
\]
Here the first limit follows from uniform convergence on compact
sets and strict support for the limiting body. The second uses
$\sup_{u,t}|R_{u,t}|<\infty$. The smooth division in
\eqref{eq:heights} is continuous in $u$, so we can choose the end
intervals and a common upper bound on $\varepsilon$ first.
Choose a compact interval $I\subset(0,1)$ whose interior covers
the remainder and contains $t_*$ when prescribed.
On $N\times I$, \eqref{eq:twotilts} and \eqref{eq:smoothtime}
give a common $k$, bounded trajectory segments and
\[
 \sup_{u\in N,\ t\in I,\ (y,z)\in C}
 \bigl(-\partial_t P_u^\varepsilon
       -dT_{u,t}(P_u^\varepsilon,y,z)U[P_u^\varepsilon]\bigr)_+
           \longrightarrow0
\]
for each compact $C$. If \eqref{eq:timewidth} or its equality
case failed for $\varepsilon_i\downarrow0$, take $u_i\to u\in N$.
The two support deficits again tend to zero. The fixed unchanged
neighborhood in the product gives the same contradiction as in
Lemma \ref{lem:pairtime}. Fix one $\varepsilon$.

\smallskip
\noindent\textit{Centers.}
The flows and their inverses depend continuously on $u$ in
$C^\infty$ on compact sets. In the original coordinates on $K$,
write $t_u,v_u,Q_u$ for the resulting functions. Then
\[
 \{(u,t_u(X),v_u(X),Q_u(X)):u\in N,\ X\in K\}
 \quad\text{is compact}.
\]
For a constant $c_0$ the exceptional set
\[
 \{(u,t,v):\exists X\in K,\ (t_u(X),v_u(X))=(t,v),\
            |Q_u(X)-c_0|\geqslant H_u(t)/2\}
\]
is therefore compact. Strict centers persist locally.
At equality in the middle use the enlarged height interval
locally in $(u,t,v)$ as for \eqref{eq:center}. At the ends use
the extensions of \eqref{eq:capcenter}. Restrict a finite smooth partition on an
ambient neighborhood of the projection to $u\in N$.
When $t_*$ is prescribed, \eqref{eq:capcenter} works near the
compact set of chord parameters $\{(u,t_*,v_{0,u}(t_*)):u\in N\}$.
Give it weight one on a smaller neighborhood by a smooth cutoff.
With a common compact cutoff equal to one near the projection,
\[
 c_u(t,v)=\sum_i\chi_i(u,t,v)c_{u,i}(t,v),\qquad
 u\longmapsto(c_u,s_u)\ \text{continuous in }C^\infty .
\]
Only time and spatial derivatives occur here. The endpoint
divisions and the inverse function theorem for the area integrals give
$\min_{N\times[0,1]}s'_u(t)>0$, hence a common extension interval
with $s'_u>0$. Evaluation at $a_u(0)$ gives the transverse coordinate
of the circle continuously in $u$. Translate it to zero.

Precompose with $L_u$ to obtain embeddings $F_u$ near $K$.
The joint domain is relatively open around $N\times K$ by
strict decrease and the implicit function theorem. By compactness
it contains $N\times V$ for a common convex neighborhood $V$ of $K$.

\smallskip
\noindent\textit{The additional curvature condition.}
Suppose $n\geqslant2$ and the pair $P,S$ was prescribed. After shrinking $N$,
for some $\sigma>0$ we have
\[
 \inf_{\substack{u\in N,\ |t-t_*|\leqslant\sigma,\ |h|=1\\
  h\in T_{a_u(t)}\partial K_u\cap(\R R_{u,t})^{\omega_0}}}
 \mathrm{II}_{a_u(t)}(h,h)>0
\]
by transversality and compactness. For the signed distance $D$
to $\partial K$ take the defining functions
\[
 D_u=D\circ L_u^{-1},\qquad
 D^2D_u|_{T\partial K_u}=|\nabla D_u|\,\mathrm{II}^{K_u}.
\]
Continuity of $L_u$ gives uniform $C^3$ bounds and a positive
lower bound for $|\nabla D_u|$ near the boundaries. On the compact
family of chords at $t_*$, $-\partial_t P_u^\varepsilon$,
$|a'_u|/\rho_{u,t_*}(a_u)$ and $H_u(t_*)$ have positive minima.
The inverse charts and transverse maps have bounded first
derivatives nearby. The endpoint estimate in
Proposition \ref{prop:ellipsoid} gives $r_0,c_5>0$ such that for
$\widehat a_u=L_u^{-1}a_u(t_*)$, $u\in N$ and $X\in K$,
\[
 |X-\widehat a_u|<r_0,\quad (z_1,z')=F_u(X)
 \quad\Longrightarrow\quad
 c_{\mathrm{EHZ}}(K)-\pi|z_1|^2\geqslant c_5|z'|^2 .
\]
Rotate the first coordinate continuously in $u$ so that
$F_u(\widehat a_u)=(\sqrt{c_{\mathrm{EHZ}}(K)/\pi},0)$.
By exact contact and injectivity the compact set
\[
 \{F_u(X):u\in N,\ X\in K,\ |X-\widehat a_u|\geqslant r_0\}
\]
misses this point. Since $p=\pi|z_1|^2-c_{\mathrm{EHZ}}(K)=0$ forces
$z'=0$, the same interval about $\theta=0$ and the same $\eta>0$
work for all $u$.
Bound $|z'|^2$ by one $M$ on $\bigcup_{u\in N}F_u(K)$.
The same $\beta,g,\chi,\delta$ in \eqref{eq:angular} give
\[
 c_{\mathrm{EHZ}}(K)-\pi|z_1|^2\geqslant c_6|z'|^2,\qquad
 c_6>0,\quad u\in N .
\]
Take $B_N>c_{\mathrm{EHZ}}(K)\max\{1,\pi/c_6\}$, or simply
$B_N>c_{\mathrm{EHZ}}(K)$ for $n=1$.

\smallskip
\noindent\textit{Common support.}
Include the preceding compositions in $F_u$ when used.
Choose a compact convex neighborhood $K'\subset V$ with
$K\subset\inter K'$. The rescaling isotopy of Lemma \ref{lem:extension}
satisfies
\[
 \sup_{\substack{u\in N,\ 0\leqslant s\leqslant1\\x\in K'}}
       |F_{u,s}(x)|
 \leqslant\sup_{u\in N}|F_u(x_*)|
        +\operatorname{diam}(K')\sup_{u\in N,\ x\in K'}\|DF_u(x)\|<\infty .
\]
For $S_u=DF_u(x_*)$ the affine part is bounded as well, since
$\|(S_u^{\mathsf{T}}S_u)^{s/2}\|\leqslant\max\{1,\|S_u\|\}$ and the
unitary factors have norm one. A source cutoff inside $K'$ gives
a support ball of radius $R_N$ containing both tracks.

Take a finite cover of $\mathcal{F}$ by the relative interiors of
the sets $N_i$. Choose one map for each $u$. Then
\[
 \operatorname{supp}\Phi_u\subset
       \{|z|\leqslant\max_i R_{N_i}\},\qquad B=\max_i B_{N_i}
\]
where the choice of $B$ applies under the curvature condition.
Enlarging $B$ preserves strict containment off the circle.
\end{proof}

\subsection{The order of contact}
\begin{proposition}\label{prop:flat}
Let $n\geqslant2$ and let $F:[0,\infty)\to[0,\infty)$ be smooth,
strictly increasing and convex, with $F(0)=0$ and $F(s)<s$ for
$0<s\leqslant1$. Suppose $F(s)=O(s^m)$ at zero for an integer
$m\geqslant2$. The body
\[
 K=\{(z_1,w)\in\C\times\C^{n-1}:
                   \pi|z_1|^2+F(\pi|w|^2)\leqslant1\}
\]
is smooth and strictly convex and has $c_{\mathrm{EHZ}}(K)=1$.
Let $\Phi$ be any symplectic embedding of a neighborhood of $K$
with $\Phi(K)\subset\overline{Z(1)}$. After translation in the
transverse directions, $\Phi$ takes the first coordinate circle
$\{\pi|z_1|^2=1,\ w=0\}$ to itself. There is a constant $C_m$
depending on $F$ and $\Phi$ such that near this circle
\begin{equation}\label{eq:flat}
        0\leqslant 1-\pi|z_1|^2\leqslant C_m |w|^{2m}
                       \qquad ((z_1,w)\in\Phi(\partial K)).
\end{equation}
If $F^{(m)}(0)>0$, the right-hand side cannot be replaced by
$o(|w|^{2m})$ uniformly along the circle.
\end{proposition}

An ellipsoid as in Proposition \ref{prop:ellipsoid} with first axis of capacity one
would force $w=0$ on the contact circle and give, for $\delta=1/B$,
\[
 0<\delta\pi\leqslant\frac{1-\pi|z_1|^2}{|w|^2}
 \leqslant C_m|w|^{2m-2}\longrightarrow0
 \qquad(w\to0,\ w\ne0)
\]
on the image boundary. Such points approach the circle since $2n-1>1$.
The two examples
\[
 F(s)=s^m/2,\qquad
 F(s)=\int_0^s e^{-1/u}\,du\leqslant s e^{-1/s}\quad(s>0)
\]
give sharp uniform order $2m$ and vanishing to every order, respectively.
Figure \ref{fig:flat} compares the first example for $m=2$
with the enlargement in Section \ref{sec:higher}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \foreach \xoff/\shiftval in {0/0,6.74/.25}{
  \begin{scope}[xshift=\xoff cm,x=3.34cm,y=3.13cm]
   \fill[hcblue!7] (0,0)..controls ({sqrt(2)/3},0)
       and ({2*sqrt(2)/3},{1/3})..({sqrt(2)},1)--(0,1)--cycle;
   \ifdim\xoff pt=0pt
    \fill[hcrust!14] (0,0)..controls ({1/3},0)
         and ({2/3},{1/6})..(1,.5)--cycle;
   \fi
   \draw[axis] (0,-.34)--(0,1.20) node[above] {$1-\pi|z_1|^2$};
   \draw[axis] (0,0)--(1.63,0) node[right] {$s$};
   \draw[guide] (0,1)--({sqrt(2)},1)--({sqrt(2)},0);
   \draw[edge] (0,0)..controls ({sqrt(2)/3},0)
                 and ({2*sqrt(2)/3},{1/3})..({sqrt(2)},1);
   \draw[markline] (0,{-\shiftval})--(1.54,{.77-\shiftval});
   \node[left=3pt] at (0,1) {$1$};
   \node[left=3pt] at (0,0) {$0$};
   \node[below=3pt] at ({sqrt(2)},0) {$\sqrt{2}$};
   \draw[hc line] (.89,.796)--(1.16,.6728);
   \node[left=2pt] at (.89,.796) {$s^2/2$};
   \ifdim\xoff pt=0pt
     \draw[guide] (1,.5)--(1,0);
     \node[dot] at (1,.5) {};
     \node[below=3pt] at (1,0) {$1$};
     \node[above left] at (.49,.245) {$s/2$};
   \else
     \draw[guide] (.5,0)--(.5,.125);
     \node[dot] at (.5,.125) {};
     \node[dot] at (.5,0) {};
     \node[below right=1pt] at (.50,0) {$1/2$};
     \node[left=2pt] at (0,-.25) {$-\tfrac{1}{4}$};
     \node at (1.10,.111) {$(s-1/2)/2$};
   \fi
  \end{scope}
 }
\end{tikzpicture}
\caption{The region $s^2/2\leqslant 1-\pi|z_1|^2\leqslant1$,
$s=\pi|w|^2$. Left, the line $s/2$ cuts off points of the body
for $0<s<1$. Right, lowering it by $1/4$ leaves a gap
$(s-1/2)^2/2+1/8$ below the blue parabola.}
\label{fig:flat}
\end{figure}

\begin{proof}[Proof of Proposition \ref{prop:flat}]
Since $F$ is convex and strictly increasing, $F(\pi|w|^2)$ is
strictly convex. The defining function has minimum zero and
is coercive by $F(s)\geqslant sF(1)$ for $s\geqslant1$.
Its unit level is regular. By $0<F(s)<s$ for $0<s\leqslant1$,
\begin{align*}
 \overline{B(1)}\subset K\subset\overline{Z(1)}
 &\ \Longrightarrow\ c_{\mathrm{EHZ}}(K)=1,\\
 \partial B(1)\cap\partial K=\partial K\cap\partial Z(1)
 &=\{\pi|z_1|^2=1,\ w=0\}.
\end{align*}
For any systole $\gamma$ at constant support speed, Lemma \ref{lem:dual} gives
\[
 1=\mathcal{A}(\gamma)\leqslant\mathcal{E}_{\overline{B(1)}}(\gamma)
      \leqslant\mathcal{E}_K(\gamma)=1 .
\]
Thus $h_{\overline{B(1)}}(-J\dot{\gamma})=h_K(-J\dot{\gamma})$
everywhere by continuity. Since $\overline{B(1)}\subset K$, strict convexity
gives a common support point,
\[
 \gamma(t)=\frac{-J\dot{\gamma}(t)}{\sqrt{\pi}\,|\dot{\gamma}(t)|}
             \in\partial B(1)\cap\partial K.
\]
Hence $\gamma$ traverses the first circle once. By Proposition
\ref{prop:closed}, after a transverse translation
$\Phi(\gamma)=\gamma$ as sets. In the coordinates
\[
 p=\pi|z_1|^2-1,\qquad \theta=\frac{\arg z_1}{2\pi}\in\R/\mathbb{Z},
 \qquad \lambda_0=(1+p)\,d\theta+\tfrac{1}{2}\Omega(w,dw)
\]
write the restriction to $\partial K$ near $\gamma$ as
\[
 \Phi\bigl(-F(\pi|w|^2),\theta,w\bigr)
           =\bigl(P(\theta,w),\Theta(\theta,w),W(\theta,w)\bigr)
       \in\R\times(\R/\mathbb{Z})\times\C^{n-1}.
\]
Since $\Phi^*\lambda_0-\lambda_0$ is exact on a convex neighborhood
of $K$, the circle diffeomorphism $\Theta(\cdot,0)$ has degree
$\mathcal{A}(\Phi\circ\gamma)=1$. At $w=0$,
\[
 P=W=0,\quad \lambda(\theta)=\partial_\theta\Theta(\theta,0)>0,\quad
 d_wP=0,\quad T(\theta)=d_wW(\theta,0)\in\Sp(2n-2,\R).
\]
Indeed $P\leqslant0$ and $d\lambda_0=dp\wedge d\theta+\Omega$ restricts to
$\Omega$ in the $w$-directions. On $(v,\partial_\theta)$ we get
\begin{equation}\label{eq:variation}
 \begin{aligned}
 -2\pi F'(\pi|w|^2)\langle w,v\rangle
   &= d_wP(v)\partial_\theta\Theta-\partial_\theta P\,d_w\Theta(v)\\
   &\quad+\Omega(d_wW(v),\partial_\theta W).
 \end{aligned}
\end{equation}

\smallskip
\noindent\textit{The quadratic term.}
Differentiate \eqref{eq:variation} at $w=rv$, $r=0$.
Since $\partial_\theta W=\partial_\theta d_wP=0$ there and $F'(0)=0$,
\[
 \Omega(Tv,T'v)=-\lambda(\theta)D_w^2P(\theta,0)[v,v]\geqslant0.
\]
By $(T^{\mathsf{T}}JT)'=0$ and polarization,
\[
 S=-JT'T^{-1}=S^{\mathsf{T}},\qquad
 T^{\mathsf{T}}ST=-T^{\mathsf{T}}JT'=-\lambda(\theta)D_w^2P(\theta,0)
 \geqslant0.
\]

For positive paths see \cite[Section 1]{LM} and, in dimension
two, \cite[Lemma 3.11]{Edt}. For $S\geqslant0$ we compute the
winding directly. Use the polar frame
\[
 L_\theta(\dot{p},\dot{\theta},\dot{w})
 =\left(e^{2\pi i\theta}\left(\frac{\dot{p}}{2\sqrt{\pi}}
               +2i\sqrt{\pi}\,\dot{\theta}\right),\dot{w}\right).
\]
Lift $\Theta(\cdot,0)$ to $\vartheta$ with $\vartheta(\theta+1)=\vartheta(\theta)+1$.
On the first coordinate disk in $K$ the loops
\[
 L_{(1-s)\vartheta(\theta)+s\theta}^{-1}
 D\Phi\left((1-s)e^{2\pi i\theta}/\sqrt{\pi},0\right)L_\theta
 \quad(0\leqslant s\leqslant1)
\]
join $D\Phi_{\mathrm{polar}}$ through symplectic matrices to $L_\theta^{-1}D\Phi(0)L_\theta$.
Join $D\Phi(0)$ to $I$ as in Lemma \ref{lem:extension}.

The derivative preserves the $\theta$-line and its symplectic
orthogonal. Since $d_wp=0$ on the graph at $w=0$, the transverse block is
$T$. In the order $(p,w,\theta)$,
\[
 \operatorname{diag}(r^{-1},I,r)\,D\Phi_{\mathrm{polar}}\,
 \operatorname{diag}(r,I,r^{-1})=
 \begin{pmatrix}
  \lambda^{-1}&0&0\\ rA_0&T&0\\ r^2 B_0&rC_0&\lambda
 \end{pmatrix}
 \xrightarrow{r\downarrow0}\operatorname{diag}(\lambda^{-1},T,\lambda).
\]
The conjugations are symplectic. Deform $\lambda$ to one to obtain
a contractible loop $I_2\oplus T$ in the order $(p,\theta,w)$.

For a real symplectic matrix $M$ its complex linear and antilinear
parts satisfy
\begin{gather*}
 C=\tfrac{1}{2}(M-JMJ),\qquad D=\tfrac{1}{2}(M+JMJ),\\
 |Cv|^2-|Dv|^2=\omega_0(Mv,MJv)=|v|^2
 \quad\Longrightarrow\quad C\text{ invertible},\quad \|DC^{-1}\|<1.
\end{gather*}
For $T=C+D$, the complex linear part of $I_2\oplus T$ is $1\oplus C$.
Its determinant stays nonzero along the contraction, so $\operatorname{wind}\det_{\C} C=0$.
Since $T'=JST$ and antilinear maps have zero real trace,
\begin{align*}
 \frac{d}{d\theta}\arg\det_{\C} C
  &=\operatorname{Im}\operatorname{tr}_{\C}(C'C^{-1})
    =-\tfrac{1}{2}\operatorname{tr}_{\R}(JT'C^{-1})\\
  &=\tfrac{1}{2}\operatorname{tr}_{\R}\bigl(S(I+DC^{-1})\bigr)\\
  &\geqslant\tfrac{1}{2}\bigl(1-\|DC^{-1}\|\bigr)\operatorname{tr}_{\R}S
   \geqslant0 .
\end{align*}
The first line uses $\operatorname{tr}_{\R}(JL)
=-2\operatorname{Im}\operatorname{tr}_{\C}L$ for complex linear $L$.
In an orthonormal eigenbasis $Se_i=\sigma_i e_i$,
\[
 \left|\operatorname{tr}_{\R}(SDC^{-1})\right|
 \leqslant\sum_i\sigma_i|\langle DC^{-1} e_i,e_i\rangle|
 \leqslant\|DC^{-1}\|\operatorname{tr}_{\R}S .
\]
Hence
\[
 0=2\pi\operatorname{wind}\det_{\C} C
 \geqslant \tfrac{1}{2}\int_0^1(1-\|DC^{-1}\|)\operatorname{tr}_{\R}S\,d\theta
 \geqslant0 .
\]
As $S\geqslant0$ and $1-\|DC^{-1}\|>0$, we get
$S\equiv0$, $T'\equiv0$ and $D_w^2P(\theta,0)=0$.

\smallskip
\noindent\textit{Higher orders.}
Near the compact circle $d_wW$ has uniformly bounded inverse and
\[
 W(\theta,w)=T(\theta)w+O(|w|^2),\qquad |W(\theta,w)|\asymp|w|.
\]
We have $P=O(|w|^3)$. Suppose $P=O(|w|^k)$, $3\leqslant k\leqslant2m$.
Since lower Taylor coefficients vanish identically in $\theta$,
Taylor's formula gives uniformly
\[
 \partial_\theta P=O(|w|^k),\quad
 d_wP=O(|w|^{k-1}),\quad F'(\pi|w|^2)|w|=O(|w|^{2m-1}).
\]
By \eqref{eq:variation}, for some $c>0$,
\[
 c|\partial_\theta W|\leqslant
 \sup_{|v|=1}|\Omega(d_wW(v),\partial_\theta W)|=O(|w|^{k-1}).
\]
Thus $W(\theta,w)-W(0,w)=O(|w|^{k-1})$ and
\[
 \mathcal{A}(W(\cdot,w))=
 \tfrac{1}{2}\int_0^1\Omega(W(\theta,w)-W(0,w),\partial_\theta W)\,d\theta
       =O(|w|^{2k-2}).
\]
The loop $\Theta(\cdot,w)$ has degree one by homotopy.
Integrating $\lambda_0$ at fixed $w$ gives
\begin{align*}
 1-F(\pi|w|^2)
 &=\int_0^1(1+P)\partial_\theta\Theta\,d\theta
                   +\mathcal{A}(W(\cdot,w)),\\
 \int_0^1(-P)\partial_\theta\Theta\,d\theta
 &=F(\pi|w|^2)+O(|w|^{2k-2}).
\end{align*}
Put $w=rv$, $|v|=1$. Since $2k-2>k$, division by $r^k$ and
uniform Taylor expansion as $r\downarrow0$ give
\[
 \int_0^1
 \underbrace{\frac{-D_w^kP(\theta,0)[v,\ldots,v]}{k!}}_{\geqslant0}
 \lambda(\theta)\,d\theta
 =
 \begin{cases}
  0,&k<2m,\\
  \pi^m F^{(m)}(0)/m!,&k=2m .
 \end{cases}
\]
The sign follows from $P\leqslant0$. For $k<2m$, positivity of
$\lambda$ forces the integrand to vanish for every $\theta,v$.
Polarization gives $D_w^kP(\theta,0)=0$, hence $P=O(|w|^{k+1})$.
Thus
\[
 0\leqslant-P(\theta,w)\leqslant C|w|^{2m}
                  \leqslant C_m|W(\theta,w)|^{2m}.
\]
Since $\Phi$ is an embedding, this proves \eqref{eq:flat} near the whole circle.

If $F^{(m)}(0)>0$, the case $k=2m$ gives, for each unit $v$,
some $\theta_0$ with
\[
 \lim_{r\downarrow0}\frac{-P(\theta_0,rv)}{|W(\theta_0,rv)|^{2m}}
 =
 \frac{-D_w^{2m}P(\theta_0,0)[v,\ldots,v]}
 {(2m)!\,|T(\theta_0)v|^{2m}}>0 .\qedhere
\]
\end{proof}

\smallskip
\noindent\textit{Extension over the disk.}
Put $s=\pi|w|^2$. Consider the twist and its inverse,
\begin{align*}
 (p,\theta,w)&\longmapsto(p-s,\theta,e^{2\pi i\theta}w)
                        &&(1+p>s),\\
 (P,\Theta,W)&\longmapsto(P+\pi|W|^2,\Theta,e^{-2\pi i\Theta}W)
                        &&(1+P>0).
\end{align*}
Indeed $|W|=|w|$, and the twist preserves the primitive since
\[
 (1+p-s)\,d\theta+\tfrac12\Omega(W,dW)
 =(1+p-s)\,d\theta+\tfrac12\Omega(w,dw)+s\,d\theta=\lambda_0 .
\]
On $p=-F(s)$ the deficit is $F(s)+s$. Here
$T=e^{2\pi i\theta}I$ and $\operatorname{wind}\det_{\C}T=n-1$,
so the derivative cannot extend symplectically over the disk.

\smallskip
\noindent\textit{Dependence on the angle.}
For $F(s)=s^m/2$, choose $0\leqslant\chi\leqslant1$ smooth,
compactly supported in $\{p>-1,\ s<1\}$ and one near $(0,0)$.
Consider the Hamiltonian, extended by zero near $z_1=0$,
\[
 H=\chi(p,s)(1-s)s^m\,\frac{\sin(2\pi\theta)}{4\pi}.
\]
For $z_1\ne0$, radial dependence on $w$ gives
\[
 \dot{s}=0,\quad \dot{p}=\partial_\theta H
   =\chi(p,s)(1-s)\frac{s^m}{2}\cos(2\pi\theta),\quad
   |\dot{p}|<\frac{s^m}{2}\quad(s>0).
\]
Thus $p(0)\leqslant-s^m/2$ gives $p(1)<0$ for $s>0$.
The flow fixes $\{s=0\}$ pointwise, so contact occurs precisely on the circle.
For $p(0)=-s^m/2$ we have $|p(u)|\leqslant s^m$ for $0\leqslant u\leqslant1$.
Thus for small $s$ we have $\chi=1$ along the trajectory,
$\dot{\theta}=-\partial_p H=0$ and
\[
 -p(1)=\frac{s^m}{2}\bigl(1-(1-s)\cos(2\pi\theta)\bigr)
 =\begin{cases}
    s^{m+1}/2,&\theta=0,\\
    (2-s)s^m/2,&\theta=1/2.
  \end{cases}
\]
Since $s=\pi|W|^2$ also in the image, the two orders are
$2m+2$ and $2m$, respectively.

\subsection{Curvature on a section}
For distinct points $P,S$ on a circle with center $c$,
\[
 \omega_0(J(P-c),S-P)=\langle P-c,P-S\rangle
                    =\tfrac12|S-P|^2>0.
\]
On the first circle in Proposition \ref{prop:flat}, $F'(0)=0$, so
\[
 T_P\partial K\cap(\R(S-P))^{\omega_0}
    =\{0\}\times\C^{n-1}=\ker\mathrm{II}_P .
\]
In the next example $\mathrm{II}$ remains singular along the systole.
A shear makes it positive definite on one section.

\begin{example}\label{ex:section}
Use coordinates $(x,y,u,v)$ with form $dx\wedge dy+du\wedge dv$.
Choose smooth $a,b:\R\to[0,1]$ with disjoint supports,
$a=1$ near $2$ and $b=1$ near $0$. Take
$h\in C_c^\infty(\inter\{a=1\})$ equal to one near $2$,
extended by zero. For small $\varepsilon>0$ define
\begin{align*}
 K_\varepsilon&=\left\{x^2+(y-1)^2+\frac{u^4+v^4}{4}
       +\varepsilon\bigl(a(y)u^2+b(y)v^2\bigr)\leqslant1\right\},\\
 \Psi(x,y,u,v)&=(x-\varepsilon h'(y)u,y,u,v+\varepsilon h(y)).
\end{align*}
The shear is exact,
\[
 \Psi^*\lambda_0-\lambda_0
   =\tfrac{\varepsilon}{2}\,d\bigl(u(yh'(y)-h(y))\bigr)
 \quad\Longrightarrow\quad \Psi^*\omega_0=\omega_0 .
\]

Put $c=(0,1,0,0)$ and $\gamma(t)=c+(\cos 2\pi t,\sin 2\pi t,0,0)$.
For $0<u^2+v^2\leqslant1$,
\[
 \frac{u^4+v^4}{4}+\varepsilon(au^2+bv^2)
 \leqslant\left(\frac{1}{4}+\varepsilon\right)(u^2+v^2)<u^2+v^2 .
\]
By inclusion and exactness,
\begin{align*}
 c+\overline{B(\pi)}&\subset K_\varepsilon\subset c+\overline{Z(\pi)},&
 (c+\partial B(\pi))\cap\partial K_\varepsilon&=\gamma,\\
 c_{\mathrm{HZ}}(\inter\Psi(K_\varepsilon))
    &=c_{\mathrm{HZ}}(\inter K_\varepsilon)=\pi,&
 \mathcal{A}(\Psi\gamma)&=\mathcal{A}(\gamma)=\pi .
\end{align*}

\smallskip
\noindent\textit{Strict convexity.}
Write $\Psi^{-1}(x,y,u,v)=(X,y,u,V)$. Since $bh=0$,
\begin{align*}
 X&=x+\varepsilon h'(y)u,\quad V=v-\varepsilon h(y),\quad
      \Psi(K_\varepsilon)=\{H\leqslant1\},\\
 H&=X^2+(y-1)^2+\frac{u^4+V^4}{4}+\varepsilon(au^2+bv^2).
\end{align*}
For $\varepsilon(1+\|h\|_{C^1})<1/4$,
\[
 H\leqslant1\ \Longrightarrow\
 |X|,|y-1|\leqslant1,\quad |u|,|V|\leqslant\sqrt{2}
 \ \Longrightarrow\ \max\{|x|,|y-1|,|u|,|v|\}<2 .
\]
On this fixed box,
\begin{align*}
 D^2H={}&2\,dX^2+2\,dy^2+3u^2du^2+3V^2dV^2
             +2\varepsilon(a\,du^2+b\,dv^2)\\
 &+4\varepsilon(Xh''+a'u)\,dy\,du+4\varepsilon b'v\,dy\,dv\\
 &+\varepsilon(2Xh'''u-V^3h''+a''u^2+b''v^2)\,dy^2 .
\end{align*}
Since $a=1$ on $\operatorname{supp}h''$ and $V=v$, $dV=dv$
near $\operatorname{supp}a'\cup\operatorname{supp}b'$, we have
\begin{align*}
 |4\varepsilon Xh''\,dy\,du|
 &\leqslant\varepsilon a\,du^2+C\varepsilon\,dy^2,\\
 |4\varepsilon\,dy\,(a'u\,du+b'v\,dv)|
 &\leqslant u^2du^2+V^2dV^2+C\varepsilon^2dy^2 .
\end{align*}
Since $|2Xh'''u-V^3h''+a''u^2+b''v^2|\leqslant C$, for small $\varepsilon$ we get
\[
 D^2H\geqslant dX^2+dy^2+u^2du^2+V^2dV^2
                         +\varepsilon(a\,du^2+b\,dv^2).
\]
On lines with $dy\ne0$ this is positive. For fixed $y$ the map
$(x,u,v)\mapsto(X,u,V)$ is affine and invertible, and
$X^2+(u^4+V^4)/4$ is strictly convex. Moreover
\[
 H(Y)=1\ \Longrightarrow\
 dH(Y)[Y-\Psi(c)]\geqslant H(Y)-H(\Psi(c))=1 .
\]
Thus $\Psi(K_\varepsilon)$ is smooth and strictly convex, as is
$K_\varepsilon$ by taking $h=0$.

\smallskip
\noindent\textit{The systole.}
On $\gamma$ we have $\nu=\gamma-c=-J\dot\gamma/(2\pi)$.
Thus $\gamma$ and $\Psi\gamma$ are characteristics of minimal action.
For any systole $\eta$ of $K_\varepsilon$ at constant support speed
relative to $c$, Lemma \ref{lem:dual} gives
\[
 \pi^2\leqslant\mathcal{E}_{\overline{B(\pi)}}(\eta-c)
 \leqslant\mathcal{E}_{K_\varepsilon-c}(\eta-c)=\pi^2 .
\]
As in Proposition \ref{prop:flat}, equality of support functions gives
\[
 \eta(t)=c-\frac{J\dot\eta(t)}{|\dot\eta(t)|}
       \in(c+\partial B(\pi))\cap\partial K_\varepsilon=\gamma .
\]
Thus $\gamma$ and, by exactness, $\Psi\gamma$ are unique up to parametrization.

\smallskip
\noindent\textit{The two sections.}
For $P=(x,y,0,0)$ and $S\ne P$ on $\gamma$, the circle identity gives
\begin{align*}
 T_P\partial K_\varepsilon\cap(\R(S-P))^{\omega_0}
      &=\operatorname{span}\{e_u,e_v\},\\
 \mathrm{II}_P|_{\operatorname{span}\{e_u,e_v\}}
       &=\varepsilon\bigl(a(y)\,du^2+b(y)\,dv^2\bigr).
\end{align*}
Since $ab=0$, the restriction is singular for every pair.

On $\Psi\gamma=\{x^2+(y-1)^2=1,\ u=0,\ v=\varepsilon h(y)\}$,
\begin{align*}
 dH(e_v)&=0,& D^2H[e_v,e_v]&=2\varepsilon b,\\
 dH(e_u)&=2\varepsilon x h',&
 D^2H[e_u,e_u]&=2\varepsilon a+2\varepsilon^2(h')^2 .
\end{align*}
As $\mathrm{II}=D^2H/|\nabla H|\geqslant0$ on tangent vectors and
$\operatorname{supp}h'\subset\{a=1\}$,
\[
 b=0\Longrightarrow e_v\in\ker\mathrm{II},\qquad
 a=0\Longrightarrow e_u\in\ker\mathrm{II}.
\]
Put $P=(0,0,0,0)$, $S_0=(0,2,0,0)$ and $S=\Psi(S_0)=(0,2,0,\varepsilon)$.
Since $\Psi=\mathrm{id}$ near $P$,
\begin{align*}
 T_P\partial\Psi(K_\varepsilon)&=\{\xi_y=0\},&
 \mathrm{II}_P(\xi,\xi)&=\xi_x^2+\varepsilon\xi_v^2,\\
 \omega_0(\xi,S_0-P)&=2\xi_x,&
 \omega_0(\xi,S-P)&=2\xi_x+\varepsilon\xi_u .
\end{align*}
On \eqref{eq:sectioncurvature} for $P,S$ we have
$\xi_x=-\varepsilon\xi_u/2$ (Figure \ref{fig:section}), hence
\[
 \mathrm{II}_P(\xi,\xi)=\frac{\varepsilon^2}{4}\xi_u^2+\varepsilon\xi_v^2
 \geqslant\frac{\varepsilon^2}{4+\varepsilon^2}
     \left(\left(1+\frac{\varepsilon^2}{4}\right)\xi_u^2+\xi_v^2\right)
 =\frac{\varepsilon^2}{4+\varepsilon^2}|\xi|^2 .
\]
Equality holds for $\xi_v=0$.
By Lemma \ref{lem:chords}, $\Psi\gamma$ satisfies \eqref{eq:strict}.
Apply Proposition \ref{prop:ellipsoid} to $\Psi(K_\varepsilon),\Psi\gamma$.
Precomposition with $\Psi$ and Lemma \ref{lem:extension} give the
same conclusion for $K_\varepsilon,\gamma$, although no pair on
$\gamma$ satisfies the curvature condition.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab}]
 \begin{scope}[x=1.65cm,y=1.65cm]
  \draw[axis] (-1.45,0)--(1.54,0) node[right] {$x$};
  \draw[axis] (0,-.20)--(0,2.38) node[above] {$y$};
  \draw[hc line] (0,1) circle[radius=1];
  \draw[markline,-{Latex[length=2mm]}] (0,0)--(0,2);
  \node[dot] at (0,0) {};
  \node[dot] at (0,2) {};
  \node[below right=2pt] at (0,0) {$P$};
  \node[above right=2pt] at (0,2) {$S_0,\ S$};
  \node[left=4pt] at (0,1) {$c$};
  \node[dot] at (0,1) {};
 \end{scope}
 \begin{scope}[xshift=7.05cm,yshift=1.65cm,x=1.65cm,y=1.65cm]
  \draw[axis] (0,-1.27)--(0,1.40) node[above] {$2\xi_x/\varepsilon$};
  \draw[axis] (-1.65,0)--(1.68,0) node[right] {$\xi_u$};
  \draw[guide] (1,0)--(1,-1)--(0,-1);
  \draw[edge,line width=.95pt] (-1.42,0)--(1.42,0);
  \draw[markline,line width=.95pt] (-1.14,1.14)--(1.14,-1.14);
  \node[dot] at (0,0) {};
  \node[dot] at (1,-1) {};
  \node[above right=2pt] at (.34,0) {$\ker\mathrm{II}_P$};
  \node[below left=3pt] at (-.62,.62) {$2\xi_x/\varepsilon=-\xi_u$};
  \draw[hc line] (1,.05)--(1,-.05);
  \node[below right=1pt] at (1,0) {$1$};
  \draw[hc line] (.05,-1)--(-.05,-1);
  \node[left=1pt] at (0,-1) {$-1$};
 \end{scope}
\end{tikzpicture}
\caption{The projections of $PS_0$ and $PS$ coincide.
In the plane $\{\xi_y=\xi_v=0\}$ the sections are $\ker\mathrm{II}_P$
(blue) and $2\xi_x/\varepsilon=-\xi_u$ (red), respectively.}\label{fig:section}
\end{figure}

\section{Higher capacities and Reeb chords}\label{sec:higher}

Write $c_k^{\mathrm{GH}}$ for the Gutt--Hutchings capacities with
rational coefficients \cite[Section 3 and Definitions 4.1, 4.4]{GH}.
For a smooth convex body we translate an interior point to zero.
Since $\tau_a(x)=x+a$ satisfies
\[
 (\tau_a^*\lambda_0-\lambda_0)_x(v)=\tfrac12\omega_0(a,v)
             =d\bigl(\tfrac12\omega_0(a,\cdot)\bigr)_x(v),
\]
the capacities are independent of the choice by
\cite[Definition 1.23 and Theorem 1.24]{GH} applied in both directions.

Cant \cite[Conjecture 11]{Cant} conjectures that for a smooth uniformly
convex body $K$ of dimension at least four,
\[
            \liminf_{k\to\infty}\frac{c_k^{\mathrm{GH}}(K)}{k}
                     <c_1^{\mathrm{GH}}(K).
\]
In dimension four Cant uses a containing ellipsoid whose first
axis has capacity $c_{\mathrm{EHZ}}(K)$ \cite[Lemma 6 and Section 2.2]{Cant}.
Allowing a small increase in that axis also covers the bodies
of Proposition \ref{prop:flat}.

\begin{corollary}\label{cor:higher}
Let $K\subset\R^{2n}$ be smooth and strictly convex, $n\geqslant2$,
with $0\in\inter K$. Then
\[
      \limsup_{k\to\infty}\frac{c_k^{\mathrm{GH}}(K)}{k}
               < c_{\mathrm{EHZ}}(K)=c_1^{\mathrm{GH}}(K).
\]
\end{corollary}

\begin{proof}
On $\partial K$ we have $\langle x,\nu\rangle>0$, so $x/2$ points
outwards. The Reeb field satisfies
\[
 R(x)=\frac{2J\nu(x)}{\langle x,\nu(x)\rangle},\qquad
 \lambda_0(R)=1,\qquad \omega_0(R,T_x\partial K)=0 .
\]
Each closed orbit has period equal to its action, at least
$c_{\mathrm{EHZ}}(K)$ by Lemma \ref{lem:dual}.

\smallskip
\noindent\textit{Enlarging the first axis.}
By Corollary \ref{cor:contact}, after a transverse translation,
\[
 \Phi(K)\subset\overline{Z(c_{\mathrm{EHZ}}(K))},\qquad
 \Phi(K)\cap\partial Z(c_{\mathrm{EHZ}}(K))
       =\{(z_1,0):\pi|z_1|^2=c_{\mathrm{EHZ}}(K)\}.
\]
For $\delta>0$ let $z_\delta=(z_{\delta,1},z'_\delta)$ maximize
$\pi|z_1|^2+\delta\pi|z'|^2$ on $\Phi(K)$. Comparison with the circle gives
\[
 0\leqslant c_{\mathrm{EHZ}}(K)-\pi|z_{\delta,1}|^2
     \leqslant\delta\pi|z'_\delta|^2\longrightarrow0
                     \qquad(\delta\downarrow0).
\]
By compactness every limit point lies on the circle. Hence
$z'_\delta\to0$ and
\[
 0\leqslant\max_{z\in\Phi(K)}
   \bigl(\pi|z_1|^2+\delta\pi|z'|^2\bigr)-c_{\mathrm{EHZ}}(K)
 \leqslant\delta\pi|z'_\delta|^2=o(\delta).
\]
Fix $0<b<(n-1)c_{\mathrm{EHZ}}(K)$. For all sufficiently small
$0<\delta<1$,
\[
 \Phi(K)\subset\inter E_{\delta,b},\qquad
 E_{\delta,b}=\{z:\pi|z_1|^2+\delta\pi|z'|^2
                          \leqslant c_{\mathrm{EHZ}}(K)+\delta b\}.
\]
The domains $(K,\lambda_0)$ and $(E_{\delta,b},\lambda_0)$ are Liouville.
Since $\Phi$ is symplectic and $H^1(K;\R)=0$,
\[
 d(\Phi^*\lambda_0-\lambda_0)=0
 \ \Longrightarrow\ \Phi^*\lambda_0-\lambda_0=df\ \text{on }K
 \ \Longrightarrow\ \bigl[(\Phi^*\lambda_0-\lambda_0)|_{\partial K}\bigr]=0 .
\]
Thus $\Phi|_K$ is a generalized Liouville embedding. By
\cite[Theorem 1.24 and Proposition 4.6]{GH}, even for degenerate Reeb flows,
\[
 c_k^{\mathrm{GH}}(K)\leqslant c_k^{\mathrm{GH}}(E_{\delta,b})
                     \qquad(k\geqslant1).
\]

\smallskip
\noindent\textit{Counting with multiplicities.}
By \cite[Example 1.8, (1-12)]{GH}, $c_k^{\mathrm{GH}}(E_{\delta,b})$
is the $k$th term in the nondecreasing list of positive integer
multiples of
\[
 c_{\mathrm{EHZ}}(K)+\delta b,\qquad
 \frac{c_{\mathrm{EHZ}}(K)+\delta b}{\delta}
                     \quad\text{($n-1$ copies)},
\]
with repetitions. In particular $c_1^{\mathrm{GH}}(K)$ is finite.
By \cite[Theorem 1.24]{GH} it is the action of a closed Reeb orbit.
Since $\delta<1$,
\[
 c_{\mathrm{EHZ}}(K)\leqslant c_1^{\mathrm{GH}}(K)
 \leqslant c_1^{\mathrm{GH}}(E_{\delta,b})
 =c_{\mathrm{EHZ}}(K)+\delta b
 \xrightarrow{\ \delta\downarrow0\ }c_{\mathrm{EHZ}}(K).
\]

Now keep one such $\delta>0$ fixed. For $T\geqslant0$ (Figure \ref{fig:counting}),
\begin{align*}
 N_{\delta,b}(T)
 &=\#\{j\geqslant1:c_j^{\mathrm{GH}}(E_{\delta,b})\leqslant T\}\\
 &=\left\lfloor\frac{T}{c_{\mathrm{EHZ}}(K)+\delta b}\right\rfloor
   +(n-1)\left\lfloor\frac{\delta T}{c_{\mathrm{EHZ}}(K)+\delta b}\right\rfloor,\\
 0&\leqslant\frac{1+(n-1)\delta}{c_{\mathrm{EHZ}}(K)+\delta b}\,T
                          -N_{\delta,b}(T)<n .
\end{align*}
At $T=c_k^{\mathrm{GH}}(E_{\delta,b})$ we have
$N_{\delta,b}(T-)<k\leqslant N_{\delta,b}(T)$. Taking the left limit gives
\begin{gather*}
 k\leqslant N_{\delta,b}(T)\leqslant
 \frac{1+(n-1)\delta}{c_{\mathrm{EHZ}}(K)+\delta b}\,
 c_k^{\mathrm{GH}}(E_{\delta,b})\leqslant N_{\delta,b}(T-)+n
 \leqslant k+n-1,\\
 \begin{aligned}[b]
 \limsup_{k\to\infty}\frac{c_k^{\mathrm{GH}}(K)}{k}
 &\leqslant\lim_{k\to\infty}\frac{c_k^{\mathrm{GH}}(E_{\delta,b})}{k}
 =\frac{c_{\mathrm{EHZ}}(K)+\delta b}{1+(n-1)\delta}\\
 &=c_{\mathrm{EHZ}}(K)-
    \frac{\delta\bigl((n-1)c_{\mathrm{EHZ}}(K)-b\bigr)}{1+(n-1)\delta}
 <c_{\mathrm{EHZ}}(K).
 \end{aligned}\qedhere
\end{gather*}
\end{proof}

For the body of Proposition \ref{prop:flat} with $n=2$ and $F(s)=s^2/2$,
we may take $\Phi=\mathrm{id}$ and $\delta=b=1/2$.
Indeed, with $s=\pi|z_2|^2$ as in Figure \ref{fig:flat},
\[
 \pi|z_1|^2+\tfrac12s\leqslant
 1+\tfrac12s-\tfrac12s^2
 =\tfrac98-\tfrac12(s-\tfrac12)^2<\tfrac54 .
\]
Here $E_{1/2,1/2}$ has axis capacities $5/4$ and $5/2$, so
\[
 \limsup_{k\to\infty}\frac{c_k^{\mathrm{GH}}(K)}{k}
 \leqslant\frac{5/4}{1+1/2}=\frac56<1=c_{\mathrm{EHZ}}(K).
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={lab},x=1.45cm,y=.485cm]
 \fill[hcblue!7] (0,0)--(8.07,9.684)--(8.07,7.684)--({5/3},0)--cycle;
 \draw[guide] ({5/3},0)--(8.07,7.684);
 \node[below right=1pt] at (3.82,2.584) {$6T/5-2$};
 \draw[axis] (0,0)--(8.52,0) node[right] {$T$};
 \draw[axis] (0,-.22)--(0,10.38) node[above] {$N_{1/2,1/2}(T)$};
 \draw[markline] (0,0)--(8.07,9.684);
 \node[above left] at (4.5,5.4) {$6T/5$};
 \foreach \j/\nprev/\nnext in {1/0/1,2/1/3,3/3/4,4/4/6,5/6/7,6/7/9}{
  \draw[guide] ({5*\j/4},0)--({5*\j/4},\nnext);
  \draw[edge] ({5*(\j-1)/4},\nprev)--({5*\j/4},\nprev);
  \draw[hc line,fill=white] ({5*\j/4},\nprev) circle[radius=1.65pt];
  \node[dot,inner sep=1.5pt] at ({5*(\j-1)/4},\nprev) {};
 }
 \draw[edge] (7.5,9)--(8.07,9);
 \node[dot,inner sep=1.5pt] at (7.5,9) {};
 \foreach \t/\v in {1.25/{5/4},2.5/{5/2},3.75/{15/4},5/5,6.25/{25/4},7.5/{15/2}}
     \node[below=3pt] at (\t,0) {$\v$};
 \foreach \v in {0,1,3,4,6,7,9}{
     \draw[hc line] (-.052,\v)--(0,\v);
     \node[left=4pt] at (0,\v) {$\v$};
 }
\end{tikzpicture}
\caption{The count $N_{1/2,1/2}(T)=\lfloor4T/5\rfloor+\lfloor2T/5\rfloor$
for $E_{1/2,1/2}$ jumps by two at the positive multiples of $5/2$.
The shaded strip gives $0\leqslant6T/5-N_{1/2,1/2}(T)<2$.}\label{fig:counting}
\end{figure}

Under the assumptions of Corollary \ref{cor:higher}, let
$L\subset\partial K$ be a closed Legendrian. Give the unit
cotangent disk bundle $D^*L$ its tautological Liouville form.
Cant uses the same capacities \cite[Section A.3, (11) and Definition A.10]{Cant}.
Suppose $c_k^{\mathrm{GH}}(D^*L)=\infty$ for all sufficiently large $k$.
Since the limit inferior below is finite, Cant
\cite[Definition 2 and Theorem 4]{Cant} gives a Reeb chord of $\lambda_0|_{\partial K}$ on $L$ of length
\[
 0<\ell\leqslant\liminf_{k\to\infty}\frac{c_k^{\mathrm{GH}}(K)}{k}
 \leqslant\frac{c_{\mathrm{EHZ}}(K)+\delta b}{1+(n-1)\delta}
 <c_{\mathrm{EHZ}}(K)
\]
for $b,\delta$ as in the proof. Its endpoints are distinct, since
otherwise it would be a closed orbit of period $\ell$.
Cant \cite[Lemma 3]{Cant} verifies the condition for aspherical $L$.
In dimension four every closed Legendrian is a finite union of circles.

\bibliographystyle{alpha}
\bibliography{references}

@article{ABE,
  author = {Abbondandolo, Alberto and Benedetti, Gabriele and Edtmair, Oliver},
  title = {Symplectic capacities of domains close to the ball and {Banach}--{Mazur} geodesics in the space of contact forms},
  journal = {Duke Math. J.},
  volume = {174},
  number = {8},
  year = {2025},
  pages = {1567--1646},
  doi = {10.1215/00127094-2024-0066}
}

@misc{AEK,
  author = {Abbondandolo, Alberto and Edtmair, Oliver and Kang, Jungsoo},
  title = {On closed characteristics of minimal action on a convex three-sphere},
  year = {2024},
  howpublished = {Preprint},
  note = {\href{https://arxiv.org/abs/2412.01777v1}{arXiv:2412.01777v1}}
}

@article{AM,
  author = {Abbondandolo, Alberto and Majer, Pietro},
  title = {A non-squeezing theorem for convex symplectic images of the {Hilbert} ball},
  journal = {Calc. Var. Partial Differential Equations},
  volume = {54},
  year = {2015},
  pages = {1469--1506},
  note = {\href{https://arxiv.org/abs/1405.3200v2}{arXiv:1405.3200v2}}
}

@misc{AK,
  author = {Akopyan, Arseniy and Karasev, Roman},
  title = {Estimating symplectic capacities from lengths of closed curves on the unit spheres},
  year = {2018},
  howpublished = {Preprint},
  note = {\href{https://arxiv.org/abs/1801.00242v1}{arXiv:1801.00242v1}}
}

@article{AKO,
  author = {Artstein-Avidan, Shiri and Karasev, Roman and Ostrover, Yaron},
  title = {From symplectic measurements to the {Mahler} conjecture},
  journal = {Duke Math. J.},
  volume = {163},
  number = {11},
  year = {2014},
  pages = {2003--2022},
  doi = {10.1215/00127094-2794999}
}

@article{AO,
  author = {Artstein-Avidan, Shiri and Ostrover, Yaron},
  title = {A {Brunn}--{Minkowski} inequality for symplectic capacities of convex domains},
  journal = {Int. Math. Res. Not. IMRN},
  year = {2008},
  note = {Art. ID \href{https://doi.org/10.1093/imrn/rnn044}{rnn044}, 31 pp.},
  doi = {10.1093/imrn/rnn044}
}

@misc{Cant,
  author = {Cant, Dylan},
  title = {The strong {Arnol'd} chord conjecture for the boundary of a uniformly convex domain in {$\mathbb{R}^4$}},
  year = {2026},
  howpublished = {Preprint},
  note = {\href{https://arxiv.org/abs/2606.23663v1}{arXiv:2606.23663v1}}
}

@article{Clarke,
  author = {Clarke, Frank H.},
  title = {A classical variational principle for periodic {Hamiltonian} trajectories},
  journal = {Proc. Amer. Math. Soc.},
  volume = {76},
  number = {1},
  year = {1979},
  pages = {186--188},
  doi = {10.1090/S0002-9939-1979-0534415-7}
}

@misc{CGH,
  author = {Cristofaro-Gardiner, Dan and Hind, Richard},
  title = {On the agreement of symplectic capacities in high dimension},
  howpublished = {Preprint},
  note = {\href{https://arxiv.org/abs/2307.12125v1}{arXiv:2307.12125v1}},
  year = {2023}
}

@article{Edt,
  author = {Edtmair, Oliver},
  title = {Disk-like surfaces of section and symplectic capacities},
  journal = {Geom. Funct. Anal.},
  volume = {34},
  year = {2024},
  pages = {1399--1459},
  doi = {10.1007/s00039-024-00689-4}
}

@article{GH,
  author = {Gutt, Jean and Hutchings, Michael},
  title = {Symplectic capacities from positive {$S^1$}-equivariant symplectic homology},
  journal = {Algebr. Geom. Topol.},
  volume = {18},
  number = {6},
  year = {2018},
  pages = {3537--3600},
  doi = {10.2140/agt.2018.18.3537}
}

@article{GO,
  author = {Gluskin, Efim D. and Ostrover, Yaron},
  title = {Asymptotic equivalence of symplectic capacities},
  journal = {Comment. Math. Helv.},
  volume = {91},
  year = {2016},
  pages = {131--144},
  doi = {10.4171/CMH/380}
}

@article{HK,
  author = {Haim-Kislev, Pazit},
  title = {On the symplectic size of convex polytopes},
  journal = {Geom. Funct. Anal.},
  volume = {29},
  year = {2019},
  pages = {440--463},
  doi = {10.1007/s00039-019-00486-4}
}

@article{HO,
  author = {Haim-Kislev, Pazit and Ostrover, Yaron},
  title = {A counterexample to {Viterbo}'s conjecture},
  journal = {Ann. of Math. (2)},
  volume = {203},
  number = {2},
  year = {2026},
  pages = {603--622},
  doi = {10.4007/annals.2026.203.2.5},
  note = {Earlier version \href{https://arxiv.org/abs/2405.16513v2}{arXiv:2405.16513v2}}
}

@article{KM,
  author = {Karlin, Samuel and McGregor, James},
  title = {Coincidence probabilities},
  journal = {Pacific J. Math.},
  volume = {9},
  number = {4},
  year = {1959},
  pages = {1141--1164},
  doi = {10.2140/pjm.1959.9.1141}
}

@incollection{LM,
  author = {Fran{\c{c}}ois Lalonde and Dusa McDuff},
  title = {Positive paths in the linear symplectic group},
  booktitle = {The {Arnold}--{Gelfand} Mathematical Seminars},
  publisher = {Birkh{\"{a}}user Boston},
  year = {1997},
  pages = {361--387},
  note = {\href{https://arxiv.org/abs/dg-ga/9606006v1}{arXiv:dg-ga/9606006v1}}
}

@misc{Mat,
  author = {Matijevi{\'{c}}, Stefan},
  title = {Systolic {$S^1$}-index and characterization of non-smooth {Zoll} convex bodies},
  year = {2025},
  howpublished = {Preprint},
  note = {\href{https://arxiv.org/abs/2501.13856v3}{arXiv:2501.13856v3}}
}

@misc{Oga,
  author = {Oganesyan, Vardan},
  title = {The {Ekeland}--{Hofer}--{Zehnder} capacity of rotated {$L_p$}-ellipsoids},
  year = {2026},
  howpublished = {Preprint},
  note = {\href{https://arxiv.org/abs/2609.37794v1}{arXiv:2609.37794v1}}
}

@article{Ops,
  author = {Opshtein, Emmanuel},
  title = {{$\mathcal{C}^0$}-rigidity of characteristics in symplectic geometry},
  journal = {Ann. Sci. {\'{E}}c. Norm. Sup{\'{e}}r. (4)},
  volume = {42},
  number = {5},
  year = {2009},
  pages = {857--864},
  doi = {10.24033/asens.2111}
}

@article{PV,
  author = {Pelayo, {\'{A}}lvaro and {V\~{u} Ng\d{o}c}, San},
  title = {Hofer's question on intermediate symplectic capacities},
  journal = {Proc. London Math. Soc. (3)},
  volume = {110},
  number = {4},
  year = {2015},
  pages = {787--804},
  doi = {10.1112/plms/pdu066},
  note = {\href{https://arxiv.org/abs/1210.1537v3}{arXiv:1210.1537v3}}
}

@misc{TZ,
  author = {Tang, Xiudi and Zhang, Chenyu},
  title = {Symmetric {Lagrangian} products and the {Viterbo} conjecture},
  year = {2026},
  howpublished = {Preprint},
  note = {\href{https://arxiv.org/abs/2612.18952v1}{arXiv:2612.18952v1}}
}

@article{Usher,
  author = {Usher, Michael},
  title = {The sharp energy-capacity inequality},
  journal = {Commun. Contemp. Math.},
  volume = {12},
  number = {3},
  year = {2010},
  pages = {457--473},
  doi = {10.1142/S0219199710003889},
  note = {\href{https://arxiv.org/abs/0808.1592v1}{arXiv:0808.1592v1}}
}
\end{document}